\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,needspace}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks[1]
\hypersetup{
  pdftitle={The Log-Sobolev Inequality Holds on Loop Spaces of Compact Simply Connected Positive Einstein Manifolds},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Pb}{\mathbb{P}}
\newcommand{\Hcm}{\mathbb{H}}
\newcommand{\Ddom}{\mathbb{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\hatg}{\widehat{g}}
\newcommand{\hatmu}{\widehat{\mu}}
\newcommand{\Id}{I}

\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Sec}{Sec}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\HS}{HS}
\DeclareMathOperator{\op}{op}

\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}

\title[The log-Sobolev inequality on loop spaces of Einstein manifolds]{The Log-Sobolev Inequality Holds on Loop Spaces of Compact Simply Connected Positive Einstein Manifolds}
\author{Dave Goel}
\subjclass[2020]{Primary 60H07; Secondary 58J65, 39B62, 53C25}
\keywords{logarithmic Sobolev inequality, loop space, Brownian bridge, pinned Wiener measure, Einstein manifold, compact Lie group, spectral gap}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_log_sobolev_loop_spaces_einstein/tree/v1}{January 4, 2027, 10:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JHMZK.GGCFJ}{mathpreprints.org/JHMZK.GGCFJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Gross's logarithmic Sobolev inequality holds for the Brownian bridge in Euclidean space. For Brownian bridges on curved manifolds it can fail, and even the round sphere was open until the recent work of Lin and Wu. We prove the inequality, without any additional potential term, on the based loop space of every compact simply connected Einstein manifold of positive Ricci curvature, for loops of every duration $T > 0$ and with a constant that does not depend on the base point. The Dirichlet form is the Levi--Civita (Ornstein--Uhlenbeck) form, which is defined by stochastic parallel translation along the loops. The Einstein condition can be relaxed to $(1-\delta_0)\kappa g \le \mathrm{Ric}_g \le (1+\delta_0)\kappa g$ with $\kappa > 0$ and $\delta_0 = 1/400$; this threshold depends neither on the dimension nor on $T$, and no derivative of the curvature has to be small. By tensorization, the inequality also holds over every compact simply connected symmetric space, in particular over every compact simply connected semisimple Lie group with an arbitrary bi-invariant metric. On Lie groups, our result concerns the Levi--Civita gradient and makes no claim about the right-invariant gradient of Gross (1991). If simple connectivity is replaced by a finite nontrivial fundamental group, the inequality holds on the component of contractible loops, and it cannot hold on the whole loop space. Hypercontractivity, a spectral gap, and Gaussian concentration follow. The proof extends the method of Lin and Wu without using symmetries or constant curvature. For pinched Ricci curvature, we introduce a damped bridge method, which makes the pinching threshold independent of $T$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JHMZK.GGCFJ}{mathpreprints.org/JHMZK.GGCFJ} and \href{https://github.com/david44hello/paper_log_sobolev_loop_spaces_einstein/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 10:20 UTC} --- v1: \href{https://github.com/david44hello/paper_log_sobolev_loop_spaces_einstein/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_log_sobolev_loop_spaces_einstein/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

Gross's logarithmic Sobolev inequality \cite{Gross1975} for Gaussian measures does not depend on the dimension, and it therefore holds on infinite-dimensional spaces, in particular for the Brownian bridge in Euclidean space. Loop spaces over curved manifolds are natural nonlinear spaces on which one can ask for the same inequality. Gross \cite{Gross1991} began this study on loop groups, where he proved the inequality with an additional potential term. Whether an inequality without a potential holds over non-flat manifolds has been, in the words of Lin and Wu \cite{LinWu2026sphere}, ``a fundamental problem'' for several decades. The answer depends on the manifold. The inequality fails over hyperbolic space \cite{LinWu2026hyp} and for certain metrics on the sphere \cite{Eberle2002,Eberle2003}, and for the round sphere it was proved only recently \cite{LinWu2026sphere}. In this paper we prove it for every compact simply connected Einstein manifold of positive Ricci curvature, and for every compact simply connected manifold whose Ricci curvature is sufficiently close to a positive constant. We first fix the setting.

Let $(M,g)$ be a compact connected smooth Riemannian manifold of dimension $d \ge 2$ without boundary, equipped with its Levi--Civita connection $\nabla^g$, Laplace--Beltrami operator $\Delta_g = \divg_g \nabla^g$, and Riemannian volume measure $\vol_g$. For $x, y \in M$ and $T > 0$, denote the free path space, pinned path space, and based loop space by
\[
W_x^T(M) = \{\omega \in C([0,T],M) : \omega(0) = x\}, \qquad L_{x,y}^T(M) = \{\omega \in W_x^T(M) : \omega(T) = y\},
\]
and $L_o^T(M) := L_{o,o}^T(M)$, endowed with the topology of uniform convergence. Let $X_t(\omega) = \omega(t)$ be the coordinate process with natural filtration $\cF_t = \sigma(X_s : 0 \le s \le t)$.

Let $\pi : O(M) \to M$ be the orthonormal frame bundle of $(M,g)$ and fix an initial frame $u_0 : \R^d \to T_x M$. If $H_1, \dots, H_d$ are the fundamental horizontal vector fields on $O(M)$ associated with the standard basis $(e_i)_{i=1}^d$ of $\R^d$ and $B$ is a standard $\R^d$-Brownian motion, the Stratonovich horizontal lift equation
\[
dU_t = \sum_{i=1}^d H_i(U_t) \circ dB_t^i, \qquad U_0 = u_0,
\]
defines a horizontal diffusion $U_t$ whose projection $X_t = \pi(U_t)$ is Brownian motion on $(M,g)$ with generator $\frac{1}{2}\Delta_g$ started at $x$, and $U_t u_0^{-1}$ is stochastic parallel translation along $X$ \cite[Propositions~3.2.1--3.2.2]{Hsu2002}. Let $P_x = P_x^g$ denote the Wiener law of $X$ on $W_x^T(M)$ and $p_t^g(x,y)$ its heat kernel with respect to $\vol_g$. Following the loop-space framework of \cite{Driver1994,GongMa1998,ChenLiWu2011,LinWu2026sphere}, the pinned Wiener measure (Brownian bridge law) $\mu_{x,y}^{T,g}$ on $L_{x,y}^T(M)$ is characterized for every $0 \le t < T$ and $F \in L^\infty(\cF_t, P_x)$ by
\begin{equation}\label{eq:bridge-def}
\E_{\mu_{x,y}^{T,g}}[F] = \E_{P_x^g}\!\left[F\,\frac{p_{T-t}^g(X_t, y)}{p_T^g(x,y)}\right]
\end{equation}
\cite[Theorem~2.3]{Driver1994}. Because $p_t^g > 0$ on $(0,\infty) \times M \times M$, $\mu_{x,y}^{T,g}|_{\cF_t}$ and $P_x^g|_{\cF_t}$ are equivalent for each $t < T$, so they share the same completed filtration $\cF_t$ and parallel frame $U_t$ on $[0,T)$.

Let $\cC = \cC(L_{x,y}^T(M))$ denote the algebra of smooth cylindrical functions of the form
\[
F(\omega) = f(\omega(s_1), \dots, \omega(s_m)), \qquad 0 < s_1 < \dots < s_m < T, \quad f \in C^\infty(M^m; \R),
\]
and use the same notation on $W_x^T(M)$ allowing $s_m = T$. Let
\[
\Hcm_T := \big\{h \in H^1([0,T]; \R^d) : h_0 = h_T = 0\big\}, \qquad \ip{h}{k}_{\Hcm_T} := \int_0^T \ip{\dot{h}_t}{\dot{k}_t}\,dt,
\]
be the Cameron--Martin space of the Euclidean Brownian bridge. For $F \in \cC$ and any continuous path $h : [0,T] \to \R^d$, the directional Malliavin derivative is
\begin{equation}\label{eq:malliavin-def}
D_h F := \sum_{i=1}^m \ip{\nabla_i^g f(X_{s_1}, \dots, X_{s_m})}{U_{s_i} h_{s_i}}_g = \sum_{i=1}^m \zeta_i(F) \cdot h_{s_i}, \qquad \zeta_i(F) := U_{s_i}^{-1}\nabla_i^g f(X_{s_1}, \dots, X_{s_m}).
\end{equation}
Restricting to $h \in \Hcm_T$, the Riesz representation theorem yields a unique gradient $DF \in \Hcm_T$ satisfying $D_h F = \ip{DF}{h}_{\Hcm_T}$ for all $h \in \Hcm_T$; explicitly, in terms of the bridge Green kernel $G_T(s,t) = s \wedge t - st/T$,
\begin{equation}\label{eq:green-grad}
(DF)_t = \sum_{i=1}^m G_T(s_i, t)\,\zeta_i(F), \qquad \norm{DF}_{\Hcm_T}^2 = \sum_{i,j=1}^m G_T(s_i, s_j)\,\zeta_i(F) \cdot \zeta_j(F).
\end{equation}
The pre-Dirichlet form $\cE_\nu(F) := \E_\nu[\norm{DF}_{\Hcm_T}^2]$ on $\cC$ (with $\nu = \mu_{x,y}^{T,g}$), which we refer to as the \emph{Levi--Civita (Ornstein--Uhlenbeck) Dirichlet form} (cf.\ \cite[Section~1]{LinWu2026sphere}), is closable in $L^2(\nu)$ for all $(x,y) \in M\times M$ and all $T > 0$. Indeed, at $T = 1$, closability for $x = y$ is \cite[Theorem~$4'$]{DriverRockner1992}, and for arbitrary $(x,y) \in M\times M$ it follows directly from Driver's pinned integration by parts theorem \cite[Theorems~2.3(2), 3.13 and eqs.~(3.27)--(3.28)]{Driver1994}: dividing the finite pinned measure of \cite{Driver1994} by $p_1^g(x,y)$ recovers \eqref{eq:bridge-def} and shows that the adjoint $D^*$ of $(D,\cC)$ contains all cylinder vector fields $f h$ ($f \in \cC$, $h \in C^1([0,1];\R^d)$ with $h_0 = h_1 = 0$), which form a total family in $L^2(\mu_{x,y}^{1,g};\Hcm_1)$; hence if $F_n \to 0$ in $L^2(\mu_{x,y}^{1,g})$ and $DF_n \to Z$ in $L^2(\mu_{x,y}^{1,g};\Hcm_1)$, pairing with $f h$ yields $Z = 0$ (cf.\ also \cite[Section~1.B]{ChenLiWu2011}). Time rescaling (Lemma~\ref{lem:rescaling}) extends closability to every $T > 0$; smooth normal contractions preserve the closed form and $D1 = 0$, so its closure $(\cE_\nu, \Ddom_\nu^{1,2})$ is a conservative symmetric Dirichlet form. For a probability measure $\nu$ and $0 \le G \in L^1(\nu)$, the relative entropy is $\Ent_\nu(G) := \E_\nu[G \log G] - \E_\nu[G]\log\E_\nu[G]$ (with $0\log 0 = 0$).

A logarithmic Sobolev inequality with a potential has the form
\[
\Ent_\nu(F^2) \le C\,\cE_\nu(F) + \E_\nu[W F^2]
\]
with a function $W \ge 0$. It is called defective if $W$ is constant, and tight if $W = 0$. To stress the difference from inequalities with an unbounded potential, we also call the tight inequality potential-free.

\subsection{Background and Prior Work}
On the free Wiener space $W_o^T(M)$ (with unrestricted terminal Cameron--Martin directions $h_0 = 0$), the Poincar\'e inequality was established by Fang \cite{Fang1994} and the logarithmic Sobolev inequality (LSI) by Aida--Elworthy \cite{AidaElworthy1995}, Hsu \cite{Hsu1997}, and Capitaine--Hsu--Ledoux \cite{CapitaineHsuLedoux1997}; extensions to noncompact manifolds and damped gradients appear in \cite{ElworthyLeJanLi1999,Wang2004,ChenWu2014,FangWu2017}.

Conditioning on the endpoint $X_T = o$ fundamentally alters both the measure and the geometry. On Euclidean space, the Brownian bridge is Gaussian and satisfies Gross's LSI \cite{Gross1975}. On a compact Riemannian manifold, however, topological and geometric obstructions arise immediately: simple connectivity is necessary for a global spectral gap on $L_o^T(M)$ \cite{Aida1998a,Eberle2002}, and even on $S^d$ equipped with suitably deformed metrics having regions of negative curvature, Eberle \cite{Eberle2002,Eberle2003} proved that the Poincar\'e inequality (and hence the LSI) can fail altogether. In the seminal paper \cite{Gross1991}, Leonard Gross established an LSI \emph{with an unbounded potential term} on based loop groups over compact Lie groups with bi-invariant metrics using right-invariant vector fields (pointwise group translations $\exp(\varepsilon h(t))\omega(t)$), while expressing doubt whether a potential-free LSI holds in that right-invariant setting \cite[p.~269 and Remark~4.20]{Gross1991}. For the Riemannian Levi--Civita (Ornstein--Uhlenbeck) Dirichlet form $\cE_{\mu_{o,o}^{T,g}}$ introduced via stochastic parallel translation \cite{Driver1992,Driver1994}, Gong and Ma \cite{GongMa1998} proved a potential LSI on arbitrary compact Riemannian manifolds, and Gong--R\"ockner--Wu \cite{GongRocknerWu2001} obtained a weighted Poincar\'e inequality on each homotopy component. On hyperbolic loop spaces, Aida \cite{Aida2000} and Chen--Li--Wu \cite{ChenLiWu2010} proved weighted and weak LSIs, and Lin--Wu \cite{LinWu2026hyp} showed that the potential-free LSI fails. Under positive Ricci curvature on compact simply connected manifolds, Aida \cite{Aida1998b} established the weak spectral gap property and Chen--Li--Wu \cite[Theorem~5.1]{ChenLiWu2011} proved a concrete weak Poincar\'e inequality uniform in $o \in M$.

Very recently, Lin and Wu \cite{LinWu2026sphere} proved the potential-free LSI on the based loop space $L_o^T(S^d)$ of the round unit sphere $S^d$ ($d \ge 2$, $T > 0$). Their proof uses three special features of the round sphere: (i) constant sectional curvature, which makes the curvature terms of an anticipative integration by parts formula explicit; (ii) the transitive action of $SO(d+1)$ by isometries, which shows that, for a uniformly distributed starting point, the endpoint is independent of the norm of the driving Brownian motion; and (iii) the chordal distance of $S^d \subset \R^{d+1}$, from which the endpoint weights are built. By a different method, a reduction to a dyadic partition, Liang \cite{Liang2027} proved the Poincar\'e inequality on round spheres.

\subsection{Main Results}
In this paper we remove all three sphere-specific assumptions and establish the tight potential-free logarithmic Sobolev inequality for the Levi--Civita Dirichlet form $\cE_{\mu_{o,o}^{T,g}}$ on three classes of compact simply connected manifolds: positive Einstein manifolds, manifolds with pinched positive Ricci curvature, and Riemannian symmetric spaces, which include all semisimple Lie groups with bi-invariant metrics. The pinching condition does not depend on $T$, and it holds on an open neighborhood, in the $C^2$ topology, of every positive Einstein metric.

\begin{theorem}[Positive Einstein Manifolds and Pinched Positive Ricci Curvature]\label{thm:main}
Let $(M,g)$ be a compact simply connected smooth Riemannian manifold of dimension $d \ge 2$. Suppose there exist constants $\kappa > 0$ and $\delta \in [0, \delta_0]$, where $\delta_0 := \frac{1}{400}$, such that
\begin{equation}\label{eq:ricci-pinch}
(1 - \delta)\,\kappa g \le \Ric_g \le (1 + \delta)\,\kappa g.
\end{equation}
In particular, \eqref{eq:ricci-pinch} holds with $\delta = 0$ for every compact simply connected positive Einstein manifold ($\Ric_g = \kappa g$, $\kappa > 0$), and requires no smallness condition on derivatives of curvature. Then for every $T > 0$, there exists a finite constant $C(M,g,T) < \infty$, independent of the base point $o \in M$, such that for all $o \in M$,
\begin{equation}\label{eq:tight-lsi}
\Ent_{\mu_{o,o}^{T,g}}(F^2) \le C(M,g,T)\,\cE_{\mu_{o,o}^{T,g}}(F), \qquad \forall F \in \Ddom_{\mu_{o,o}^{T,g}}^{1,2}.
\end{equation}
Moreover, without assuming simple connectivity, the defective logarithmic Sobolev inequality
\begin{equation}\label{eq:defective-lsi-xy}
\Ent_{\mu_{x,y}^{T,g}}(F^2) \le A(M,g,T)\,\cE_{\mu_{x,y}^{T,g}}(F) + B_{\mathrm{def}}(M,g,T)\,\norm{F}_{L^2(\mu_{x,y}^{T,g})}^2, \qquad F \in \Ddom_{\mu_{x,y}^{T,g}}^{1,2},
\end{equation}
holds for every compact connected $(M,g)$ satisfying \eqref{eq:ricci-pinch}, for all $T > 0$, with constants $A(M,g,T)$ and $B_{\mathrm{def}}(M,g,T)$ independent of both endpoints $(x,y) \in M \times M$.
\end{theorem}

For simply connected manifolds, Theorem~\ref{thm:main} covers every compact simply connected positive Einstein manifold (including all rank-one symmetric spaces $\mathbb{C}P^n, \mathbb{H}P^n, \mathbb{O}P^2$, compact simply connected simple Lie groups, homogeneous Einstein manifolds, Fano K\"ahler--Einstein manifolds, and inhomogeneous Sasaki--Einstein manifolds such as $Y^{p,q}$ and $L^{a,b,c}$ under their standard coprimality conditions) together with all metrics that satisfy \eqref{eq:ricci-pinch}, which include an open neighborhood, in the $C^2$ topology, of every such metric (for instance, sufficiently small Berger-sphere or cohomogeneity-one non-Einstein deformations). Non-simply-connected manifolds satisfying \eqref{eq:ricci-pinch} are treated in Corollary~\ref{cor:quotient}. The constant $C(M,g,T)$ may depend on $\norm{\nabla^g S_g}_\infty$, where $S_g$ is the scalar curvature, although the threshold $\delta_0$ does not.

Combining the positive Einstein case of Theorem~\ref{thm:main} with a tensorization principle for loop-space LSIs on Riemannian products (Proposition~\ref{prop:tensorization}) yields the tight potential-free LSI for the Levi--Civita Dirichlet form on all compact simply connected semisimple Lie groups---including reducible groups with arbitrary bi-invariant metrics whose simple factors carry distinct Einstein constants---and, more generally, on all compact simply connected Riemannian symmetric spaces. A compact Lie group with a bi-invariant metric is a symmetric space; we state this case separately because of its relation to \cite{Gross1991}.

\begin{theorem}[Compact Simply Connected Semisimple Lie Groups with the Levi--Civita Gradient]\label{thm:gross}
Let $G$ be any compact simply connected semisimple Lie group equipped with an arbitrary bi-invariant Riemannian metric $g$. Then for every $T > 0$, there exists a finite constant $C(G,g,T) < \infty$ such that for all $o \in G$, the pinned Wiener measure $\mu_{o,o}^{T,g}$ on $L_o^T(G)$ satisfies the tight potential-free logarithmic Sobolev inequality \eqref{eq:tight-lsi} for the Levi--Civita Dirichlet form $\cE_{\mu_{o,o}^{T,g}}$.
\end{theorem}

\begin{remark}[Distinction from Gross's right-invariant gradient]\label{rem:gross-gradient}
On based loops over a compact simply connected semisimple Lie group $G$ with a bi-invariant metric, Theorem~\ref{thm:gross} uses the Levi--Civita parallel gradient \eqref{eq:malliavin-def}--\eqref{eq:green-grad} (as in \cite{Driver1994,GongMa1998,Aida1998a,ChenLiWu2011,LinWu2026sphere}). By contrast, Gross \cite[(1.1) and (4.1)--(4.3)]{Gross1991} varies a path by pointwise right-invariant group translations $\exp(\varepsilon h(t))X_t$, which arise from the right-invariant frame rather than Levi--Civita parallel translation. In right coordinates, Levi--Civita differentiation of right-invariant vector fields gives $\nabla_X Y = -\frac{1}{2}[X,Y]$, so on a non-abelian group the two parallel transports differ by a time-dependent random orthogonal frame rotation that need not preserve the mixed terms in \eqref{eq:green-grad}. Theorem~\ref{thm:gross} therefore settles the Levi--Civita analogue of the loop-group LSI question motivated by \cite{Gross1991}, and makes no assertion about the potential-free inequality for Gross's right-invariant gradient.
\end{remark}

\begin{theorem}[Compact Simply Connected Symmetric Spaces]\label{thm:symmetric}
Let $(M,g)$ be any compact simply connected Riemannian symmetric space of dimension $d \ge 2$. Then for every $T > 0$, there exists a finite constant $C(M,g,T) < \infty$ such that for all $o \in M$, $\mu_{o,o}^{T,g}$ satisfies the tight potential-free logarithmic Sobolev inequality \eqref{eq:tight-lsi}.
\end{theorem}

When $\pi_1(M) \neq \{1\}$, the full loop space $L_o^T(M)$ is disconnected and no global Poincar\'e or logarithmic Sobolev inequality can hold because indicator functions of connected components have zero Malliavin gradient \cite{Aida1998a}. Passing to the compact simply connected universal Riemannian cover (guaranteed compact by the Bonnet--Myers theorem or finiteness of $\pi_1(M)$) yields the inequality on the component of contractible loops. For the conditioned measure $\nu = \mu_{o,o}^{T,0}$ in the following corollary, we define $\cE_\nu$ on $\cC$ by the same formula as above. This form is closable, because lifting loops to the universal cover identifies it with a restriction of a closable form (Section~\ref{subsec:applications}), and $\Ddom_\nu^{1,2}$ denotes the domain of its closure.

\begin{corollary}[Non-Simply-Connected Quotients]\label{cor:quotient}
Let $(M,g)$ be a compact connected Riemannian manifold (not necessarily simply connected) of dimension $d \ge 2$ that satisfies \eqref{eq:ricci-pinch}, or is a compact semisimple Lie group with an arbitrary bi-invariant metric (such as $\mathrm{SO}(n)$ for $n \ge 3$ or $\mathrm{PSU}(n)$ for $n \ge 2$), or is a compact symmetric space with finite fundamental group (such as $\R P^d$ for $d \ge 2$). Let $L_{o,0}^T(M) \subset L_o^T(M)$ be the connected component of contractible loops based at $o$, and let $\mu_{o,o}^{T,0}(\cdot) := \mu_{o,o}^{T,g}(\cdot \mid L_{o,0}^T(M))$. Then for every $T > 0$, $\mu_{o,o}^{T,0}$ satisfies the tight potential-free logarithmic Sobolev inequality \eqref{eq:tight-lsi} (with the conditioned measure $\mu_{o,o}^{T,0}$ in place of the full law $\mu_{o,o}^{T,g}$) for the Levi--Civita Dirichlet form with a constant $C(M,g,T)$ independent of $o \in M$.
\end{corollary}

By standard theory of symmetric Dirichlet forms \cite{Gross1975,BobkovGotze1999,BGL2014}, the tight potential-free LSI \eqref{eq:tight-lsi} implies three classical analytic consequences immediately.

\begin{corollary}[Hypercontractivity, Spectral Gap, and Gaussian Concentration]\label{cor:consequences}
Assume either that $(M,g)$ satisfies the simply connected hypotheses of Theorem~\ref{thm:main}, Theorem~\ref{thm:gross}, or Theorem~\ref{thm:symmetric}, in which case set $\mu := \mu_{o,o}^{T,g}$, or that $(M,g)$ satisfies the hypotheses of Corollary~\ref{cor:quotient}, in which case set $\mu := \mu_{o,o}^{T,0}$. Let $C = C(M,g,T)$ be the tight LSI constant in \eqref{eq:tight-lsi}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Hypercontractivity)} The loop-space Ornstein--Uhlenbeck semigroup $(P_t)_{t \ge 0}$ associated with $(\cE_\mu, \Ddom_\mu^{1,2})$, whose generator $L$ is given by $\cE_\mu(F,G) = -\E_\mu[F\,LG]$, satisfies $\norm{P_t F}_{L^q(\mu)} \le \norm{F}_{L^p(\mu)}$ for all $1 < p \le q < \infty$ and $t \ge \frac{C}{4}\log\frac{q-1}{p-1}$.
\item \textup{(Spectral gap)} $\Var_\mu(F) \le \frac{C}{2}\,\cE_\mu(F)$ for all $F \in \Ddom_\mu^{1,2}$.
\item \textup{(Gaussian concentration)} Every $F \in \Ddom_\mu^{1,2}$ with $\norm{DF}_{\Hcm_T} \le 1$ $\mu$-a.s.\ satisfies $\E_\mu[e^{\alpha (F - \E_\mu[F])}] \le e^{C\alpha^2/4}$ for all $\alpha \in \R$ and $\mu(F - \E_\mu[F] \ge r) \le e^{-r^2/C}$ for all $r > 0$.
\end{enumerate}
\end{corollary}

\subsection{Idea of the Proof}\label{subsec:idea}
After rescaling, loops have duration one, and the Ricci curvature of the rescaled metric is $2\lambda$ with $\lambda = \frac{1}{2}T\kappa$ in the Einstein case. Let $F$ be a smooth cylinder function with $\E_\mu[F^2] = 1$, where $\mu$ is the bridge measure.

\paragraph{Reduction to Wiener measure.} The bridge measure is singular with respect to Wiener measure $P$. Following Lin and Wu \cite{LinWu2026sphere}, we replace it by a probability measure $dQ = R\,dP$, where $R$ is proportional to $(1 + F^2)V^2$ and the weight $V$ depends only on the position $X_c$ at a time $c < 1$ and concentrates at the endpoint as $c \uparrow 1$. The entropy of $F^2$ under $\mu$ is then at most $2H + C$, where $H$ is the entropy of $R$ after subtraction of its divergent part $\frac{d}{2}\log\frac{1}{1-c}$. So we have to bound $H$ by a multiple of the energy of $F$ plus a constant.

\paragraph{Two integration by parts formulas.} Let $b$ be the Brownian motion in $\R^d$ that drives the path, and let $a$ be the difference between $b$ and a Euclidean bridge that is driven by the Brownian motion of $Q$. Then $a_t = h_t + t b_c$ for $t \le c$, where $h$ vanishes at both ends of the loop, so the derivative of $R$ in the direction $h$ is controlled by the energy of $F$ and the norm of $h$. The direction $a$ is adapted, and the classical formula of Fang and Driver applies to it. The direction $t b_c$ looks into the future and needs an anticipative formula. In this formula the full curvature tensor appears only through a contraction, which leaves the Ricci curvature and, by the second Bianchi identity, a quarter of the gradient of the scalar curvature. In the Einstein case the gradient vanishes, and the two formulas together give
\[
2H + N \le \Big(1 - \frac{\lambda}{2}\Big)B + \text{(terms controlled by the energy of $F$ and by $\sqrt{N}$ and $\sqrt{B}$)},
\]
where $N = \E_Q[\norm{h}^2]$ and $B = \E_Q[\abs{b_c}^2]$. On the other hand, $\alpha B \le 2H + C_\alpha$ for every $\alpha < 1$. Because $\lambda > 0$, the two inequalities bound $B$, $N$, and $H$. This is the first place where the positivity of the Ricci curvature is used.

\paragraph{Independence without symmetry.} Our proof of $\alpha B \le 2H + C_\alpha$ uses, on a short final time interval, that for a uniformly distributed starting point the endpoint of the path is independent of the norm of the increment of $b$. On the round sphere this follows from rotations. On a general manifold we use that the horizontal vector fields preserve the volume of the orthonormal frame bundle. If the initial frame is random, distributed according to this volume, and independent of the driving path, then the frame at the endpoint is independent of the whole driving path.

\paragraph{The damped bridge method.} If the Ricci curvature deviates from $2\lambda$ by at most $2\delta\lambda$, the argument above produces errors of size $\delta\lambda N$, which are too large when $T$, and hence $\lambda$, is large. For $\lambda \ge 1$ we therefore replace the Euclidean bridge by an Ornstein--Uhlenbeck bridge with damping rate $\lambda$, the Brownian motion $b_t$ by $Y_t = \int_0^t e^{-\lambda(t-s)}\,db_s$, and the direction $t b_c$ by $\frac{\sinh(\lambda t)}{\sinh(\lambda c)}\,Y_c$. Then the additional quantity $K_\lambda = \lambda^2\,\E_Q\int_0^c \abs{h_t}^2\,dt$ appears on the left-hand side, and all quadratic errors are at most $18\,\delta\,(N + K_\lambda + B_\lambda)$, where $B_\lambda$ is the damped and normalized version of $B$. No factor $\lambda$ is left in the quadratic errors, and the estimate closes for $\delta \le 1/400$ and every $\lambda \ge 1$. We call this the \emph{damped bridge method}. For $\lambda \le 1$ the undamped argument is sufficient.

\paragraph{From the defective to the tight inequality.} So far we have the inequality with an additional multiple of $\norm{F}_{L^2(\mu)}^2$, for all pairs of endpoints and without simple connectivity. If $M$ is simply connected, the weak Poincar\'e inequality of Chen, Li, and Wu \cite{ChenLiWu2011}, which also needs positive Ricci curvature, removes this term for based loops.

\subsection{Relation to the Work of Lin and Wu, and New Mechanisms}\label{subsec:new}
This paper builds on Lin and Wu \cite{LinWu2026sphere}. From them we take the time rescaling, the endpoint-weighted Wiener measures and their comparison lemmas, the pairing of an adapted with an anticipative integration by parts formula, the splitting of the time interval in the proof of exponential integrability, the subtraction of a Euclidean bridge with its energy identity, the closure of the estimate in the Einstein case, and the use of the weak Poincar\'e inequality at the end. Four mechanisms are new. For general positive Einstein manifolds we use (1) to (3), and for pinched Ricci curvature and large $T$ we also use (4):
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Self-contained $O(M)$ variation calculus, adapted-drift Girsanov, and exact Ricci--Bianchi cancellation} (Section~\ref{sec:ibp}): Using a Nash isometric embedding to prove Driver's variation theorem in $L^2(P_x)$ from first principles, a Girsanov change of measure for the perturbed process handling \emph{random} adapted drifts $w_s$ when $\Ric$ is non-constant, and the contracted second Bianchi identity $\divg\Ric = \frac{1}{2}dS$, we derive a universal anticipative IBP formula for arbitrary $C^1$ profiles $\phi$ with $\phi(0) = 0$ and arbitrary constants $\gamma \ge 0$, in which the full Riemann curvature contracts to $\Ric$ plus a scalar-curvature gradient $\frac{1}{4}\nabla S$ (which vanishes identically on Einstein manifolds and enters only subquadratically on general manifolds).
\item \emph{Augmented-space semigroup symmetry on $O(M)\times\R^d$} (Section~\ref{sec:reversal-weights}): Without any isometries on $M$, Cartan's structural equations show $\divg_{\tilde\sigma}(H_i) \equiv 0$ for the Liouville measure $\tilde\sigma$ on $O(M)$. Semigroup symmetry on $O(M)\times\R^d$ and finite-partition induction prove that when the initial frame $U_0 \sim \tilde\sigma$ is independently Liouville distributed, $U_\ell \sim \tilde\sigma$ is independent of the \emph{entire} anti-development path $(b_t)_{0 \le t \le \ell}$, yielding uniform exponential integrability for both $\abs{b_c}^2$ and the Ornstein--Uhlenbeck anti-development $\abs{Y_c^{(\lambda)}}^2$.
\item \emph{Smooth cutoff squared-distance endpoint weights} (Section~\ref{sec:reversal-weights}): Truncating $d_{\hatg}(z,y)^2$ smoothly inside half the injectivity radius yields global $C^\infty$ weights with universal gradient bound $\norm{D\log V^2}_{\Hcm}^2 \le 12 d^2$ and uniform volume asymptotics over all endpoints $(x,y) \in M\times M$.
\item \emph{The damped bridge method} (Section~\ref{sec:defective-lsi}): On non-Einstein pinched metrics, the undamped Euclidean bridge of \cite{LinWu2026sphere} produces a perturbation $O(\delta T\kappa N)$ that blows up as $T \to \infty$. For $\lambda = \frac{1}{2}T\kappa \ge 1$, replacing $(b_t, Z_t, t b_c)$ by the OU anti-development $Y_t^{(\lambda)}$, OU bridge $Z_t^\lambda$, and profile $\phi(t) = \sinh(\lambda t)/\sinh(\lambda c)$ places $N + K_\lambda$ (where $K_\lambda := \lambda^2 \E_Q\int_0^c \abs{h_t}^2\,dt$) on the left-hand side and cancels every factor of $\lambda$ in all quadratic error terms, yielding the $T$-independent, dimension-free pinching threshold $\delta_0 = \frac{1}{400}$.
\end{enumerate}
Finally, Section~\ref{sec:tight-tensor} gives a direct, elementary upgrade from the defective LSI and Chen--Li--Wu's weak Poincar\'e inequality \cite[Theorem~5.1]{ChenLiWu2011} to the tight LSI via truncation and Rothaus's lemma \cite[Lemma~9]{Rothaus1985}, proves Riemannian product tensorization, and deduces Theorems~\ref{thm:gross} and \ref{thm:symmetric} and Corollaries~\ref{cor:quotient}--\ref{cor:consequences}.

\section{Frame-Bundle Variation Calculus and Ricci--Bianchi Integration by Parts}\label{sec:ibp}

In this section we reduce to unit time via metric rescaling and establish self-contained adapted and anticipative integration by parts formulas for Brownian motion on an arbitrary compact connected Riemannian manifold $(M,g)$ of dimension $d \ge 2$.

\Needspace{8\baselineskip}
\subsection{Time Rescaling and Orthonormal Frame Bundle Conventions}\label{subsec:rescaling}

\begin{lemma}[Time Rescaling]\label{lem:rescaling}
Let $(M,g)$ be a compact connected Riemannian manifold ($d \ge 2$), $x,y \in M$, and $T > 0$. Define the rescaled metric $\hatg := T^{-1}g$ and the path rescaling $(\tau_T \omega)(t) := \omega(Tt)$ for $t \in [0,1]$. Writing $\mu_{x,y}^{T,g}$ and $\hatmu_{x,y} := \mu_{x,y}^{1,\hatg}$, we have
\[
(\tau_T)_\# \mu_{x,y}^{T,g} = \hatmu_{x,y}, \qquad \cE_{\mu_{x,y}^{T,g}}(F \circ \tau_T) = \cE_{\hatmu_{x,y}}(F) \qquad \forall F \in \Ddom_{\hatmu_{x,y}}^{1,2},
\]
and pullback by $\tau_T$ is a Hilbert-space isometry from $\Ddom_{\hatmu_{x,y}}^{1,2}$ onto $\Ddom_{\mu_{x,y}^{T,g}}^{1,2}$ preserving the entropy functional $\Ent(F^2)$.
\end{lemma}

\begin{proof}
The argument follows the rescaling reduction of \cite[Lemma~2.1 and eqs.~(2.1)--(2.2)]{LinWu2026sphere} on general compact manifolds. Under $\hatg = T^{-1}g$ we have $\Delta_{\hatg} = T\Delta_g$, $\vol_{\hatg} = T^{-d/2}\vol_g$, and $p_t^{\hatg}(z,w) = T^{d/2} p_{Tt}^g(z,w)$, so $(X_{Ts})_{0\le s\le 1}$ under $P_x^g$ has law $P_x^{\hatg}$. Applying \eqref{eq:bridge-def} to any bounded $\cF_t$-measurable $F$ ($t < 1$) yields $(\tau_T)_\# \mu_{x,y}^{T,g} = \hatmu_{x,y}$. Since constant rescaling preserves the Levi--Civita connection, if $U_s$ is a $g$-orthonormal parallel frame along $X_s$, then $\widehat{U}_t := \sqrt{T}\,U_{Tt}$ is a $\hatg$-orthonormal parallel frame along $\tau_T X$. The map $J_T : \Hcm_1 \to \Hcm_T$, $(J_T h)_s := \sqrt{T}\,h_{s/T}$, is an isometry satisfying $\widehat{U}_t h_t = U_{Tt}(J_T h)_{Tt}$, and $\nabla^{\hatg} f = T\nabla^g f$. Hence for every smooth cylinder $F$ on $L_{x,y}^1(M)$,
\[
\ip{D(F \circ \tau_T)}{J_T h}_{\Hcm_T} = D_{J_T h}(F \circ \tau_T) = (D_h F)\circ \tau_T = \ip{(DF)\circ\tau_T}{h}_{\Hcm_1},
\]
so $D(F \circ \tau_T) = J_T((DF)\circ\tau_T)$. Extending from the cylinder core $\cC$ to the completions (and deducing closability at time $T$ from the unit-time closability established in Section~\ref{sec:intro} via \cite{DriverRockner1992,Driver1994}) completes the proof.
\end{proof}

By Lemma~\ref{lem:rescaling}, throughout Sections~\ref{sec:ibp}--\ref{sec:defective-lsi} we work at unit time on $(M,\hatg)$ and write $\Hcm := \Hcm_1$, $\sigma := \vol_{\hatg}$, $\bar{\sigma} := \sigma(M)^{-1}\sigma$, $\nabla := \nabla^{\hatg}$, $p_t := p_t^{\hatg}$, $P_x := P_x^{\hatg}$, $\mu_{x,y} := \mu_{x,y}^{1,\hatg}$, and $U_t$ for the $\hatg$-orthonormal parallel frame. Under $\hatg = T^{-1}g$, the Levi--Civita connection, $(1,3)$-Riemann curvature tensor $R(X,Y)Z = \nabla_X\nabla_Y Z - \nabla_Y\nabla_X Z - \nabla_{[X,Y]}Z$, and $(0,2)$-Ricci tensor $\Ric(Y,Z) = \tr(X \mapsto R(X,Y)Z)$ are scale-invariant, whereas the Ricci endomorphism $\Ric_{\hatg}^\sharp$ ($\hatg(\Ric_{\hatg}^\sharp X,Y) = \Ric(X,Y)$) and scalar curvature $S_{\hatg} = \tr(\Ric_{\hatg}^\sharp)$ scale as
\begin{equation}\label{eq:ricci-scaling}
\Ric_{\hatg}^\sharp = T\,\Ric_g^\sharp, \qquad S_{\hatg} = T\,S_g, \qquad \nabla^{\hatg} S_{\hatg} = T^2\,\nabla^g S_g.
\end{equation}
In particular, the pinching condition \eqref{eq:ricci-pinch} is equivalent to
\begin{equation}\label{eq:E-bound}
\norm{E(u)}_{\op} \le \varepsilon := \delta \lambda, \qquad \text{where } \lambda := \frac{1}{2}T\kappa > 0, \quad E(u) := \frac{1}{2}\Ric_u - \lambda\Id \in \Sym(\R^d),
\end{equation}
with $\Ric_u := u^{-1}\Ric_{\hatg}^\sharp(\pi(u))u$. Note that $\varepsilon/\lambda = \delta$ is independent of $T$.

Let $\pi : O(M) \to M$ be the orthonormal frame bundle of $(M,\hatg)$, with canonical solder form $\theta \in \Omega^1(O(M); \R^d)$ ($\theta_u(\tilde X) = u^{-1}\pi_*\tilde X$), Levi--Civita connection $1$-form $\omega \in \Omega^1(O(M); \so(d))$, fundamental horizontal vector fields $H_1, \dots, H_d$ ($\theta(H_i) = e_i$, $\omega(H_i) = 0$), and fundamental vertical vector fields $V_A(u) := \frac{d}{dt}\big|_{t=0} u e^{tA}$ ($A \in \so(d)$, $\theta(V_A) = 0$, $\omega(V_A) = A$). Define the equivariant curvature operator $\Omega_u : \R^d \times \R^d \to \so(d)$ by
\[
\Omega_u(v,w)z := u^{-1} R(uv, uw)(uz) \qquad (u \in O(M),\ v,w,z \in \R^d).
\]
By Cartan's structural equations $d\theta + \omega\wedge\theta = 0$ and $d\omega + \omega\wedge\omega = \Omega$ together with equivariance $(R_K)_* H_v(u) = H_{K^{-1}v}(uK)$ ($K \in O(d)$) \cite{KobayashiNomizu1963}, we have the exact Lie brackets
\begin{equation}\label{eq:lie-brackets}
[H_a, H_b] = -V_{\Omega(e_a, e_b)}, \qquad [V_A, H_b] = H_{Ae_b} = \sum_{a=1}^d A_{ab} H_a \qquad (A \in \so(d)),
\end{equation}
and the exact Ricci contraction identity: for all $u \in O(M)$ and $w \in \R^d$,
\begin{equation}\label{eq:ricci-contraction}
\sum_{j=1}^d \Omega_u(e_j, w)^\top e_j = -\sum_{j=1}^d \Omega_u(e_j, w) e_j = \sum_{j=1}^d \Omega_u(w, e_j) e_j = \Ric_u w,
\end{equation}
since $\ip{\sum_j \Omega_u(e_j, w)^\top e_j}{z} = \sum_j \hatg(R(u e_j, uw)(uz), u e_j) = \Ric(uw, uz) = \ip{\Ric_u w}{z}$.

For fixed $x \in M$ and $u_0 \in O_x(M)$, let $U_t$ solve the Stratonovich horizontal lift equation
\begin{equation}\label{eq:horiz-sde}
dU_t = \sum_{i=1}^d H_i(U_t) \circ db_t^i, \qquad U_0 = u_0, \qquad X_t := \pi(U_t),
\end{equation}
driven by a standard $\R^d$-Brownian motion $b$. Then $b_t = \int_0^t U_s^{-1}\circ dX_s$ is the anti-development of $X$, and up to $P_x$-null sets the completed filtrations coincide: $\cF_t = \overline{\sigma(X_s : s \le t)}^{P_x} = \overline{\sigma(b_s : s \le t)}^{P_x}$ \cite[Section~2.3]{Hsu2002}.

\subsection{\texorpdfstring{Self-Contained $L^2(P_x)$ Variation Theorem on $O(M)$}{Self-Contained L2(Px) Variation Theorem on O(M)}}\label{subsec:variation}

Adapting the perturbation framework of \cite{Driver1992} and \cite[Lemmas~2.2--2.3 and eqs.~(2.3)--(2.7)]{LinWu2026sphere} (which introduced $q_t$, $\exp(\varepsilon q_t)$, the perturbed anti-development $b^\varepsilon$, fourth-moment bounds, and the $J$-identity on $S^d$ using constant sectional curvature and importing convergence in probability), we establish below a self-contained $L^2(P_x)$ variation theorem with explicit rate via Nash embedding, a random-drift Girsanov quasi-invariance lemma for the perturbed process, and the exact Ricci--Bianchi contraction for arbitrary compact manifolds.

Fix $0 < c < 1$ and let $a_t = \int_0^t \dot{a}_s\,ds$ ($0 \le t \le c$) be an $(\cF_t)$-adapted process with uniformly bounded predictable derivative $\dot{a} : [0,c]\times\Omega \to \R^d$, $\norm{\dot{a}}_\infty < \infty$. Define the $\so(d)$-valued continuous semimartingale $q_t$ and bounded adapted drift $w_t$ on $[0,c]$ by
\begin{equation}\label{eq:qw-def}
q_t := \int_0^t \Omega_{U_s}(a_s, \circ db_s), \qquad w_t := \dot{a}_t + \frac{1}{2}\Ric_{U_t} a_t.
\end{equation}
For $\varepsilon \in \R$, put
\begin{equation}\label{eq:perturbed-b}
O_t^\varepsilon := \exp(\varepsilon q_t) \in SO(d), \qquad b_t^\varepsilon := \int_0^t O_s^\varepsilon\,db_s + \varepsilon\int_0^t w_s\,ds, \qquad 0 \le t \le c,
\end{equation}
and let $U_t^\varepsilon \in O(M)$ be the unique strong solution to $dU_t^\varepsilon = \sum_{i=1}^d H_i(U_t^\varepsilon) \circ d(b_t^\varepsilon)^i$, $U_0^\varepsilon = u_0$, with $X_t^\varepsilon := \pi(U_t^\varepsilon)$.

\begin{lemma}[Moments of $q_t$ and It\^o Form of $q_t \circ db_t$]\label{lem:moments-ito}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $p \ge 2$, we have $\E_x\!\left[\sup_{0\le t\le c} \norm{q_t}_{\HS}^p\right] < \infty$, and pointwise on $[0,c]$,
\[
\norm{O_t^\varepsilon - \Id}_{\HS} \le \abs{\varepsilon}\norm{q_t}_{\HS}, \qquad \norm{\varepsilon^{-1}(O_t^\varepsilon - \Id) - q_t}_{\HS} \le \tfrac{1}{2}\abs{\varepsilon}\norm{q_t}_{\HS}^2.
\]
\item The Stratonovich integral $q_t \circ db_t$ satisfies the exact It\^o identity
\begin{equation}\label{eq:q-circ-db}
q_t \circ db_t = q_t\,db_t + \frac{1}{2}\Ric_{U_t} a_t\,dt, \qquad \text{so } \dot{a}_t\,dt + q_t \circ db_t = q_t\,db_t + w_t\,dt.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Because $a_s = \int_0^s \dot{a}_r\,dr$ has finite variation, $d\ip{a}{b}_s = 0$, so converting the Stratonovich integral $q_t = \sum_{m=1}^d \int_0^t \Omega_{U_s}(a_s, e_m)\circ db_s^m$ to It\^o form differentiates only $U_s$:
\begin{equation}\label{eq:q-ito}
q_t = \sum_{m=1}^d \int_0^t \Omega_{U_s}(a_s, e_m)\,db_s^m + \frac{1}{2}\sum_{m=1}^d \int_0^t \big((H_m \Omega)(\cdot, e_m)\big)(U_s)(a_s)\,ds.
\end{equation}
By compactness of $O(M)$ and boundedness of $a$, both integrands are uniformly bounded, so the Burkholder--Davis--Gundy (BDG) inequality gives $\E_x[\sup_{t\le c}\norm{q_t}_{\HS}^p] < \infty$ for all $p \ge 2$. Since $q_t \in \so(d)$ has purely imaginary eigenvalues, $\abs{e^{i\varepsilon\theta}-1} \le \abs{\varepsilon\theta}$ and $\abs{e^{i\varepsilon\theta}-1-i\varepsilon\theta} \le \frac{1}{2}\varepsilon^2\theta^2$ yield both Hilbert--Schmidt bounds.

(ii) From \eqref{eq:q-ito}, the martingale part of $q_t^{im}$ is $\sum_{l=1}^d \int_0^t \ip{e_i}{\Omega_{U_s}(a_s, e_l)e_m}\,db_s^l$, so
\begin{align*}
(q_t \circ db_t)^i &= (q_t\,db_t)^i + \frac{1}{2}\sum_{m=1}^d d\ip{q^{im}}{b^m}_t \\
&= (q_t\,db_t)^i + \frac{1}{2}\sum_{m=1}^d \ip{e_i}{\Omega_{U_t}(a_t, e_m)e_m}\,dt = (q_t\,db_t)^i + \frac{1}{2}(\Ric_{U_t} a_t)^i\,dt,
\end{align*}
using \eqref{eq:ricci-contraction}. Adding $\dot{a}_t\,dt$ gives \eqref{eq:q-circ-db}.
\end{proof}

The following result establishes Driver's variation theorem \cite{Driver1992,FangWu2017} directly in $L^2(P_x)$ on arbitrary compact Riemannian manifolds with an explicit rate, without invoking external convergence-in-probability theorems.

\begin{theorem}[$L^2(P_x)$ Variation Theorem on $O(M)$]\label{thm:variation}
Let $\Psi = \psi(X_{t_1}, \dots, X_{t_m})$ ($0 < t_1 < \dots < t_m \le c$, $\psi \in C^\infty(M^m;\R)$) be a smooth cylinder and put $\Psi^\varepsilon := \psi(X_{t_1}^\varepsilon, \dots, X_{t_m}^\varepsilon)$. Then
\[
\lim_{\varepsilon \to 0} \frac{\Psi^\varepsilon - \Psi}{\varepsilon} = D_a \Psi = \sum_{i=1}^m \ip{\nabla_i \psi(X_{t_1}, \dots, X_{t_m})}{U_{t_i} a_{t_i}}_{\hatg} \qquad \text{in } L^2(P_x),
\]
with rate $\E_x[\abs{\varepsilon^{-1}(\Psi^\varepsilon - \Psi) - D_a \Psi}^2] = O(\varepsilon^2)$.
\end{theorem}

\begin{proof}
By the Nash isometric embedding theorem \cite{Nash1956}, fix a smooth isometric embedding $\iota : (M,\hatg) \hookrightarrow \R^N$ and identify $O(M)$ with the compact smooth submanifold
\[
O(M) = \big\{(x,u) \in \R^N \times \R^{N\times d} : x \in M,\ u e_i \in T_x M,\ u^\top u = \Id_d\big\} \subset \R^K, \qquad K := N(d+1).
\]
Extend $H_1, \dots, H_d$ smoothly to compactly supported vector fields $\widetilde{H}_1, \dots, \widetilde{H}_d \in C_c^\infty(\R^K; \R^K)$, and set $\widetilde{H}_0(z) := \frac{1}{2}\sum_{i=1}^d (D\widetilde{H}_i)(z)\widetilde{H}_i(z) \in C_c^\infty(\R^K; \R^K)$.

Write $Z_t^\varepsilon := (X_t^\varepsilon, U_t^\varepsilon) \in O(M) \subset \R^K$ and $Z_t := Z_t^0$. Since $O_t^\varepsilon \in SO(d)$ is orthogonal, $d\ip{(b^\varepsilon)^i}{(b^\varepsilon)^k}_t = \delta_{ik}\,dt$ is independent of $\varepsilon$. Thus the Stratonovich-to-It\^o drift is $\widetilde{H}_0(Z_t^\varepsilon)\,dt$ for all $\varepsilon$, and $Z_t^\varepsilon$ solves the globally bounded, globally Lipschitz It\^o SDE
\begin{equation}\label{eq:embedded-ito}
dZ_t^\varepsilon = \sum_{i=1}^d \widetilde{H}_i(Z_t^\varepsilon)\,d(b_t^\varepsilon)^i + \widetilde{H}_0(Z_t^\varepsilon)\,dt, \qquad Z_0^\varepsilon = (x, u_0).
\end{equation}

\emph{Step 1 ($L^4$ Gronwall/BDG bound).} Subtracting \eqref{eq:embedded-ito} at $\varepsilon = 0$ from \eqref{eq:embedded-ito} at $\varepsilon$, decomposing $d(b_s^\varepsilon)^i = \sum_l (O_s^\varepsilon)_{il}\,db_s^l + \varepsilon w_s^i\,ds$, and setting $m_\varepsilon(t) := \E_x[\sup_{0\le r\le t}\abs{Z_r^\varepsilon - Z_r}^4]$, the BDG inequality ($p=4$), Lipschitz boundedness of $\widetilde{H}_i, \widetilde{H}_0$, boundedness of $w$, and Lemma~\ref{lem:moments-ito}(i) yield
\[
m_\varepsilon(t) \le C\int_0^t m_\varepsilon(s)\,ds + C\int_0^t \E_x[\norm{O_s^\varepsilon - \Id}_{\HS}^4]\,ds + C\varepsilon^4 \le C\int_0^t m_\varepsilon(s)\,ds + C\varepsilon^4.
\]
Gronwall's inequality gives
\begin{equation}\label{eq:L4-bound}
\E_x\!\left[\sup_{0\le t\le c} \abs{Z_t^\varepsilon - Z_t}^4\right] \le C\varepsilon^4.
\end{equation}

\emph{Step 2 ($L^2$ convergence to the linearized It\^o SDE).} Let $W_t \in \R^K$ solve the linear It\^o SDE
\begin{equation}\label{eq:linearized-ito}
dW_t = \sum_{i=1}^d (D\widetilde{H}_i)(Z_t)W_t\,db_t^i + (D\widetilde{H}_0)(Z_t)W_t\,dt + \sum_{i=1}^d \widetilde{H}_i(Z_t)\big((q_t\,db_t)^i + w_t^i\,dt\big), \qquad W_0 = 0.
\end{equation}
Set $D_t^\varepsilon := \varepsilon^{-1}(Z_t^\varepsilon - Z_t) - W_t$. Expanding $\varepsilon^{-1}(\widetilde{H}_i(Z_s^\varepsilon) - \widetilde{H}_i(Z_s)) = (D\widetilde{H}_i)(Z_s)\varepsilon^{-1}(Z_s^\varepsilon - Z_s) + R_i^\varepsilon(s)$ with $\abs{R_i^\varepsilon(s)} \le C\abs{\varepsilon}^{-1}\abs{Z_s^\varepsilon - Z_s}^2$ (and similarly for $\widetilde{H}_0$), and writing $(O_s^\varepsilon)_{il} = \delta_{il} + (O_s^\varepsilon - \Id)_{il}$, every non-homogeneous remainder in $D_t^\varepsilon$ has $L^2(P_x)$-norm $O(\abs{\varepsilon})$ by \eqref{eq:L4-bound}, Lemma~\ref{lem:moments-ito}(i), and Cauchy--Schwarz. Applying BDG ($p=2$) and Gronwall gives $\E_x[\sup_{0\le t\le c}\abs{D_t^\varepsilon}^2] \le C\varepsilon^2$.

\emph{Step 3 (Geometric identification of $W_t$).} Define $Y_t := \sum_{a=1}^d a_t^a H_a(Z_t) - V_{q_t}(Z_t) \in T_{Z_t} O(M) \subset \R^K$. To convert \eqref{eq:linearized-ito} to Stratonovich form, note that
\[
\sum_{b=1}^d (D\widetilde{H}_b)(Z_t) W_t \circ db_t^b = \sum_{b=1}^d (D\widetilde{H}_b)(Z_t) W_t\,db_t^b + (D\widetilde{H}_0)(Z_t) W_t\,dt + \frac{1}{2}\sum_{a,b=1}^d (D\widetilde{H}_b)(Z_t)\widetilde{H}_a(Z_t)(q_t)_{ab}\,dt,
\]
while by \eqref{eq:q-circ-db},
\begin{align*}
\sum_{a=1}^d \widetilde{H}_a(Z_t)\circ (q_t \circ db_t)^a
&= \sum_{a=1}^d \widetilde{H}_a(Z_t)(q_t\,db_t)^a + \frac{1}{2}\sum_{a=1}^d \widetilde{H}_a(Z_t)(\Ric_{U_t} a_t)^a\,dt \\
&\quad + \frac{1}{2}\sum_{a,b=1}^d (D\widetilde{H}_a)(Z_t)\widetilde{H}_b(Z_t)(q_t)_{ab}\,dt.
\end{align*}
Since $(q_t)_{ab} = -(q_t)_{ba}$ is skew-symmetric whereas $(D\widetilde{H}_b)\widetilde{H}_a + (D\widetilde{H}_a)\widetilde{H}_b$ is symmetric in $(a,b)$, the last two sums cancel identically upon addition. Hence \eqref{eq:linearized-ito} is equivalent to the Stratonovich SDE
\begin{equation}\label{eq:linearized-strat}
\circ dW_t = \sum_{b=1}^d (D\widetilde{H}_b)(Z_t)W_t \circ db_t^b + \sum_{a=1}^d \widetilde{H}_a(Z_t)\dot{a}_t^a\,dt + \sum_{a=1}^d \widetilde{H}_a(Z_t) \circ (q_t \circ db_t)^a.
\end{equation}
On $O(M) \subset \R^K$, $V_A(x,u) = (0, uA)$ is linear in $A \in \so(d)$ and $a_t$ has finite variation, so the Stratonovich Leibniz rule and $[X,Y] = (DY)X - (DX)Y$ give
\begin{align*}
\circ dY_t - \sum_{b=1}^d (DH_b)(Z_t)Y_t \circ db_t^b
&= \sum_{a=1}^d \dot{a}_t^a H_a(Z_t)\,dt - \sum_{a,b=1}^d a_t^a [H_a, H_b](Z_t) \circ db_t^b \\
&\quad - V_{\circ dq_t}(Z_t) + \sum_{b=1}^d [V_{q_t}, H_b](Z_t)\circ db_t^b.
\end{align*}
By \eqref{eq:lie-brackets}, $-\sum_{a,b} a_t^a [H_a, H_b]\circ db_t^b = V_{\sum_{a,b} a_t^a \Omega(e_a, e_b)\circ db_t^b} = V_{\circ dq_t}$ cancels $-V_{\circ dq_t}$ identically, and $\sum_b [V_{q_t}, H_b](Z_t)\circ db_t^b = \sum_a H_a(Z_t)\circ (q_t \circ db_t)^a$ by Stratonovich associativity. Since $Y_0 = 0 = W_0$, strong uniqueness implies $W_t = Y_t$ a.s.

\emph{Step 4 (Projection to $\Psi$).} Extending $\psi$ smoothly to $\tilde{\psi} \in C_c^\infty((\R^N)^m;\R)$, Taylor's theorem, \eqref{eq:L4-bound}, and Step~2 yield $\varepsilon^{-1}(\Psi^\varepsilon - \Psi) \to \sum_{i=1}^m D_i \tilde{\psi}(X_{t_1},\dots,X_{t_m})\cdot \pi_* Y_{t_i}$ in $L^2(P_x)$ with rate $O(\abs{\varepsilon})$. Since $\pi_* H_a(Z_t) = U_t e_a$, $\pi_* V_{q_t}(Z_t) = 0$, and $\iota$ is isometric, $\pi_* Y_{t_i} = U_{t_i} a_{t_i}$ and the limit equals $D_a \Psi$.
\end{proof}

\subsection{Adapted-Drift Girsanov Quasi-Invariance and Fang Martingale Representation}\label{subsec:fang}

When $\Ric_{\hatg}$ is non-constant, the drift $w_s = \dot{a}_s + \frac{1}{2}\Ric_{U_s} a_s$ is \emph{random} (adapted to $\cF_s$, not deterministic), so one cannot apply a deterministic Cameron--Martin shift directly to $b^\varepsilon$. The following lemma resolves this by changing the measure for the perturbed process.

\begin{lemma}[Random-Drift Girsanov Quasi-Invariance]\label{lem:girsanov}
Let $a_t = \int_0^t \dot{a}_s\,ds$ ($0 \le t \le c$) have uniformly bounded predictable $\dot{a}$, and let $q_t, w_t, O_t^\varepsilon, b_t^\varepsilon, U_t^\varepsilon, X_t^\varepsilon$ be given by \eqref{eq:qw-def}--\eqref{eq:perturbed-b}. Set $\widehat{w}_s^\varepsilon := (O_s^\varepsilon)^\top w_s$ and
\[
M_c^\varepsilon := \exp\!\left(-\varepsilon\int_0^c \widehat{w}_s^\varepsilon \cdot db_s - \frac{\varepsilon^2}{2}\int_0^c \abs{w_s}^2\,ds\right).
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $dP_x^\varepsilon := M_c^\varepsilon\,dP_x$ is a probability measure on $\cF_c$ under which $(X^\varepsilon, U^\varepsilon, b^\varepsilon)$ has the exact same law as $(X, U, b)$ under $P_x$.
\item $\sup_{\abs{\varepsilon}\le 1} \E_x[(M_c^\varepsilon)^p] < \infty$ and $\varepsilon^{-1}(M_c^\varepsilon - 1) \to -\int_0^c w_s \cdot db_s$ in $L^p(P_x)$ for every $p < \infty$.
\item For every smooth cylinder $\Psi = \psi(X_{t_1}, \dots, X_{t_m})$ ($0 < t_1 < \dots < t_m \le c$), every $\gamma \ge 0$, and every $1 \le j \le d$, setting $Y_t^{(\gamma)} := \int_0^t e^{-\gamma(t-s)}\,db_s$,
\begin{align}
\E_x[D_a \Psi] &= \E_x\!\left[\Psi \int_0^c \left(\dot{a}_s + \frac{1}{2}\Ric_{U_s} a_s\right)\cdot db_s\right], \label{eq:driver-ibp}\\
\E_x\big[(Y_c^{(\gamma)})^j D_a \Psi\big] &= \E_x\!\left[\Psi\!\left((Y_c^{(\gamma)})^j \int_0^c w_s \cdot db_s - \int_0^c e^{-\gamma(c-s)}(q_s^\top e_j)\cdot db_s - \int_0^c e^{-\gamma(c-s)} e_j \cdot w_s\,ds\right)\right]. \label{eq:weighted-ibp-j}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $O_s^\varepsilon \in SO(d)$ is adapted and orthogonal, $\abs{\widehat{w}_s^\varepsilon} = \abs{w_s} \le \norm{w}_\infty < \infty$, so Novikov's condition holds trivially. Under $P_x^\varepsilon$, Girsanov's theorem implies that $\beta_t^\varepsilon := b_t + \varepsilon\int_0^t \widehat{w}_s^\varepsilon\,ds$ is a standard $(\cF_t)$-Brownian motion. Because $b_t^\varepsilon = \int_0^t O_s^\varepsilon\,d\beta_s^\varepsilon$ with $O_s^\varepsilon \in SO(d)$ adapted, L\'evy's characterization shows that $b^\varepsilon$ is a standard Brownian motion under $P_x^\varepsilon$. Strong uniqueness of \eqref{eq:horiz-sde} yields equality in law.

(ii) Uniform $L^p$ moments of $M_c^\varepsilon$ follow from boundedness of $\widehat{w}^\varepsilon$. Setting $\Lambda_\varepsilon := \log M_c^\varepsilon$, BDG and Lemma~\ref{lem:moments-ito}(i) give $\norm{\varepsilon^{-1}\Lambda_\varepsilon + \int_0^c w_s\cdot db_s}_{L^p(P_x)} = O(\abs{\varepsilon})$ for all $p < \infty$, and $\abs{e^{\Lambda_\varepsilon} - 1 - \Lambda_\varepsilon} \le \frac{1}{2}\Lambda_\varepsilon^2 e^{\abs{\Lambda_\varepsilon}}$ upgrades this to $L^p(P_x)$ convergence of $\varepsilon^{-1}(M_c^\varepsilon - 1)$.

(iii) Set $(Y_c^{(\gamma),\varepsilon})^j := \int_0^c e^{-\gamma(c-s)}\,d(b_s^\varepsilon)^j$. By (i), $\E_x[\Psi^\varepsilon (Y_c^{(\gamma),\varepsilon})^j M_c^\varepsilon] = \E_x[\Psi (Y_c^{(\gamma)})^j]$ is independent of $\varepsilon$. By Lemma~\ref{lem:moments-ito}(i) and BDG, $(Y_c^{(\gamma),\varepsilon})^j \to (Y_c^{(\gamma)})^j$ in $L^4(P_x)$ and
\[
\frac{(Y_c^{(\gamma),\varepsilon})^j - (Y_c^{(\gamma)})^j}{\varepsilon} \longrightarrow \int_0^c e^{-\gamma(c-s)}(q_s^\top e_j)\cdot db_s + \int_0^c e^{-\gamma(c-s)} e_j \cdot w_s\,ds \qquad \text{in } L^2(P_x).
\]
Writing the difference quotient of $\Psi^\varepsilon (Y_c^{(\gamma),\varepsilon})^j M_c^\varepsilon$ as a three-term telescope and applying Theorem~\ref{thm:variation}, part (ii), and Cauchy--Schwarz justifies differentiating at $\varepsilon = 0$ in $L^1(P_x)$, giving \eqref{eq:weighted-ibp-j}. Omitting the factor $(Y_c^{(\gamma),\varepsilon})^j$ gives \eqref{eq:driver-ibp}.
\end{proof}

\begin{theorem}[Fang Martingale Representation and Adapted IBP]\label{thm:fang}
Let $(M,\hatg)$ be a compact connected Riemannian manifold and let $\Psi = \psi(X_{t_1}, \dots, X_{t_m})$ ($0 < t_1 < \dots < t_m = c < 1$) be a smooth cylinder. Let $A_t \in \mathrm{GL}(\R^d)$ solve the pathwise linear ODE $\dot{A}_t = \frac{1}{2}\Ric_{U_t} A_t$, $A_0 = \Id_d$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The martingale $L_t := \E_x[\Psi \mid \cF_t]$ ($0 \le t \le c$) satisfies
\[
dL_t = \xi_t \cdot db_t, \qquad L_0 = \E_x[\Psi], \qquad \xi_t = \E_x\!\left[\sum_{t_i \ge t} A_t A_{t_i}^{-1}\zeta_i(\Psi) \,\middle|\, \cF_t\right].
\]
\item If $\Ric_{\hatg} \ge 0$, then $\norm{A_t A_s^{-1}}_{\op} \le 1$ for all $0 \le t \le s \le c$, so $\xi$ admits a predictable version satisfying
\begin{equation}\label{eq:xi-bound}
\abs{\xi_t} \le \sum_{i=1}^m \norm{\nabla_i \psi}_\infty \qquad P_x \otimes dt\text{-a.e.}
\end{equation}
\item For every $(\cF_t)$-predictable $\dot{a} \in L^2(P_x \otimes dt)$ on $[0,c]$ with $a_t = \int_0^t \dot{a}_s\,ds$,
\begin{equation}\label{eq:adapted-ibp}
\E_x[D_a \Psi] = \E_x \int_0^c \left(\dot{a}_t + \frac{1}{2}\Ric_{U_t} a_t\right)\cdot \xi_t\,dt.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $\cF_t = \overline{\sigma(b_s : s \le t)}^{P_x}$ and $\Psi \in L^2(\cF_c)$, Brownian martingale representation gives a unique predictable $\xi \in L^2(P_x \otimes dt)$ with $L_t = \E_x[\Psi] + \int_0^t \xi_s \cdot db_s$. For any bounded predictable $r : [0,c]\times\Omega \to \R^d$, the unique solution to $\dot{a}_t + \frac{1}{2}\Ric_{U_t} a_t = r_t$, $a_0 = 0$, is $a_t = (A_t^\top)^{-1}\int_0^t A_s^\top r_s\,ds$, which has bounded predictable derivative $\dot{a}_t = r_t - \frac{1}{2}\Ric_{U_t} a_t$. Applying \eqref{eq:driver-ibp}, It\^o's isometry, Fubini's theorem, and $(A_t^\top)^\top ((A_{t_i}^\top)^{-1})^\top = A_t A_{t_i}^{-1}$ gives
\[
\E_x \int_0^c r_t \cdot \xi_t\,dt = \E_x\!\left[L_c \int_0^c r_t \cdot db_t\right] = \E_x[D_a \Psi] = \E_x \int_0^c r_t \cdot \left(\sum_{t_i \ge t} A_t A_{t_i}^{-1}\zeta_i(\Psi)\right) dt.
\]
As $r$ is arbitrary bounded predictable, this proves (i) (recovering \cite{Fang1994,CapitaineHsuLedoux1997}).

(ii) Fix $0 \le t \le c$ and $v \in \R^d$, and put $y(r) := A_r A_t^{-1} v$ for $r \ge t$. Since $\Ric_{U_r} \ge 0$, $\frac{d}{dr}\abs{y(r)}^2 = \ip{y(r)}{\Ric_{U_r} y(r)} \ge 0$, so $\abs{A_s A_t^{-1} v} \ge \abs{v}$ for $s \ge t$, whence $\norm{A_t A_s^{-1}}_{\op} \le 1$ and \eqref{eq:xi-bound}.

(iii) For any predictable $\dot{a} \in L^2(P_x \otimes dt)$, $r_t := \dot{a}_t + \frac{1}{2}\Ric_{U_t} a_t$ belongs to $L^2(P_x \otimes dt)$. Taking $r_t$ inside the conditional expectation in (i) and reversing Fubini (justified by boundedness of $\zeta_i(\Psi)$ and $\norm{A_t A_{t_i}^{-1}}_{\op}$) yields \eqref{eq:adapted-ibp}.
\end{proof}

\subsection{Exact Ricci Contraction, Contracted Second Bianchi, and Universal Anticipative IBP}\label{subsec:anticipative}

To derive an anticipative integration by parts identity on general Riemannian path spaces (cf.\ \cite{CruzeiroFang1997,Fang1998,LinWu2026sphere}), let $\phi \in C^1([0,c]; \R)$ satisfy $\phi(0) = 0$ and let $\gamma \ge 0$. Set $k_j^\phi(t) := \phi(t)e_j$ ($1 \le j \le d$), $Y_t^{(\gamma)} := \int_0^t e^{-\gamma(t-s)}\,db_s$, and $\eta_t := \phi(t) Y_c^{(\gamma)} = \sum_{j=1}^d (Y_c^{(\gamma)})^j k_j^\phi(t)$. Define
\[
q_t^{\phi,(j)} := \int_0^t \phi(s)\,\Omega_{U_s}(e_j, \circ db_s) \in \so(d).
\]

\begin{lemma}[Exact Ricci Contraction and Contracted Second Bianchi Identity]\label{lem:ricci-bianchi}
On every compact connected Riemannian manifold $(M,\hatg)$, for all $\phi \in C^1([0,c];\R)$ with $\phi(0) = 0$ and all $t \in [0,c]$,
\begin{equation}\label{eq:ricci-bianchi}
\sum_{j=1}^d \big(q_t^{\phi,(j)}\big)^\top e_j = \int_0^t \phi(s)\,\Ric_{U_s}\,db_s + \frac{1}{4}\int_0^t \phi(s)\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds.
\end{equation}
\end{lemma}

\begin{proof}
Write $F_{j,m}(u) := \Omega_u(e_j, e_m) \in \so(d)$. By \eqref{eq:q-ito} with $a_s = \phi(s)e_j$,
\[
q_t^{\phi,(j)} = \sum_{m=1}^d \int_0^t \phi(s)\,F_{j,m}(U_s)\,db_s^m + \frac{1}{2}\sum_{m=1}^d \int_0^t \phi(s)\,(H_m F_{j,m})(U_s)\,ds.
\]
Taking transpose, applying to $e_j$, and summing over $j = 1, \dots, d$:
\begin{itemize}[leftmargin=1.5em]
\item By \eqref{eq:ricci-contraction}, the It\^o martingale part is $\sum_{m=1}^d \int_0^t \phi(s)(\Ric_{U_s} e_m)\,db_s^m = \int_0^t \phi(s)\Ric_{U_s}\,db_s$.
\item For the drift part, fix $u \in O(M)$, write $E_a := u e_a$, and let $1 \le k \le d$. Horizontal differentiation of the equivariant curvature tensor gives $((H_m F_{j,m})(u))e_k = u^{-1}((\nabla_{E_m} R)(E_j, E_m)E_k)$. Hence
\begin{align*}
\frac{1}{2}\sum_{j,m=1}^d \ip{((H_m F_{j,m})(u))^\top e_j}{e_k}
&= \frac{1}{2}\sum_{j,m=1}^d \hatg\big((\nabla_{E_m} R)(E_j, E_m)E_k, E_j\big) \\
&= \frac{1}{2}\sum_{m=1}^d (\nabla_{E_m}\Ric)(E_m, E_k) = \frac{1}{2}(\divg_{\hatg}\Ric)(E_k).
\end{align*}
By the contracted second Bianchi identity $\divg_{\hatg}\Ric = \frac{1}{2} d S_{\hatg}$ (obtained by tracing the second Bianchi identity $(\nabla_{E_k} R)(E_j,E_m)E_m + (\nabla_{E_j} R)(E_m,E_k)E_m + (\nabla_{E_m} R)(E_k,E_j)E_m = 0$ against $E_j$), this equals $\frac{1}{4}\hatg(\nabla^{\hatg} S_{\hatg}(\pi(u)), E_k) = \frac{1}{4}\ip{u^{-1}\nabla^{\hatg} S_{\hatg}(\pi(u))}{e_k}$.
\end{itemize}
Integrating against $\phi(s)\,ds$ proves \eqref{eq:ricci-bianchi}.
\end{proof}

\begin{theorem}[Universal Anticipative Integration by Parts]\label{thm:anticipative-ibp}
Let $(M,\hatg)$ be a compact connected Riemannian manifold, let $\lambda \in \R$, and write $\frac{1}{2}\Ric_{U_t} = \lambda\Id + E_t$ as in \eqref{eq:E-bound}. For every smooth cylinder $\Psi = \psi(X_{t_1}, \dots, X_{t_m})$ ($0 < t_1 < \dots < t_m = c < 1$), every $\phi \in C^1([0,c];\R)$ with $\phi(0) = 0$, and every $\gamma \ge 0$, the anticipative direction $\eta_t := \phi(t) Y_c^{(\gamma)}$ satisfies
\begin{equation}\label{eq:anticipative-ibp}
\begin{aligned}
\E_x[D_\eta \Psi] &= \E_x\!\Bigg[\Psi\!\Bigg(Y_c^{(\gamma)} \cdot \int_0^c \big(\dot{\phi}(t) + \lambda\phi(t)\big)\,db_t - d\int_0^c e^{-\gamma(c-t)}\big(\dot{\phi}(t) + \lambda\phi(t)\big)\,dt \\
&\qquad\qquad - 2\lambda\int_0^c e^{-\gamma(c-t)}\!\left(\int_0^t \phi(s)\,db_s\right)\cdot db_t\Bigg)\Bigg] \\
&\quad + \E_x\!\Bigg[\Psi\!\Bigg(Y_c^{(\gamma)} \cdot \int_0^c \phi(t) E_t\,db_t - \int_0^c e^{-\gamma(c-t)}\phi(t)\tr(E_t)\,dt \\
&\qquad\qquad - 2\int_0^c e^{-\gamma(c-t)}\!\left(\int_0^t \phi(s) E_s\,db_s\right)\cdot db_t \\
&\qquad\qquad - \frac{1}{4}\int_0^c e^{-\gamma(c-t)}\!\left(\int_0^t \phi(s)\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds\right)\cdot db_t\Bigg)\Bigg].
\end{aligned}
\end{equation}
In particular, for the linear direction $\eta_t = t b_c$ ($\phi(t) = t$, $\gamma = 0$),
\begin{equation}\label{eq:anticipative-ibp-split}
\begin{aligned}
\E_x[D_\eta \Psi] &= \E_x\!\left[\Psi\!\left(\abs{b_c}^2 - dc + \lambda\int_0^c b_t \cdot (b_c - b_t)\,dt\right)\right] \\
&\quad + \E_x\!\Bigg[\Psi\!\Bigg(b_c \cdot \int_0^c t E_t\,db_t - \int_0^c t\tr(E_t)\,dt - 2\int_0^c \!\left(\int_0^t s E_s\,db_s\right)\cdot db_t \\
&\qquad\qquad - \frac{1}{4}\int_0^c \!\left(\int_0^t s\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds\right)\cdot db_t\Bigg)\Bigg].
\end{aligned}
\end{equation}
When $(M,\hatg)$ is Einstein ($\Ric_{\hatg} = 2\lambda\hatg$, so $E_t \equiv 0$ and $\nabla^{\hatg} S_{\hatg} \equiv 0$), the second expectation in \eqref{eq:anticipative-ibp-split} vanishes identically, recovering \cite[eq.~(2.7)]{LinWu2026sphere}:
\begin{equation}\label{eq:anticipative-ibp-einstein}
\E_x[D_\eta \Psi] = \E_x\!\left[\Psi\!\left(\abs{b_c}^2 - dc + \lambda\int_0^c b_t \cdot (b_c - b_t)\,dt\right)\right].
\end{equation}
\end{theorem}

\begin{proof}
Since $D_\eta \Psi = \sum_{j=1}^d (Y_c^{(\gamma)})^j D_{k_j^\phi}\Psi$, we apply Lemma~\ref{lem:girsanov} \eqref{eq:weighted-ibp-j} with $a = k_j^\phi$, where $w_s^{(j)} = (\dot{\phi}(s) + \lambda\phi(s))e_j + \phi(s) E_s e_j$, and sum over $j = 1, \dots, d$:
\begin{itemize}[leftmargin=1.5em]
\item By symmetry of $E_s$,
\[
\sum_{j=1}^d (Y_c^{(\gamma)})^j \int_0^c w_s^{(j)}\cdot db_s = Y_c^{(\gamma)} \cdot \int_0^c \big(\dot{\phi}(t) + \lambda\phi(t)\big)\,db_t + Y_c^{(\gamma)} \cdot \int_0^c \phi(t) E_t\,db_t.
\]
\item Summing the finite-variation drift gives
\[
\sum_{j=1}^d \int_0^c e^{-\gamma(c-t)} e_j \cdot w_t^{(j)}\,dt = d\int_0^c e^{-\gamma(c-t)}\big(\dot{\phi}(t) + \lambda\phi(t)\big)\,dt + \int_0^c e^{-\gamma(c-t)}\phi(t)\tr(E_t)\,dt.
\]
\item By Lemma~\ref{lem:ricci-bianchi} \eqref{eq:ricci-bianchi} and $\Ric_{U_s} = 2\lambda\Id + 2 E_s$,
\[
\sum_{j=1}^d \int_0^c e^{-\gamma(c-t)}\big((q_t^{\phi,(j)})^\top e_j\big)\cdot db_t = 2\lambda\int_0^c e^{-\gamma(c-t)}\!\left(\int_0^t \phi(s)\,db_s\right)\cdot db_t
\]
\[
\quad + 2\int_0^c e^{-\gamma(c-t)}\!\left(\int_0^t \phi(s) E_s\,db_s\right)\cdot db_t + \frac{1}{4}\int_0^c e^{-\gamma(c-t)}\!\left(\int_0^t \phi(s)\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds\right)\cdot db_t.
\]
\end{itemize}
Combining the three sums proves \eqref{eq:anticipative-ibp}.

For $\phi(t) = t$ and $\gamma = 0$, put $J_t := \int_0^t s\,db_s$. By It\^o's product formula, $b_c \cdot J_c = \int_0^c (J_t + t b_t)\cdot db_t + \frac{1}{2}dc^2$, and since $A_t^{\mathrm{bv}} := t b_t - J_t = \int_0^t b_s\,ds$ has finite variation, integration by parts gives
\[
b_c \cdot J_c - \tfrac{1}{2}dc^2 - 2\int_0^c J_t \cdot db_t = \int_0^c (t b_t - J_t)\cdot db_t = b_c \cdot A_c^{\mathrm{bv}} - \int_0^c b_t \cdot dA_t^{\mathrm{bv}} = \int_0^c b_t \cdot (b_c - b_t)\,dt.
\]
Substituting into \eqref{eq:anticipative-ibp} yields \eqref{eq:anticipative-ibp-split} and, for $E_t \equiv 0$, \eqref{eq:anticipative-ibp-einstein}.
\end{proof}

\section{\texorpdfstring{Horizontal Path Independence on $O(M)$ and Endpoint Weights}{Horizontal Path Independence on O(M) and Endpoint Weights}}\label{sec:reversal-weights}

In this section we remove both the $SO(d+1)$-isometry assumption and the extrinsic chordal distance of \cite{LinWu2026sphere}. Throughout, $(M,\hatg)$ is an arbitrary compact connected smooth Riemannian manifold of dimension $d \ge 2$ without boundary, with volume measure $\sigma = \vol_{\hatg}$, normalized volume measure $\bar{\sigma} = \sigma(M)^{-1}\sigma$, and heat kernel $p_t = p_t^{\hatg}$.

\subsection{Liouville Measure, Augmented-Space Symmetry, and Uniform Exponential Integrability}\label{subsec:path-indep}

Equip the Lie algebra $\so(d)$ with the $\Ad$-invariant inner product $\ip{A}{B}_{\so(d)} = -\frac{1}{2}\tr(AB)$, fix an orthonormal basis $(E_\alpha)_{\alpha=1}^m$ ($m := d(d-1)/2$) with dual connection components $\omega^1, \dots, \omega^m$, and equip $O(M)$ with the Sasaki bundle metric $G$ for which $\{\theta^1, \dots, \theta^d, \omega^1, \dots, \omega^m\}$ is a global $G$-orthonormal coframe. Let $\tilde{\sigma} := \vol_G(O(M))^{-1}\vol_G$ denote the normalized Liouville probability measure on $O(M)$.

\begin{lemma}[Liouville Measure and Divergence-Free Horizontal Fields]\label{lem:liouville}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The bundle projection satisfies $\pi_\# \tilde{\sigma} = \bar{\sigma}$, and in every local orthonormal frame trivialization $\Psi : U \times O(d) \to \pi^{-1}(U)$, $\Psi^* \tilde{\sigma}$ is a constant multiple of $\vol_{\hatg} \otimes \mu_{\mathrm{Haar}}$, where $\mu_{\mathrm{Haar}}$ is normalized Haar measure on $O(d)$.
\item Each fundamental horizontal vector field $H_i$ ($1 \le i \le d$) is divergence-free with respect to $\tilde{\sigma}$:
\[
\int_{O(M)} (H_i f)\,g\,d\tilde{\sigma} = -\int_{O(M)} f\,(H_i g)\,d\tilde{\sigma} \qquad \forall f, g \in C^\infty(O(M)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In a local trivialization $\Psi(x, A) = e(x) A$ over an open chart $U \subset M$ with dual coframe $\theta_e$ to $e$, we have $\Psi^*\theta = A^{-1}\theta_e$ and $\Psi^*\omega = A^{-1} dA + A^{-1}\omega_e A$. Since $\abs{\det A} = 1$ and $\omega_e$ is purely horizontal (hence annihilated when wedged with $\theta_e^1 \wedge \dots \wedge \theta_e^d$), the volume density $\abs{\Lambda} := \abs{\theta^1 \wedge \dots \wedge \theta^d \wedge \omega^1 \wedge \dots \wedge \omega^m}$ pulls back to $\abs{\vol_{\hatg}} \otimes \abs{(A^{-1} dA)^1 \wedge \dots \wedge (A^{-1} dA)^m}$, a constant multiple of $\vol_{\hatg} \otimes \mu_{\mathrm{Haar}}$. Integrating over the fiber $O(d)$ gives $\pi_\# \tilde{\sigma} = \bar{\sigma}$.

(ii) Because $\{\theta^1, \dots, \theta^d, \omega^1, \dots, \omega^m\}$ is a global coframe on $O(M)$, the top-degree form $\Lambda := \theta^1 \wedge \dots \wedge \theta^d \wedge \omega^1 \wedge \dots \wedge \omega^m$ is globally defined and nowhere vanishing, with $\vol_G = \abs{\Lambda}$. We compute the Lie derivative $\cL_{H_i}\Lambda$ using Cartan's magic formula $\cL_{H_i} = d\iota_{H_i} + \iota_{H_i} d$ and the two Cartan structural equations of the torsion-free Levi--Civita connection \cite{KobayashiNomizu1963}:
\[
d\theta^j = -\sum_{k=1}^d \omega^j_k \wedge \theta^k, \qquad d\omega^j_k = -\sum_{\ell=1}^d \omega^j_\ell \wedge \omega^\ell_k + \Omega^j_k,
\]
where $\Omega^j_k = \frac{1}{2}\sum_{a,b=1}^d R^j_{kab}\,\theta^a \wedge \theta^b$ is purely horizontal. Since $\theta^j(H_i) = \delta^j_i$ (constant) and $\omega^j_k(H_i) = 0$:
\begin{itemize}[leftmargin=1.5em]
\item $\cL_{H_i}\theta^j = d(\delta^j_i) + \iota_{H_i}(d\theta^j) = -\sum_{k=1}^d \iota_{H_i}(\omega^j_k \wedge \theta^k) = \omega^j_i$, which is purely vertical (a linear combination of $\omega^1, \dots, \omega^m$);
\item $\cL_{H_i}\omega^j_k = \iota_{H_i}(d\omega^j_k) = \iota_{H_i}\Omega^j_k = \sum_{b=1}^d R^j_{kib}\,\theta^b$, which is purely horizontal (a linear combination of $\theta^1, \dots, \theta^d$).
\end{itemize}
In the derivation expansion of $\cL_{H_i}(\theta^1 \wedge \dots \wedge \theta^d \wedge \omega^1 \wedge \dots \wedge \omega^m)$, every term replacing a $\theta^j$ by a vertical $1$-form vanishes against $\omega^1 \wedge \dots \wedge \omega^m$ (top vertical degree $m$), and every term replacing an $\omega^\alpha$ by a horizontal $1$-form vanishes against $\theta^1 \wedge \dots \wedge \theta^d$ (top horizontal degree $d$). Thus $\cL_{H_i}\Lambda \equiv 0$, i.e., $\divg_{\tilde{\sigma}}(H_i) \equiv 0$. Compactness of $O(M)$ without boundary yields the integration by parts identity.
\end{proof}

\begin{proposition}[Full-Path Independence of Endpoint Frame and Anti-Development]\label{prop:path-indep}
Let $(U_t)_{t \ge 0}$ solve the horizontal Stratonovich equation \eqref{eq:horiz-sde} driven by a standard $\R^d$-Brownian motion $b$ independent of $U_0 \sim \tilde{\sigma}$, and denote this joint law by $\Pb_{\tilde{\sigma}}$. Then for every $\ell > 0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $U_\ell$ has law $\tilde{\sigma}$ and is independent of the entire anti-development path $(b_t)_{0 \le t \le \ell}$.
\item Let $P_{\bar{\sigma}} := \int_M P_x\,d\bar{\sigma}(x)$ (using any measurable initial frame section $u_0 : M \to O(M)$). For every $O(d)$-invariant measurable functional $\Phi : C([0,\ell]; \R^d) \to [0,\infty)$ (meaning $\Phi(K^\top w) = \Phi(w)$ for all $K \in O(d)$), the endpoint $X_\ell$ has law $\bar{\sigma}$ and is independent of $\Phi((b_t)_{0 \le t \le \ell})$. In particular, $X_\ell$ is independent of $\abs{b_\ell}$ and of $\abs{\int_0^\ell e^{-\lambda(\ell-s)}\,db_s}$ for every $\lambda \ge 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (Single-interval independence via augmented-space semigroup symmetry).} Consider the joint diffusion $Z_t := (U_t, y + b_t)$ on $N := O(M) \times \R^d$ with generator
\[
\cL := \frac{1}{2}\sum_{i=1}^d \widetilde{H}_i^2, \qquad \widetilde{H}_i(u,y) := H_i(u) + \frac{\partial}{\partial y^i},
\]
and semigroup $(Q_t \varphi)(u,y) := \E_u[\varphi(U_t^u, y + b_t)]$ ($U_0^u = u$, $b_0 = 0$). Because $O(M)$ is compact and $\widetilde{H}_i$ is independent of $y$, standard differentiation of smooth stochastic flows on compact manifolds shows that for every $\varphi \in C_c^\infty(O(M)\times\R^d)$, $(t,u,y) \mapsto (Q_t \varphi)(u,y)$ is smooth on $[0,\infty)\times O(M)\times\R^d$ and solves $\partial_t(Q_t\varphi) = \cL(Q_t\varphi)$. Moreover, if $\operatorname{supp}\varphi \subset O(M)\times B(0,R)$, differentiating the extended stochastic flow \eqref{eq:horiz-sde} on compact $O(M)$ yields uniform bounds on all finite moments for all spatial derivatives of $u \mapsto U_t^u$ on $t \in [0,\ell]$; since $\varphi(U_t^u, y + b_t)$ and its derivatives vanish unless $\abs{b_t} \ge \abs{y} - R$, Cauchy--Schwarz yields super-exponential decay $\le C_k\,\Pb(\abs{b_t} \ge \abs{y} - R)^{1/2}$ uniformly on $t \in [0,\ell]$ for every derivative order $k$.

By Lemma~\ref{lem:liouville}(ii) and $\divg_{dy}(\partial_{y^i}) = 0$, each $\widetilde{H}_i$ is divergence-free with respect to $\tilde{\sigma}\otimes dy$. Hence for any $\varphi, \psi \in C_c^\infty(O(M)\times\R^d)$, the function $F(t) := \int_{O(M)\times\R^d} (Q_t\varphi)(Q_{\ell-t}\psi)\,d(\tilde{\sigma}\otimes dy)$ is $C^1$ on $[0,\ell]$ with
\[
F'(t) = \int_{O(M)\times\R^d} \big(\cL(Q_t\varphi)\,(Q_{\ell-t}\psi) - (Q_t\varphi)\,\cL(Q_{\ell-t}\psi)\big)\,d(\tilde{\sigma}\otimes dy) = 0,
\]
where integration by parts in $(u,y)$ is justified by the super-exponential decay as $\abs{y}\to\infty$. Thus $F(\ell) = F(0)$, i.e., $Q_\ell$ is $(\tilde{\sigma}\otimes dy)$-symmetric.

Fix $f \in C^\infty(O(M))$, $h \in C_c^\infty(\R^d)$, and let $\phi_\varepsilon \in C_c^\infty(\R^d)$ ($\varepsilon > 0$) be a standard mollifier at $0$ ($\phi_\varepsilon \ge 0$, $\int \phi_\varepsilon = 1$, $\operatorname{supp}\phi_\varepsilon \subset B(0,\varepsilon)$). Applying $(\tilde{\sigma}\otimes dy)$-symmetry of $Q_\ell$ to $\varphi(u,y) = f(u)h(y)$ and $\psi(u,y) = \phi_\varepsilon(y)$, and substituting $z = y + b_\ell$ on the left-hand side, gives
\[
\E_{\tilde{\sigma}}\!\left[f(U_\ell)\int_{\R^d} \phi_\varepsilon(z - b_\ell)\,h(z)\,dz\right] = \left(\int_{O(M)} f\,d\tilde{\sigma}\right)\E\!\left[\int_{\R^d} h(y)\,\phi_\varepsilon(y + b_\ell)\,dy\right].
\]
Letting $\varepsilon \downarrow 0$ by dominated convergence and using $-b_\ell \overset{d}{=} b_\ell$ gives
\[
\E_{\tilde{\sigma}}\big[f(U_\ell)\,h(b_\ell)\big] = \left(\int_{O(M)} f\,d\tilde{\sigma}\right)\E\big[h(-b_\ell)\big] = \E_{\tilde{\sigma}}[f(U_0)]\,\E[h(b_\ell)].
\]
By the monotone class theorem, $(U_\ell, b_\ell)$ has law $\tilde{\sigma} \otimes N(0, \ell\Id_d)$.

\emph{Step 2 (Extension to the entire path $(b_t)_{0\le t\le \ell}$).} We prove by induction on $m \ge 1$ that for every partition $0 = t_0 < t_1 < \dots < t_m = \ell$ with increments $\Delta_k := b_{t_k} - b_{t_{k-1}}$, $U_\ell \sim \tilde{\sigma}$ is independent of $(\Delta_1, \dots, \Delta_m)$. The case $m = 1$ is Step~1. For $m \ge 2$ and bounded measurable $f : O(M)\to\R$, $g_1 : (\R^d)^{m-1}\to\R$, $g_2 : \R^d\to\R$, conditioning on $\cF_{t_{m-1}} := \sigma(U_0, b_s : s \le t_{m-1})$ and using strong uniqueness of \eqref{eq:horiz-sde} yields
\[
\E_{\tilde{\sigma}}\big[f(U_{t_m})\,g_1(\Delta_1, \dots, \Delta_{m-1})\,g_2(\Delta_m)\big] = \E_{\tilde{\sigma}}\big[g_1(\Delta_1, \dots, \Delta_{m-1})\,\Theta(U_{t_{m-1}})\big],
\]
where $\Theta(u) := \E_u[f(U_{t_m - t_{m-1}}^u)\,g_2(b_{t_m - t_{m-1}})]$. By the induction hypothesis at $t_{m-1}$ and Step~1 on $[0, t_m - t_{m-1}]$,
\begin{align*}
\E_{\tilde{\sigma}}\big[g_1(\Delta_1, \dots, \Delta_{m-1})\,\Theta(U_{t_{m-1}})\big]
&= \E\big[g_1(\Delta_1, \dots, \Delta_{m-1})\big]\,\E_{\tilde{\sigma}}\big[\Theta(U_{t_{m-1}})\big] \\
&= \E_{\tilde{\sigma}}[f(U_0)]\,\E\big[g_1(\Delta_1, \dots, \Delta_{m-1})\,g_2(\Delta_m)\big].
\end{align*}
Since finite-dimensional increments generate $\sigma(b_t : 0 \le t \le \ell)$, the $\pi$--$\lambda$ theorem proves (i).

\emph{Step 3 (Deduction of (ii)).} As in the proof of \cite[Lemma~3.2]{LinWu2026sphere}, we change the initial frame. For any $K \in O(d)$, right translation $R_K(u) = uK$ satisfies $(R_K)_* H_i(u) = \sum_{j=1}^d K_{ij} H_j(uK)$, so if $(U_t, b_t)$ solves \eqref{eq:horiz-sde} from $u$, then $(U_t K, K^\top b_t)$ solves \eqref{eq:horiz-sde} from $uK$ with Brownian driver $K^\top b$. Since $\pi(U_t K) = \pi(U_t) = X_t$ and $\Phi(K^\top b) = \Phi(b)$, the expectation $\E_u[k(\pi(U_\ell))\,\Phi((b_t)_{0\le t\le \ell})]$ depends only on $x = \pi(u)$ for every bounded Borel $k \ge 0$. Integrating against $\bar{\sigma} = \pi_\# \tilde{\sigma}$ and applying (i) gives
\[
\E_{\bar{\sigma}}\big[k(X_\ell)\,\Phi((b_t)_{0\le t\le \ell})\big] = \E_{\tilde{\sigma}}\big[k(\pi(U_\ell))\,\Phi((b_t)_{0\le t\le \ell})\big] = \left(\int_M k\,d\bar{\sigma}\right)\E\big[\Phi((b_t)_{0\le t\le \ell})\big]. \qedhere
\]
\end{proof}

Adapting the interval-splitting method of \cite[Lemma~3.3]{LinWu2026sphere} to the Ornstein--Uhlenbeck anti-development $Y_t^{(\lambda)}$ and replacing $SO(d+1)$-invariance by Proposition~\ref{prop:path-indep}(ii), we obtain uniform exponential integrability for all $\lambda \ge 0$.

\begin{proposition}[Uniform Exponential Integrability for $\abs{b_c}^2$ and $\abs{Y_c^{(\lambda)}}^2$]\label{prop:exp-int}
For any $\lambda \ge 0$ and $t > 0$, define the Ornstein--Uhlenbeck anti-development and variance
\[
Y_t^{(\lambda)} := \int_0^t e^{-\lambda(t-s)}\,db_s \qquad (Y_t^{(0)} = b_t), \qquad \sigma_\lambda(t)^2 := \int_0^t e^{-2\lambda(t-s)}\,ds =
\begin{cases}
t, & \lambda = 0,\\
\dfrac{1 - e^{-2\lambda t}}{2\lambda}, & \lambda > 0.
\end{cases}
\]
Then for every $\lambda \ge 0$ and every $\alpha \in (0,1)$, there exist $c_0 = c_0(\alpha,\lambda) \in (0,1)$ and $C_{\alpha,\lambda} = C_{\alpha,\lambda}(M,\hatg) < \infty$ such that for all $c \in (c_0, 1)$, all $x \in M$, and every nonnegative $k \in L^1(M,\sigma)$,
\begin{equation}\label{eq:exp-int}
\E_x\!\left[k(X_c)\,\exp\!\left(\frac{\alpha\,\abs{Y_c^{(\lambda)}}^2}{2\,\sigma_\lambda(c)^2}\right)\right] \le C_{\alpha,\lambda}\int_M k\,d\sigma.
\end{equation}
\end{proposition}

\begin{proof}
Fix $\lambda \ge 0$ and $\alpha \in (0,1)$. For $r \in (1/2, 1)$ and $c \in (r, 1)$, put $\ell := c - r \in (0, 1-r)$ and decompose
\[
Y_c^{(\lambda)} = e^{-\lambda\ell}\,Y_r^{(\lambda)} + \widetilde{Y}_\ell^{(\lambda)}, \qquad \widetilde{Y}_\ell^{(\lambda)} := \int_0^\ell e^{-\lambda(\ell-s)}\,d\tilde{b}_s, \qquad \tilde{b}_s := b_{r+s} - b_r.
\]
Then $e^{-2\lambda\ell}\sigma_\lambda(r)^2 + \sigma_\lambda(\ell)^2 = \sigma_\lambda(c)^2$. Setting $a := e^{-\lambda\ell}\sigma_\lambda(r)/\sigma_\lambda(c)$ and $b := \sigma_\lambda(\ell)/\sigma_\lambda(c)$, we have $a^2 + b^2 = 1$ and $b \le \sigma_\lambda(1-r)/\sigma_\lambda(r) \to 0$ as $r \uparrow 1$. Choose $r \in (1/2, 1)$ close enough to $1$ that
\[
\gamma := \alpha\!\left(1 + \frac{\sigma_\lambda(1-r)}{\sigma_\lambda(r)}\right)^2 < 1,
\]
and set $c_0 := (1+r)/2$. For every $c \in (c_0, 1)$, $a + b \le 1 + \sigma_\lambda(1-r)/\sigma_\lambda(r)$, whence
\[
\frac{\abs{Y_c^{(\lambda)}}}{\sigma_\lambda(c)} \le (a+b)\max\!\left\{\frac{\abs{Y_r^{(\lambda)}}}{\sigma_\lambda(r)},\,\frac{\abs{\widetilde{Y}_\ell^{(\lambda)}}}{\sigma_\lambda(\ell)}\right\}
\]
and therefore
\[
\exp\!\left(\frac{\alpha\abs{Y_c^{(\lambda)}}^2}{2\sigma_\lambda(c)^2}\right) \le \exp\!\left(\frac{\gamma\abs{Y_r^{(\lambda)}}^2}{2\sigma_\lambda(r)^2}\right) + \exp\!\left(\frac{\gamma\abs{\widetilde{Y}_\ell^{(\lambda)}}^2}{2\sigma_\lambda(\ell)^2}\right).
\]
For the first term, $\cF_r$-measurability of $Y_r^{(\lambda)}$, the Markov property at time $r$, and $Y_r^{(\lambda)}/\sigma_\lambda(r) \sim N(0,\Id_d)$ give
\[
\E_x\!\left[k(X_c)\exp\!\left(\frac{\gamma\abs{Y_r^{(\lambda)}}^2}{2\sigma_\lambda(r)^2}\right)\right] \le \norm{p_{c-r}}_\infty\,(1-\gamma)^{-d/2}\int_M k\,d\sigma.
\]
For the second term, since $\tilde{b}$ is independent of $\cF_r$ and the horizontal lift restarts at $U_r$ with driver $\tilde{b}$, $O(d)$-invariance of $\abs{\widetilde{Y}_\ell^{(\lambda)}}$ (Step~3 of Proposition~\ref{prop:path-indep}) yields
\[
\E_x\!\left[k(X_c)\exp\!\left(\frac{\gamma\abs{\widetilde{Y}_\ell^{(\lambda)}}^2}{2\sigma_\lambda(\ell)^2}\right) \,\middle|\, \cF_r\right] = \left.\E_z\!\left[k(X_\ell)\exp\!\left(\frac{\gamma\abs{Y_\ell^{(\lambda)}}^2}{2\sigma_\lambda(\ell)^2}\right)\right]\right|_{z=X_r}.
\]
Taking expectations and invoking Proposition~\ref{prop:path-indep}(ii) gives
\begin{align*}
\E_x\!\left[k(X_c)\exp\!\left(\frac{\gamma\abs{\widetilde{Y}_\ell^{(\lambda)}}^2}{2\sigma_\lambda(\ell)^2}\right)\right]
&= \int_M p_r(x,z)\,\E_z\!\left[k(X_\ell)\exp\!\left(\frac{\gamma\abs{Y_\ell^{(\lambda)}}^2}{2\sigma_\lambda(\ell)^2}\right)\right] d\sigma(z) \\
&\le \norm{p_r}_\infty\,\sigma(M)\,\E_{\bar{\sigma}}\!\left[k(X_\ell)\exp\!\left(\frac{\gamma\abs{Y_\ell^{(\lambda)}}^2}{2\sigma_\lambda(\ell)^2}\right)\right] = (1-\gamma)^{-d/2}\norm{p_r}_\infty \int_M k\,d\sigma.
\end{align*}
Since $\ell = c - r \in ((1-r)/2, 1-r)$ and $M$ is compact, $\sup_{(1-r)/2 \le t \le 1-r}\norm{p_t}_\infty < \infty$. Adding the two bounds proves \eqref{eq:exp-int} for bounded $k \ge 0$ with $C_{\alpha,\lambda} = (1-\gamma)^{-d/2}(\norm{p_r}_\infty + \sup_{(1-r)/2 \le t \le 1-r}\norm{p_t}_\infty)$, and monotone convergence extends it to all nonnegative $k \in L^1(M,\sigma)$.
\end{proof}

\subsection{Smooth Cutoff Squared-Distance Weights and Comparison Estimates}\label{subsec:cutoff}

Let $\inj(M,\hatg) > 0$ be the global injectivity radius of $(M,\hatg)$ and $K_{\hatg} := \sup \abs{\Sec_{\hatg}} < \infty$. Fix the basepoint-independent radius
\[
r_0 := \frac{1}{2}\min\!\left\{\inj(M,\hatg),\; \frac{1}{\sqrt{1 + K_{\hatg}}}\right\} > 0.
\]
Choose a smooth function $\psi \in C^\infty([0,\infty))$ with $0 \le \psi \le 1$, $\psi \equiv 1$ on $[0, \frac{1}{4}r_0^2]$, $\psi \equiv 0$ on $[\frac{3}{4}r_0^2, \infty)$, and $\int_{r_0^2/4}^{3r_0^2/4}\psi(\tau)\,d\tau = \frac{1}{4}r_0^2$, and set $\chi(s) := \int_0^s \psi(\tau)\,d\tau \in C^\infty([0,\infty))$. Then:
\begin{itemize}[leftmargin=1.5em]
\item $\chi(s) = s$ on $[0, \frac{1}{4}r_0^2]$, $\chi(s) = \frac{1}{2}r_0^2$ on $[\frac{3}{4}r_0^2, \infty)$, and $0 \le \chi'(s) \le 1$ everywhere;
\item $\chi(s) \ge \min(s, \frac{1}{4}r_0^2)$ and $\chi'(s)^2 s \le 3\chi(s)$ for all $s \ge 0$ (on $[0,\frac{1}{4}r_0^2]$, $\chi'(s)^2 s = s = \chi(s)$; on $[\frac{1}{4}r_0^2,\frac{3}{4}r_0^2]$, $\chi'(s)^2 s \le \frac{3}{4}r_0^2 \le 3\chi(s)$; on $[\frac{3}{4}r_0^2,\infty)$, $\chi'(s) = 0$).
\end{itemize}
Replacing the extrinsic chordal squared distance of \cite[Lemma~3.4]{LinWu2026sphere} by this smooth intrinsic cutoff inside half the injectivity radius, we define for any endpoint $y \in M$ and $u := 1 - c \in (0,1)$,
\[
\rho_y(z) := \chi\big(d_{\hatg}(z,y)^2\big), \qquad V_{u,y}(z) := \big(1 + \rho_y(z)/u\big)^{-d}, \qquad V := V_{u,y}(X_c).
\]

\begin{lemma}[Smooth Cutoff Endpoint Weight]\label{lem:cutoff}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $y \in M$ and $u \in (0,1)$, $\rho_y, V_{u,y} \in C^\infty(M)$, $0 < (1 + \frac{r_0^2}{2u})^{-d} \le V_{u,y} \le 1$, and
\begin{equation}\label{eq:grad-V-bound}
\abs{\nabla \rho_y(z)}_{\hatg}^2 \le 12\,\rho_y(z) \quad \forall z \in M, \qquad \norm{D\log V^2}_{\Hcm}^2 = cu\,\abs{\nabla\log V_{u,y}^2(X_c)}_{\hatg}^2 \le 12 d^2.
\end{equation}
\item Set $I_j(u,y) := \int_M V_{u,y}(z)^j\,d\sigma(z)$ for $j \in \{1,2\}$. There exists $C_1 = C_1(M,\hatg) > 0$, independent of $y \in M$, such that for all $0 < u < r_0^2/4$ and $j \in \{1,2\}$,
\begin{equation}\label{eq:volume-asymp}
C_1^{-1} u^{d/2} \le I_j(u,y) \le C_1 u^{d/2}.
\end{equation}
\item For every $x, y \in M$, $0 \le s < 1$, and $Y \in L^\infty(\cF_s, P_x)$,
\begin{equation}\label{eq:weak-conv}
\lim_{c \uparrow 1} \frac{\E_{P_x}[Y V^j]}{I_j(u,y)} = p_1(x,y)\,\E_{\mu_{x,y}}[Y], \qquad j \in \{1,2\}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $r_0 < \inj(M,\hatg)$, $z \mapsto d_{\hatg}(z,y)^2$ is smooth on $B_{\hatg}(y, r_0)$, whereas $\rho_y \equiv \frac{1}{2}r_0^2$ is constant on $M \setminus \overline{B_{\hatg}(y, \frac{\sqrt{3}}{2}r_0)}$. Since these two open sets cover $M$, $\rho_y, V_{u,y} \in C^\infty(M)$. By Gauss's lemma, $\abs{\nabla(d_{\hatg}(\cdot,y)^2)}_{\hatg}^2 = 4 d_{\hatg}(\cdot,y)^2$ on $B_{\hatg}(y,r_0)$, so $\abs{\nabla\rho_y}_{\hatg}^2 = 4\chi'(d_{\hatg}^2)^2 d_{\hatg}^2 \le 12\chi(d_{\hatg}^2) = 12\rho_y$ everywhere on $M$. Hence
\[
u\,\abs{\nabla\log V_{u,y}^2}_{\hatg}^2 = \frac{4d^2 u\,\abs{\nabla\rho_y}_{\hatg}^2}{(u + \rho_y)^2} \le \frac{48 d^2 u\,\rho_y}{(u + \rho_y)^2} \le 12 d^2
\]
by $u\rho_y/(u + \rho_y)^2 \le \frac{1}{4}$. Because $V = V_{u,y}(X_c)$ depends only on $X_c$ and $G_1(c,c) = c(1-c) = cu$, \eqref{eq:green-grad} yields \eqref{eq:grad-V-bound}.

(ii) In normal coordinates $z = \exp_y(\sqrt{u}\,w)$ on $B_{\hatg}(y, r_0/2)$ ($\abs{w} < r_0/(2\sqrt{u})$), we have $\rho_y(z) = u\abs{w}^2$, $V_{u,y}(z)^j = (1 + \abs{w}^2)^{-dj}$, and $d\sigma(z) = u^{d/2} J_y(\sqrt{u}\,w)\,dw$. By Rauch volume comparison and $r_0 \le \frac{1}{2}(1 + K_{\hatg})^{-1/2}$, the Jacobian determinant satisfies the uniform bounds
\[
c_{\vol} := \left(\frac{\sin(1/4)}{1/4}\right)^{d-1} \le J_y(v) \le \left(\frac{\sinh(1/4)}{1/4}\right)^{d-1} =: C_{\vol} \qquad \forall y \in M,\ \abs{v} \le r_0/2.
\]
For $0 < u < r_0^2/4$, $\{ \abs{w} \le 1 \} \subset \{ \abs{w} < r_0/(2\sqrt{u}) \}$, whence (writing $\omega_d$ for the Lebesgue measure of the unit ball in $\R^d$)
\[
c_{\vol}\,2^{-2d}\omega_d\,u^{d/2} \le \int_{B_{\hatg}(y, r_0/2)} V_{u,y}^j\,d\sigma \le C_{\vol}\,u^{d/2}\int_{\R^d} (1 + \abs{w}^2)^{-d}\,dw.
\]
Outside any open neighborhood $A \subset M$ of $y$, $\eta_A := \inf_{M\setminus A}\rho_y > 0$, so
\[
\int_{M\setminus A} V_{u,y}^j\,d\sigma \le \sigma(M)\left(1 + \frac{\eta_A}{u}\right)^{-dj} = O(u^{dj}) = o(u^{d/2})
\]
since $dj \ge d > d/2$. Taking $A = B_{\hatg}(y, r_0/2)$ yields \eqref{eq:volume-asymp} uniformly in $y \in M$, and dividing by $I_j(u,y)$ for general $A \ni y$ gives $I_j(u,y)^{-1} V_{u,y}^j\,d\sigma \rightharpoonup \delta_y$ weakly as $u \downarrow 0$.

(iii) Following \cite[Lemma~3.4]{LinWu2026sphere}, for $s < c < 1$ the Markov property gives $\E_{P_x}[Y V^j]/I_j(u,y) = \int_M f_c(z)\frac{V_{u,y}(z)^j}{I_j(u,y)}\,d\sigma(z)$ with $f_c(z) := \E_{P_x}[Y p_{c-s}(X_s, z)]$. Because $1 - s > 0$ and $M$ is compact, $p_t(w,z)$ is uniformly continuous on $[\frac{1-s}{2}, 1]\times M\times M$, so $f_1 \in C(M)$ and $\norm{f_c - f_1}_\infty \le \norm{Y}_\infty \norm{p_{c-s} - p_{1-s}}_\infty \to 0$ as $c \uparrow 1$. Weak convergence to $\delta_y$ and \eqref{eq:bridge-def} yield \eqref{eq:weak-conv}.
\end{proof}

Following the weighted-density comparison framework of \cite[Lemma~3.5]{LinWu2026sphere}, we compare entropy, exponential moments, and Dirichlet energies uniformly over all endpoints $(x,y) \in M \times M$.

\begin{lemma}[Uniform Entropy, Moment, and Energy Comparisons]\label{lem:comparison}
Fix $x, y \in M$ and a smooth cylinder $F = f(X_{t_1}, \dots, X_{t_n}) \in \cC$ ($0 < t_1 < \dots < t_n = s < 1$) with $\E_{\mu_{x,y}}[F^2] = 1$. For $c \in (s,1)$ ($u = 1 - c$), define
\[
G := 1 + F^2, \qquad m := \E_{P_x}[G V^2], \qquad \frac{dQ}{dP_x} = R := \frac{G V^2}{m}, \qquad H := \Ent_{P_x}(R) - \frac{d}{2}\log(1/u),
\]
and for any $\lambda \ge 0$, set
\[
B_\lambda := \frac{1}{\sigma_\lambda(c)^2}\,\E_Q\!\left[\abs{Y_c^{(\lambda)}}^2\right] \qquad \big(\text{for } \lambda = 0:\ B := \E_Q[\abs{b_c}^2] = c\,B_0 \le B_0\big).
\]
Then for every $\lambda \ge 0$ and every $\alpha \in (0,1)$, there exist a constant $C = C(M,\hatg,\lambda,\alpha) < \infty$, independent of $(x,y,F,c)$, and a threshold $c_* = c_*(F,x,y,\lambda,\alpha) \in (\max\{s, c_0(\alpha,\lambda), 3/4\}, 1)$ such that for all $c \in (c_*, 1)$:
\begin{align}
\max\!\big\{\Ent_{\mu_{x,y}}(F^2),\; \alpha B_\lambda\big\} &\le 2H + C, \label{eq:comp-ent-B}\\
\E_Q\!\left[\norm{D\log R}_{\Hcm}^2\right] &\le 4\,\cE_{\mu_{x,y}}(F) + 8 + 24 d^2. \label{eq:comp-grad}
\end{align}
\end{lemma}

\begin{proof}
By compactness and connectedness of $M$,
\[
0 < p_{\min} := \inf_{w,z\in M} p_1(w,z) \le \sup_{w,z\in M} p_1(w,z) =: p_{\max} < \infty.
\]
Since $\E_{\mu_{x,y}}[G] = 2$, Lemma~\ref{lem:cutoff}(ii)--(iii) yields $c_1 \in (\max\{s, 1 - r_0^2/4, 3/4\}, 1)$ such that for all $c \in (c_1, 1)$ and $j \in \{1,2\}$, $p_{\min} \le \E_{P_x}[G V^j]/I_j(u,y) \le 3 p_{\max}$, and hence $C_2^{-1} u^{d/2} \le m = \E_{P_x}[G V^2] \le \E_{P_x}[G V] \le C_2 u^{d/2}$ with $C_2$ independent of $(x,y,F,c)$.

For any $Y > 0$ with $\E_{P_x}[VY] < \infty$ and $\log Y \in L^1(Q)$, Jensen's inequality gives
\[
\E_Q[\log Y] - \Ent_{P_x}(R) = \E_Q\!\left[\log\frac{VY}{R}\right] + \E_Q\!\left[\log\frac{1}{V}\right] \le \log\E_{P_x}[VY] + \log\frac{\E_{P_x}[GV]}{m},
\]
so $\E_Q[\log Y] \le H + \log(u^{-d/2}\E_{P_x}[VY]) + \log C_2^2$. Taking $Y = G$ gives $\E_Q[\log G] \le H + \log C_2^3$, while Lemma~\ref{lem:cutoff}(iii) implies $\lim_{c\uparrow 1}\E_Q[\log G] = \frac{1}{2}\E_{\mu_{x,y}}[G\log G] \ge \frac{1}{2}\Ent_{\mu_{x,y}}(F^2)$ (as $(1+t)\log(1+t) \ge t\log t$). Taking $Y = \exp(\frac{\alpha\abs{Y_c^{(\lambda)}}^2}{2\sigma_\lambda(c)^2})$ and applying Proposition~\ref{prop:exp-int} with $k = V_{u,y}$ and \eqref{eq:volume-asymp} gives $u^{-d/2}\E_{P_x}[VY] \le C_{\alpha,\lambda} C_1$, whence $\frac{\alpha}{2} B_\lambda \le H + \log(C_{\alpha,\lambda} C_1 C_2^2)$ (with $B_\lambda < \infty$ since $R$ is bounded for fixed $F,c$). This proves \eqref{eq:comp-ent-B}.

For \eqref{eq:comp-grad}, $D\log R = \frac{2F}{G}DF + D\log V^2$ and $F^2/G \le 1$ give
\[
\E_Q\!\left[\norm{D\log R}_{\Hcm}^2\right] \le \frac{8}{m}\E_{P_x}\!\left[V^2\norm{DF}_{\Hcm}^2\right] + 2\E_Q\!\left[\norm{D\log V^2}_{\Hcm}^2\right].
\]
Since $f \in C^\infty(M^n)$ and $M$ is compact, $\norm{DF}_{\Hcm}^2 \in L^\infty(\cF_s, P_x)$, so Lemma~\ref{lem:cutoff}(iii) yields
\[
\lim_{c\uparrow 1} \frac{1}{m}\E_{P_x}\!\left[V^2\norm{DF}_{\Hcm}^2\right] = \frac{1}{2}\cE_{\mu_{x,y}}(F).
\]
Combining this limit with \eqref{eq:grad-V-bound} and taking $c_*$ close enough to $1$ yields \eqref{eq:comp-grad}.
\end{proof}

\section{Defective Logarithmic Sobolev Inequality}\label{sec:defective-lsi}

We now establish the defective logarithmic Sobolev inequality \eqref{eq:defective-lsi-xy} uniformly in $(x,y) \in M \times M$ for all $T > 0$ and all compact connected $(M,g)$ satisfying \eqref{eq:ricci-pinch}. Working on the rescaled unit-time manifold $(M,\hatg = T^{-1}g)$ as in Lemma~\ref{lem:rescaling}, recall from \eqref{eq:E-bound} that $\frac{1}{2}\Ric_{U_t} = \lambda\Id + E_t$ with $\lambda = \frac{1}{2}T\kappa > 0$ and $\norm{E_t}_{\op} \le \varepsilon := \delta\lambda$.

Throughout this section, for a fixed smooth cylinder $F \in \cC$ ($\E_{\mu_{x,y}}[F^2] = 1$) supported on $[0,s]$ and $c \in (s,1)$ ($u = 1 - c$), let $R = GV^2/m = dQ/dP_x \in \cC$ as in Lemma~\ref{lem:comparison}, and let $L_t := \E_{P_x}[R \mid \cF_t] = 1 + \int_0^t \xi_r \cdot db_r$ be its martingale representation from Theorem~\ref{thm:fang}. Since $0 < \min R \le L_t \le \max R < \infty$ and $\xi$ is bounded by \eqref{eq:xi-bound} (as $\Ric_{\hatg} \ge 0$), the drift $v_t := \xi_t / L_t$ is uniformly bounded and predictable on $[0,c]$, and Girsanov's theorem implies that
\[
b_t^Q := b_t - \int_0^t v_r\,dr, \qquad 0 \le t \le c,
\]
is a standard $\R^d$-Brownian motion under $Q$. Writing $\log R = \int_0^c v_t \cdot db_t^Q + \frac{1}{2}\int_0^c \abs{v_t}^2\,dt$ and taking $Q$-expectations yields
\begin{equation}\label{eq:ent-v}
2\Ent_{P_x}(R) = \E_Q \int_0^c \abs{v_t}^2\,dt, \qquad 2\E_Q \int_0^c b_t \cdot v_t\,dt = B - cd,
\end{equation}
where the second identity follows by taking $Q$-expectations in $d\abs{b_t}^2 = 2b_t \cdot db_t^Q + (2b_t \cdot v_t + d)\,dt$.

\subsection{\texorpdfstring{Standard-Bridge Closure: Positive Einstein Manifolds (All $T > 0$) and Small $\lambda$}{Standard-Bridge Closure: Positive Einstein Manifolds (All T > 0) and Small lambda}}\label{subsec:std-bridge}

\begin{proposition}[Standard-Bridge Defective LSI]\label{prop:defective-std}
Let $(M,\hatg)$ be a compact connected Riemannian manifold ($d \ge 2$) satisfying \eqref{eq:E-bound} with $\lambda > 0$ and $\delta \ge 0$. Suppose either:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Positive Einstein)} $\delta = 0$ and $\lambda > 0$ is arbitrary; or
\item \textup{(Pinched Positive Ricci, $\lambda \le 1$)} $\lambda \in (0,1]$ and $\delta \le \frac{1}{15}$.
\end{enumerate}
Then there exist finite constants $A, B_{\mathrm{def}} \ge 0$ depending only on $(M,\hatg,\lambda,\delta)$, independent of $x, y \in M$, such that for all $x,y \in M$ and all $F \in \Ddom_{\mu_{x,y}}^{1,2}$,
\begin{equation}\label{eq:defective-unit}
\Ent_{\mu_{x,y}}(F^2) \le A\,\cE_{\mu_{x,y}}(F) + B_{\mathrm{def}}\,\norm{F}_{L^2(\mu_{x,y})}^2.
\end{equation}
\end{proposition}

\begin{proof}
For the positive Einstein case (a), we follow the standard-bridge closure of \cite[Lemma~3.6 and Section~3.3]{LinWu2026sphere} using our general-manifold identities from Sections~\ref{sec:ibp}--\ref{sec:reversal-weights}; the pinched perturbation bounds in (b) and the damped bridge method in Section~\ref{subsec:ou-bridge} are new. It suffices to prove \eqref{eq:defective-unit} for $F \in \cC$ with $\E_{\mu_{x,y}}[F^2] = 1$; homogeneity extends it to all $F \in \cC$, and graph-norm approximation together with Fatou's lemma (using $u\log u \ge -e^{-1}$) extends it to $\Ddom_{\mu_{x,y}}^{1,2}$ verbatim as in \cite[Section~3.3]{LinWu2026sphere}.

Fix $F \in \cC$ with $\E_{\mu_{x,y}}[F^2] = 1$, choose $\alpha \in (0,1)$ as specified below, and let $c \in (c_*, 1)$ be as in Lemma~\ref{lem:comparison} (with $\lambda = 0$ in \eqref{eq:comp-ent-B}). Set $u_t := 1 - t$ and define the Euclidean bridge driven by $b^Q$, the adapted direction $a$, and the loop direction $h \in \Hcm$ by
\[
Z_t := u_t \int_0^t \frac{db_r^Q}{u_r}, \qquad a_t := b_t - Z_t \quad (0 \le t \le c), \qquad
h_t := \begin{cases} a_t - t b_c, & 0 \le t \le c,\\ (1-t)(u b_c - Z_c)/u, & c < t \le 1, \end{cases}
\]
with $N := \E_Q[\norm{h}_{\Hcm}^2]$. Then $dZ_t = db_t^Q - \frac{Z_t}{u_t}\,dt$, $\E_Q[\abs{Z_t}^2] = d\,t(1-t)$, and $da_t = (v_t + \frac{Z_t}{u_t})\,dt$, so $\dot{a}_t = v_t + \frac{Z_t}{u_t} \in L^2(P_x \otimes dt) \cap L^2(Q \otimes dt)$ is predictable and $v_t = \dot{h}_t + b_c - \frac{Z_t}{1-t}$ for a.e.\ $t \in (0,c)$. As in \cite[Lemma~3.6]{LinWu2026sphere}, direct expansion of $\norm{h}_{\Hcm}^2 = \int_0^c \abs{\dot{a}_t - b_c}^2\,dt + \frac{\abs{u b_c - Z_c}^2}{u} = \int_0^c \abs{\dot{a}_t}^2\,dt - \abs{b_c}^2 + \frac{\abs{Z_c}^2}{u}$ together with $\frac{\E_Q\abs{Z_c}^2}{u} + \E_Q\int_0^c \abs{\dot{a}_t - v_t}^2\,dt = cd + d\int_0^c \frac{t}{1-t}\,dt = d\log(1/u)$ and \eqref{eq:ent-v} gives the exact identity
\begin{equation}\label{eq:std-energy}
2\E_Q \int_0^c \dot{a}_t \cdot v_t\,dt = N + B + 2H.
\end{equation}

Applying Theorem~\ref{thm:fang} \eqref{eq:adapted-ibp} to $\Psi = R$ (using $\xi_t = L_t v_t$ and $\E_{P_x}[L_t K_t] = \E_Q[K_t]$ for $\cF_t$-measurable $K_t$), decomposing $\frac{1}{2}\Ric_{U_t} = \lambda\Id + E_t$, substituting $a_t = b_t - Z_t$, and using \eqref{eq:ent-v} and \eqref{eq:std-energy} yields
\[
2\E_{P_x}[D_a R] = 2H + N + (1 + \lambda) B - \lambda cd - 2\lambda\,\E_Q \int_0^c Z_t \cdot v_t\,dt + 2\mathcal{R}_1, \qquad \mathcal{R}_1 := \E_Q \int_0^c (E_t a_t)\cdot v_t\,dt.
\]
Here $\E_Q\int_0^c Z_t \cdot v_t\,dt = \E_Q\int_0^c Z_t \cdot (\dot{h}_t + b_c)\,dt - \E_Q\int_0^c \frac{\abs{Z_t}^2}{u_t}\,dt \le \frac{\sqrt{d}}{2}(\sqrt{N} + \sqrt{B})$.

Next, applying Theorem~\ref{thm:anticipative-ibp} \eqref{eq:anticipative-ibp-split} to $\Psi = R$ with $\eta_t = t b_c$ and using $b_t \cdot (b_c - b_t) = \frac{1}{4}\abs{b_c}^2 - \abs{b_t - b_c/2}^2 \le \frac{1}{4}\abs{b_c}^2$ gives
\[
\E_{P_x}[D_\eta R] \le B - cd + \frac{\lambda c}{4} B + \mathcal{R}_2 + \mathcal{R}_3 + \mathcal{R}_4,
\]
where
\begin{align*}
\mathcal{R}_2 &:= \E_Q\!\left[b_c \cdot \int_0^c t E_t\,db_t - \int_0^c t\tr(E_t)\,dt\right], \qquad \mathcal{R}_3 := -2\E_Q\!\left[\int_0^c \!\left(\int_0^t s E_s\,db_s\right)\cdot db_t\right],\\
\mathcal{R}_4 &:= -\frac{1}{4}\E_Q\!\left[\int_0^c \!\left(\int_0^t s\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds\right)\cdot db_t\right].
\end{align*}
Since $D_a R = D_h R + D_\eta R$ on $[0,c]$, subtracting $2\E_{P_x}[D_\eta R]$ from $2\E_{P_x}[D_a R]$ gives
\begin{equation}\label{eq:std-master}
2H + N \le \left(1 - \lambda + \frac{\lambda c}{2}\right) B + 2\abs{\E_{P_x}[D_h R]} + 2\sum_{k=1}^4 \abs{\mathcal{R}_k} + C_0(d,\lambda)\big(1 + \sqrt{N} + \sqrt{B}\big).
\end{equation}
By the chain rule, Cauchy--Schwarz, and Lemma~\ref{lem:comparison} \eqref{eq:comp-grad},
\begin{equation}\label{eq:DhR-bound}
2\abs{\E_{P_x}[D_h R]} = 2\abs{\E_Q[\ip{D\log R}{h}_{\Hcm}]} \le 2\big(\E_Q[\norm{D\log R}_{\Hcm}^2]\big)^{1/2}\sqrt{N} \le C_d\sqrt{(1 + \cE_{\mu_{x,y}}(F)) N}.
\end{equation}

\emph{Case (a): Positive Einstein ($\delta = 0$, any $\lambda > 0$).} Here $\mathcal{R}_1 = \mathcal{R}_2 = \mathcal{R}_3 = \mathcal{R}_4 = 0$ identically. Put $q := \max\{1 - \lambda/2, 0\} < 1$ and $\alpha := (1+q)/2 \in (q,1)$. Since $1 - \lambda + \frac{\lambda c}{2} \le 1 - \frac{\lambda}{2} \le q$ and $\alpha B \le \alpha B_0 \le 2H + C$ by \eqref{eq:comp-ent-B}, \eqref{eq:std-master}--\eqref{eq:DhR-bound} yield
\[
(\alpha - q) B + N \le C\big(1 + \sqrt{(1 + \cE_{\mu_{x,y}}(F)) N} + \sqrt{B}\big).
\]
By Young's inequality, $B + N \le C'(1 + \cE_{\mu_{x,y}}(F))$, and substituting back into \eqref{eq:std-master} and \eqref{eq:comp-ent-B} gives $\Ent_{\mu_{x,y}}(F^2) \le 2H + C \le A\cE_{\mu_{x,y}}(F) + B_{\mathrm{def}}$ uniformly in $(x,y) \in M\times M$.

\emph{Case (b): Pinched positive Ricci ($\lambda \in (0,1]$, $\delta \le \frac{1}{15}$).} We bound $\abs{\mathcal{R}_1}, \dots, \abs{\mathcal{R}_4}$ uniformly in $c \in (3/4, 1)$ using $a_t = h_t + t b_c$, $\abs{h_t} \le \sqrt{t(1-t)}\norm{h}_{\Hcm}$, $v_t = (\dot{h}_t + b_c) - \frac{Z_t}{1-t}$, and the convergent integrals $\int_0^1 \sqrt{\frac{t}{1-t}}\,dt = \frac{\pi}{2}$, $\int_0^1 t\sqrt{\frac{t}{1-t}}\,dt = \frac{3\pi}{8}$, and $\int_0^1 t^2\sqrt{\frac{t}{1-t}}\,dt = \frac{5\pi}{16}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
\item \emph{Bound on $2\abs{\mathcal{R}_1}$.} We have $(\E_Q\int_0^c \abs{a_t}^2\,dt)^{1/2} \le \frac{1}{\sqrt{6}}\sqrt{N} + \frac{1}{\sqrt{3}}\sqrt{B}$ and $(\E_Q\int_0^c \abs{\dot{h}_t + b_c}^2\,dt)^{1/2} \le \sqrt{N} + \sqrt{B}$. For the bridge piece, Cauchy--Schwarz at each $t$ gives
\[
\E_Q \int_0^c \abs{a_t}\frac{\abs{Z_t}}{1-t}\,dt \le \sqrt{d}\int_0^c \left(t\sqrt{N} + t\sqrt{\frac{t}{1-t}}\sqrt{B}\right) dt \le \sqrt{d}\left(\frac{1}{2}\sqrt{N} + \frac{3\pi}{8}\sqrt{B}\right).
\]
Hence
\[
2\abs{\mathcal{R}_1} \le 2\varepsilon\left(\frac{1}{\sqrt{6}}\sqrt{N} + \frac{1}{\sqrt{3}}\sqrt{B}\right)(\sqrt{N} + \sqrt{B}) + 2\varepsilon\sqrt{d}\left(\frac{1}{2}\sqrt{N} + \frac{3\pi}{8}\sqrt{B}\right).
\]
\item \emph{Decomposition of $\int_0^t s E_s\,db_s$.} Write $\int_0^t s E_s\,db_s = M_t + V_t$, where $M_t := \int_0^t s E_s\,db_s^Q$ is a $Q$-martingale with $\norm{M_t}_{L^2(Q)} \le \varepsilon\sqrt{d}\,\frac{t^{3/2}}{\sqrt{3}}$ (since $\norm{E_s}_{\HS}^2 \le d\varepsilon^2$) and $V_t := \int_0^t s E_s v_s\,ds$. By Cauchy--Schwarz and Minkowski's integral inequality,
\[
\norm{V_t}_{L^2(Q)} \le \varepsilon\left(\frac{t^{3/2}}{\sqrt{3}}(\sqrt{N} + \sqrt{B}) + \int_0^t s\frac{\norm{Z_s}_{L^2(Q)}}{1-s}\,ds\right) \le \varepsilon\left(\frac{t^{3/2}}{\sqrt{3}}(\sqrt{N} + \sqrt{B}) + \frac{3\pi}{8}\sqrt{d}\right).
\]
\item \emph{Bound on $2\abs{\mathcal{R}_2}$.} Since $\mathcal{R}_2 = \E_Q[b_c \cdot (M_c + V_c)] - \E_Q\int_0^c t\tr(E_t)\,dt$ and $\abs{\tr(E_t)} \le d\varepsilon$,
\[
2\abs{\mathcal{R}_2} \le 2\varepsilon\left(\frac{1}{\sqrt{3}} B + \frac{1}{\sqrt{3}}\sqrt{BN}\right) + 2\varepsilon\sqrt{d}\left(\frac{1}{\sqrt{3}} + \frac{3\pi}{8}\right)\sqrt{B} + d\varepsilon.
\]
\item \emph{Bound on $2\abs{\mathcal{R}_3}$.} Because $\sup_{t\le c}\E_Q[\abs{M_t + V_t}^2] < \infty$, the stochastic integral $\int_0^c (M_t + V_t)\cdot db_t^Q$ has zero $Q$-expectation, so $\mathcal{R}_3 = -2\E_Q\int_0^c (M_t + V_t)\cdot v_t\,dt$. Splitting $v_t = (\dot{h}_t + b_c) - \frac{Z_t}{1-t}$ and using $(\int_0^1 \frac{t^3}{3}\,dt)^{1/2} = \frac{1}{2\sqrt{3}}$ and $\int_0^1 \sqrt{\frac{t}{1-t}}\,dt = \frac{\pi}{2}$ yields
\[
2\abs{\mathcal{R}_3} \le \frac{2\varepsilon}{\sqrt{3}}(\sqrt{N} + \sqrt{B})^2 + C_1(d)\,\varepsilon(\sqrt{N} + \sqrt{B} + 1).
\]
\item \emph{Bound on $2\abs{\mathcal{R}_4}$.} Put $W_t := \int_0^t s\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds$. Since $\abs{W_t} \le \frac{1}{2} t^2 \norm{\nabla^{\hatg} S_{\hatg}}_\infty$ deterministically, $\int_0^c W_t \cdot db_t^Q$ has zero $Q$-expectation, and
\[
2\abs{\mathcal{R}_4} = \frac{1}{2}\abs{\E_Q \int_0^c W_t \cdot v_t\,dt} \le \norm{\nabla^{\hatg} S_{\hatg}}_\infty\left(\frac{1}{4\sqrt{5}}(\sqrt{N} + \sqrt{B}) + \frac{5\pi\sqrt{d}}{64}\right).
\]
In particular, $\norm{\nabla^{\hatg} S_{\hatg}}_\infty$ enters only in the lower-order sublinear term.
\end{enumerate}

Summing the quadratic contributions in (1), (3), and (4) and applying $\sqrt{BN} \le \frac{1}{2}(B + N)$ gives
\[
\varepsilon\!\left[\left(\frac{2}{\sqrt{6}} + \frac{2}{\sqrt{3}}\right) N + \frac{6}{\sqrt{3}} B + \left(\frac{2}{\sqrt{6}} + \frac{8}{\sqrt{3}}\right)\frac{B+N}{2}\right] \le 5\varepsilon\,N + \frac{13}{2}\varepsilon\,B
\]
(since $\frac{3}{\sqrt{6}} + \frac{6}{\sqrt{3}} < 4.69 < 5$ and $\frac{1}{\sqrt{6}} + \frac{10}{\sqrt{3}} < 6.19 < \frac{13}{2}$). Substituting into \eqref{eq:std-master} with $1 - \lambda + \frac{\lambda c}{2} \le 1 - \frac{\lambda}{2}$ and $\varepsilon = \delta\lambda$:
\[
2H + (1 - 5\delta\lambda) N \le \left(1 - \frac{\lambda}{2} + \frac{13}{2}\delta\lambda\right) B + C\big(1 + \sqrt{(1 + \cE_{\mu_{x,y}}(F)) N} + \sqrt{B}\big).
\]
For $\lambda \in (0,1]$ and $\delta \le \frac{1}{15}$, we have $1 - 5\delta\lambda \ge \frac{2}{3} > 0$ and $q_\delta := 1 - \frac{\lambda}{2} + \frac{13}{2}\delta\lambda \le 1 - \frac{\lambda}{30} < 1$. Choosing $\alpha := (1 + q_\delta)/2 \in (q_\delta, 1)$ in Lemma~\ref{lem:comparison} (so $\alpha B \le \alpha B_0 \le 2H + C$ and $\alpha - q_\delta \ge \frac{\lambda}{60} > 0$) yields
\[
(\alpha - q_\delta) B + \frac{2}{3} N \le C\big(1 + \sqrt{(1 + \cE_{\mu_{x,y}}(F)) N} + \sqrt{B}\big),
\]
and Young's inequality closes \eqref{eq:defective-unit} uniformly in $(x,y) \in M \times M$.
\end{proof}

\subsection{\texorpdfstring{The Damped Bridge Method ($\lambda \ge 1$)}{The Damped Bridge Method (lambda >= 1)}}\label{subsec:ou-bridge}

In Proposition~\ref{prop:defective-std}(b), the coefficient $1 - 5\delta\lambda$ on $N$ turns negative when $\lambda = \frac{1}{2}T\kappa \gg 1$ (i.e.\ for large durations $T$) because the undamped bridge places only $N = \E_Q[\norm{h}_{\Hcm}^2]$ on the left-hand side. We now resolve the large-$\lambda$ regime ($\lambda \ge 1$) completely by introducing an exponentially damped Ornstein--Uhlenbeck bridge at rate $\lambda$, which places $N + K_\lambda$ (where $K_\lambda := \lambda^2\E_Q\int_0^c \abs{h_t}^2\,dt$ integrates over $[0,c]$) on the left-hand side and cancels every factor of $\lambda$ in all quadratic perturbations.

Fix $\lambda \ge 1$ and $c \in (3/4, 1)$ ($u = 1 - c$). Define:
\begin{itemize}[leftmargin=1.5em]
\item the OU anti-development $Y_t := Y_t^{(\lambda)} = \int_0^t e^{-\lambda(t-s)}\,db_s$ ($dY_t = -\lambda Y_t\,dt + db_t^Q + v_t\,dt$, $Y_0 = 0$);
\item the OU bridge driven by $b^Q$:
\[
Z_t^\lambda := \sinh\big(\lambda(1-t)\big)\int_0^t \frac{db_s^Q}{\sinh(\lambda(1-s))}, \qquad 0 \le t \le c;
\]
\item the adapted direction $a_t := Y_t - Z_t^\lambda$ ($0 \le t \le c$), profile $\phi(t) := \frac{\sinh(\lambda t)}{\sinh(\lambda c)}$ ($\phi(0) = 0$, $\phi(c) = 1$, $\dot{\phi}(t) + \lambda\phi(t) = \frac{\lambda e^{\lambda t}}{\sinh(\lambda c)}$), anticipative direction $\eta_t := \phi(t) Y_c$, and loop direction $h \in \Hcm$ given by
\[
h_t := \begin{cases} a_t - \phi(t) Y_c, & 0 \le t \le c,\\ -\dfrac{1-t}{u}\,Z_c^\lambda, & c < t \le 1. \end{cases}
\]
\end{itemize}
Put
\[
N := \E_Q[\norm{h}_{\Hcm}^2], \qquad K_\lambda := \lambda^2\,\E_Q \int_0^c \abs{h_t}^2\,dt, \qquad B_\lambda := \frac{\lambda e^{\lambda c}}{\sinh(\lambda c)}\,\E_Q[\abs{Y_c}^2] = \frac{\E_Q[\abs{Y_c}^2]}{\sigma_\lambda(c)^2}.
\]

\begin{lemma}[OU-Bridge Energy Identity]\label{lem:ou-energy}
For $\lambda \ge 1$ and $c \in (3/4, 1)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The process $a$ is absolutely continuous with predictable derivative $\dot{a} \in L^2(P_x \otimes dt) \cap L^2(Q \otimes dt)$ satisfying
\begin{equation}\label{eq:ou-a-deriv}
\dot{a}_t + \lambda a_t = v_t + \kappa_\lambda(t)\,Z_t^\lambda, \qquad \kappa_\lambda(t) := \lambda\big(\coth(\lambda(1-t)) - 1\big) = \frac{\lambda e^{-\lambda(1-t)}}{\sinh(\lambda(1-t))},
\end{equation}
and $\E_Q[\abs{Z_t^\lambda}^2] = d\,\dfrac{\sinh(\lambda t)\sinh(\lambda(1-t))}{\lambda\sinh(\lambda)}$ for all $t \in [0,c]$.
\item One has $h \in L^2(Q;\Hcm)$, and setting
\[
C_\lambda(c) := \E_Q \int_0^c \kappa_\lambda(t)^2 \abs{Z_t^\lambda}^2\,dt + \frac{\E_Q[\abs{Z_c^\lambda}^2]}{u} - d\log(1/u),
\]
we have $\lim_{c\uparrow 1} C_\lambda(c) = d\log(\sigma_\lambda(1)^2)$ and the exact energy identity
\begin{equation}\label{eq:ou-energy}
2\E_Q \int_0^c (\dot{a}_t + \lambda a_t)\cdot v_t\,dt = 2H + N + K_\lambda + B_\lambda - C_\lambda(c) + \lambda\E_Q[\abs{Z_c^\lambda}^2] - \frac{2\lambda e^{\lambda c}}{\sinh(\lambda c)}\E_Q[Z_c^\lambda \cdot Y_c].
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Differentiating $Z_t^\lambda$ yields $dZ_t^\lambda = db_t^Q - \lambda\coth(\lambda(1-t)) Z_t^\lambda\,dt$, so $da_t = dY_t - dZ_t^\lambda = (-\lambda a_t + v_t + \kappa_\lambda(t) Z_t^\lambda)\,dt$, proving \eqref{eq:ou-a-deriv}. By It\^o's isometry under $Q$,
\begin{align*}
\E_Q[\abs{Z_t^\lambda}^2]
&= d\sinh^2(\lambda(1-t))\int_0^t \frac{ds}{\sinh^2(\lambda(1-s))} \\
&= \frac{d}{\lambda}\sinh^2(\lambda(1-t))\big[\coth(\lambda(1-t)) - \coth(\lambda)\big] = d\frac{\sinh(\lambda t)\sinh(\lambda(1-t))}{\lambda\sinh(\lambda)}.
\end{align*}
Since $v$ and $\kappa_\lambda$ are bounded on $[0,c]$, $\dot{a} \in L^2(Q\otimes dt) \cap L^2(P_x \otimes dt)$. Because $a_c - \phi(c) Y_c = -Z_c^\lambda$, the two branches of $h$ agree at $c$, so $h \in L^2(Q;\Hcm)$ with $\norm{h}_{\Hcm}^2 = \int_0^c \abs{\dot{h}_t}^2\,dt + \frac{\abs{Z_c^\lambda}^2}{u}$.

(ii) Writing $\sinh(\lambda t) = \sinh(\lambda)\cosh(\lambda(1-t)) - \cosh(\lambda)\sinh(\lambda(1-t))$, substituting $x = \lambda(1-t)$, and using the algebraic identity $e^{-2x}\coth x = \coth x - 1 - e^{-2x}$, we compute
\begin{align*}
\E_Q \int_0^c \kappa_\lambda(t)^2 \abs{Z_t^\lambda}^2\,dt
&= d\int_{\lambda u}^{\lambda} \big(e^{-2x}\coth x - \coth(\lambda) e^{-2x}\big)\,dx \\
&= d\int_{\lambda u}^{\lambda} \big(\coth x - 1 - (1 + \coth\lambda)e^{-2x}\big)\,dx \\
&= d\log\frac{\sinh\lambda}{\sinh(\lambda u)} - d\lambda c - d\frac{1 + \coth\lambda}{2}(e^{-2\lambda u} - e^{-2\lambda}).
\end{align*}
Since $\log\frac{\sinh\lambda}{\sinh(\lambda u)} - \lambda = \log\frac{1}{u} + \log\frac{\lambda u}{\sinh(\lambda u)} + \log(\sigma_\lambda(1)^2)$, $\frac{1+\coth\lambda}{2}(1 - e^{-2\lambda}) = 1$, and $\frac{\E_Q[\abs{Z_c^\lambda}^2]}{u} = d\frac{\sinh(\lambda c)\sinh(\lambda u)}{\lambda u \sinh\lambda} \to d$ as $u \downarrow 0$, we obtain $\lim_{c\uparrow 1} C_\lambda(c) = d\log(\sigma_\lambda(1)^2)$.

Expanding $\E_Q\int_0^c \abs{(\dot{a}_t + \lambda a_t) - v_t}^2\,dt + \frac{\E_Q[\abs{Z_c^\lambda}^2]}{u} = d\log(1/u) + C_\lambda(c)$ via $2\Ent_{P_x}(R) = \E_Q\int_0^c \abs{v_t}^2\,dt = 2H + d\log(1/u)$ gives
\[
2\E_Q \int_0^c (\dot{a}_t + \lambda a_t)\cdot v_t\,dt = 2H + \E_Q \int_0^c \abs{\dot{a}_t + \lambda a_t}^2\,dt + \frac{\E_Q[\abs{Z_c^\lambda}^2]}{u} - C_\lambda(c).
\]
Finally, substitute $\dot{a}_t + \lambda a_t = (\dot{h}_t + \lambda h_t) + \frac{\lambda e^{\lambda t}}{\sinh(\lambda c)} Y_c$ and integrate by parts using $h_0 = 0$ and $h_c = -Z_c^\lambda$:
\begin{align*}
\int_0^c \abs{\dot{h}_t + \lambda h_t}^2\,dt &= \int_0^c \abs{\dot{h}_t}^2\,dt + \lambda^2 \int_0^c \abs{h_t}^2\,dt + \lambda\abs{Z_c^\lambda}^2, \\
\int_0^c \left(\frac{\lambda e^{\lambda t}}{\sinh(\lambda c)}\right)^2 dt &= \frac{\lambda e^{\lambda c}}{\sinh(\lambda c)},\\
2\int_0^c (\dot{h}_t + \lambda h_t)\cdot \frac{\lambda e^{\lambda t}}{\sinh(\lambda c)} Y_c\,dt &= \frac{2\lambda}{\sinh(\lambda c)} Y_c \cdot \int_0^c \frac{d}{dt}(e^{\lambda t} h_t)\,dt = -\frac{2\lambda e^{\lambda c}}{\sinh(\lambda c)} Z_c^\lambda \cdot Y_c.
\end{align*}
Taking $Q$-expectations yields \eqref{eq:ou-energy}.
\end{proof}

\begin{lemma}[OU Anticipative Identity and Universal Positivity Margin]\label{lem:ou-anticipative}
Let $\eta_t = \phi(t) Y_c$ with $\phi(t) = \frac{\sinh(\lambda t)}{\sinh(\lambda c)}$, and put $M_t^* := e^{-\lambda(c-t)} Y_t$. Then
\begin{equation}\label{eq:ou-anticipative}
\E_{P_x}[D_\eta R] = B_\lambda - \frac{\lambda^2}{\sinh(\lambda c)}\E_Q \int_0^c e^{\lambda(c-2t)}\abs{M_t^* - Y_c}^2\,dt - \frac{d}{2} - \frac{\lambda c d e^{-\lambda c}}{2\sinh(\lambda c)} + \mathcal{R}_2^{\mathrm{OU}} + \mathcal{R}_3^{\mathrm{OU}} + \mathcal{R}_4^{\mathrm{OU}},
\end{equation}
where
\begin{align*}
\mathcal{R}_2^{\mathrm{OU}} &:= \E_Q\!\left[Y_c \cdot \int_0^c \phi(t) E_t\,db_t - \int_0^c e^{-\lambda(c-t)}\phi(t)\tr(E_t)\,dt\right],\\
\mathcal{R}_3^{\mathrm{OU}} &:= -2\E_Q\!\left[\int_0^c e^{-\lambda(c-t)}\!\left(\int_0^t \phi(s) E_s\,db_s\right)\cdot db_t\right],\\
\mathcal{R}_4^{\mathrm{OU}} &:= -\frac{1}{4}\E_Q\!\left[\int_0^c e^{-\lambda(c-t)}\!\left(\int_0^t \phi(s)\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds\right)\cdot db_t\right].
\end{align*}
Moreover, for all $\lambda \ge 1$ and $c \in (3/4, 1)$,
\begin{equation}\label{eq:ou-margin}
K_\lambda + \frac{2\lambda^2}{\sinh(\lambda c)}\E_Q \int_0^c e^{\lambda(c-2t)}\abs{M_t^* - Y_c}^2\,dt \ge \frac{1}{2} K_\lambda + \frac{1}{10} B_\lambda - d.
\end{equation}
\end{lemma}

\begin{proof}
Apply Theorem~\ref{thm:anticipative-ibp} \eqref{eq:anticipative-ibp} to $\Psi = R$ with $\gamma = \lambda$ and $\dot{\phi}(t) + \lambda\phi(t) = \frac{\lambda e^{\lambda t}}{\sinh(\lambda c)}$. In the first expectation of \eqref{eq:anticipative-ibp}:
\begin{itemize}[leftmargin=1.5em]
\item $Y_c \cdot \int_0^c \frac{\lambda e^{\lambda t}}{\sinh(\lambda c)}\,db_t = \frac{\lambda e^{\lambda c}}{\sinh(\lambda c)}\abs{Y_c}^2$, which has $Q$-expectation $B_\lambda$;
\item $-d\int_0^c e^{-\lambda(c-t)}\frac{\lambda e^{\lambda t}}{\sinh(\lambda c)}\,dt = -d$.
\end{itemize}
For the third term $-2\lambda\int_0^c e^{-\lambda(c-t)} A_t \cdot db_t$ with $A_t := \int_0^t \phi(s)\,db_s$, observe that $dM_t^* = e^{-\lambda(c-t)}\,db_t$ ($M_0^* = 0$, $M_c^* = Y_c$), $Y_t = e^{\lambda(c-t)} M_t^*$, and $db_s = dY_s + \lambda Y_s\,ds$. Integrating $A_t$ by parts using $\lambda\phi(s) - \dot{\phi}(s) = -\frac{\lambda e^{-\lambda s}}{\sinh(\lambda c)}$ gives
\[
A_t = \phi(t) e^{\lambda(c-t)} M_t^* - \frac{\lambda}{\sinh(\lambda c)} F(t), \qquad F(t) := \int_0^t e^{\lambda(c-2s)} M_s^*\,ds.
\]
Using $2 M_t^* \cdot dM_t^* = d\abs{M_t^*}^2 - d e^{-2\lambda(c-t)}\,dt$ and $\frac{d}{dt}(\phi(t) e^{\lambda(c-t)}) = \frac{\lambda e^{\lambda(c-2t)}}{\sinh(\lambda c)}$ for the first term, and finite-variation integration by parts for the second, we obtain
\begin{align*}
-2\lambda \int_0^c A_t \cdot dM_t^*
&= -\lambda\abs{Y_c}^2 + \frac{\lambda^2}{\sinh(\lambda c)}\int_0^c e^{\lambda(c-2t)}\abs{M_t^*}^2\,dt + \lambda d\int_0^c \phi(t) e^{-\lambda(c-t)}\,dt \\
&\quad + \frac{2\lambda^2}{\sinh(\lambda c)}\left(Y_c \cdot F(c) - \int_0^c M_t^* \cdot dF(t)\right) \\
&= -\lambda\abs{Y_c}^2 + \frac{\lambda^2}{\sinh(\lambda c)}\int_0^c e^{\lambda(c-2t)}\big(2 M_t^* \cdot Y_c - \abs{M_t^*}^2\big)\,dt + \frac{d}{2} - \frac{\lambda c d e^{-\lambda c}}{2\sinh(\lambda c)}.
\end{align*}
Completing the square $2 M_t^* \cdot Y_c - \abs{M_t^*}^2 = \abs{Y_c}^2 - \abs{M_t^* - Y_c}^2$ and evaluating $\frac{\lambda^2}{\sinh(\lambda c)}\int_0^c e^{\lambda(c-2t)}\,dt = \lambda$ cancels $-\lambda\abs{Y_c}^2$ identically, proving \eqref{eq:ou-anticipative}.

To prove \eqref{eq:ou-margin}, substitute $Y_t = h_t + \phi(t) Y_c + Z_t^\lambda$ to get
\[
M_t^* - Y_c = e^{-\lambda(c-t)}\big(h_t - \psi(t) Y_c\big) + e^{-\lambda(c-t)} Z_t^\lambda, \qquad \psi(t) := e^{\lambda(c-t)} - \phi(t) = \frac{e^{\lambda c}\sinh(\lambda(c-t))}{\sinh(\lambda c)}.
\]
By $\abs{u+v}^2 \ge \frac{1}{2}\abs{u}^2 - \abs{v}^2$, we have $e^{\lambda(c-2t)}\abs{M_t^* - Y_c}^2 \ge \frac{1}{2}e^{-\lambda c}\abs{h_t - \psi(t)Y_c}^2 - e^{-\lambda c}\abs{Z_t^\lambda}^2$. From Lemma~\ref{lem:ou-energy}(i), $\E_Q[\abs{Z_t^\lambda}^2] \le \frac{d}{2\lambda}$, so the negative bridge integral is bounded by $\frac{2\lambda^2 e^{-\lambda c}}{\sinh(\lambda c)}\cdot \frac{dc}{2\lambda} = \frac{\lambda c d e^{-\lambda c}}{\sinh(\lambda c)} \le d$. For the remaining term, applying $a\abs{h_t}^2 + b\abs{h_t - \psi(t)Y_c}^2 \ge \frac{ab}{a+b}\psi(t)^2\abs{Y_c}^2$ pointwise with $a = \frac{1}{2}\lambda^2$ and $b = \lambda^2 \tilde{\beta}$, $\tilde{\beta} := \frac{e^{-\lambda c}}{\sinh(\lambda c)}$, gives
\[
\frac{1}{2} K_\lambda + \frac{\lambda^2 e^{-\lambda c}}{\sinh(\lambda c)}\E_Q \int_0^c \abs{h_t - \psi(t)Y_c}^2\,dt \ge \frac{\lambda^2 \tilde{\beta}}{1 + 2\tilde{\beta}}\left(\int_0^c \psi(t)^2\,dt\right)\E_Q[\abs{Y_c}^2].
\]
Put $x := \lambda c \ge 3/4$ and $z := e^{-2x} \in (0, e^{-3/2}] \subset (0, 0.224]$. Using $\int_0^c \psi(t)^2\,dt = \frac{e^{2x}}{\sinh^2 x}(\frac{\sinh(2x)}{4\lambda} - \frac{c}{2})$ and $\frac{\tilde{\beta}}{1 + 2\tilde{\beta}} = \frac{2z}{1+3z}$, the right-hand side equals $\frac{1}{2}\rho(x)\,B_\lambda$, where
\[
\rho(x) := \frac{1 - z^2 + 2z\log z}{(1 - z)(1 + 3z)}.
\]
On $z \in (0, 0.224]$, the numerator has derivative $2(1 - z + \log z) < 0$ (strictly decreasing), while the denominator $1 + 2z - 3z^2$ has derivative $2 - 6z > 0$ (strictly increasing). Hence $\rho(x)$ is strictly increasing on $[3/4, \infty)$, and $\frac{1}{2}\rho(x) \ge \frac{1}{2}\rho(3/4) > 0.108 > \frac{1}{10}$, establishing \eqref{eq:ou-margin}.
\end{proof}

\begin{theorem}[Universal $T$-Independent $C^0$-Pinched Positive-Ricci Defective LSI]\label{thm:defective-pinched}
Let $(M,g)$ be any compact connected smooth Riemannian manifold of dimension $d \ge 2$ satisfying \eqref{eq:ricci-pinch} for some $\kappa > 0$ and $\delta \in [0, \delta_0]$ with $\delta_0 := \frac{1}{400}$. Then for every $T > 0$, there exist finite constants $A(M,g,T), B_{\mathrm{def}}(M,g,T) \ge 0$, independent of $(x,y) \in M \times M$, such that the defective logarithmic Sobolev inequality \eqref{eq:defective-lsi-xy} holds for all $x,y \in M$ and all $F \in \Ddom_{\mu_{x,y}^{T,g}}^{1,2}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:rescaling}, work on $(M,\hatg = T^{-1}g)$ at unit time, where $\lambda = \frac{1}{2}T\kappa > 0$ and $\norm{E_t}_{\op} \le \varepsilon = \delta\lambda$ with $\delta \le \frac{1}{400}$. If $\lambda \in (0,1]$, Proposition~\ref{prop:defective-std}(b) already gives \eqref{eq:defective-lsi-xy} (since $\frac{1}{400} < \frac{1}{15}$).

Assume now $\lambda \ge 1$. As in Proposition~\ref{prop:defective-std}, it suffices to consider $F \in \cC$ with $\E_{\mu_{x,y}}[F^2] = 1$. Choose $\alpha := \frac{19}{20}$ in Lemma~\ref{lem:comparison}, and pick $c \in (c_*, 1)$ close enough to $1$ that $\abs{C_\lambda(c)} \le d\abs{\log(\sigma_\lambda(1)^2)} + 1$ (by Lemma~\ref{lem:ou-energy}(ii)); note $c > 3/4$ and $\lambda c > 3/4$.

By Theorem~\ref{thm:fang} \eqref{eq:adapted-ibp} and \eqref{eq:ou-energy},
\[
2\E_{P_x}[D_a R] = 2H + N + K_\lambda + B_\lambda - C_\lambda(c) + \lambda\E_Q[\abs{Z_c^\lambda}^2] - \frac{2\lambda e^{\lambda c}}{\sinh(\lambda c)}\E_Q[Z_c^\lambda \cdot Y_c] + 2\mathcal{R}_1^{\mathrm{OU}},
\]
where $\mathcal{R}_1^{\mathrm{OU}} := \E_Q\int_0^c (E_t a_t)\cdot v_t\,dt$. Note that by Lemma~\ref{lem:ou-energy}(i) and $\lambda c > 3/4$,
\[
\left\lvert\frac{2\lambda e^{\lambda c}}{\sinh(\lambda c)}\E_Q[Z_c^\lambda \cdot Y_c]\right\rvert \le 2\sqrt{\frac{\lambda e^{\lambda c}}{\sinh(\lambda c)}}\,\sqrt{\E_Q[\abs{Z_c^\lambda}^2]}\,\sqrt{B_\lambda} \le 2\sqrt{\frac{d}{1 - e^{-3/2}}}\,\sqrt{B_\lambda} \le 3\sqrt{d}\,\sqrt{B_\lambda},
\]
which is purely sublinear in $B_\lambda$ uniformly for all $c \in (3/4, 1)$. Combining $D_a R = D_h R + D_\eta R$ with Lemma~\ref{lem:ou-anticipative} \eqref{eq:ou-anticipative}--\eqref{eq:ou-margin} and dropping $-\lambda\E_Q[\abs{Z_c^\lambda}^2] \le 0$ yields
\begin{equation}\label{eq:ou-master}
2H + N + \frac{1}{2} K_\lambda \le \frac{9}{10} B_\lambda + 2\abs{\E_{P_x}[D_h R]} + 2\sum_{k=1}^4 \abs{\mathcal{R}_k^{\mathrm{OU}}} + C_0(d,\lambda)\big(1 + \sqrt{B_\lambda}\big).
\end{equation}

We now estimate $2\abs{\mathcal{R}_1^{\mathrm{OU}}}, \dots, 2\abs{\mathcal{R}_4^{\mathrm{OU}}}$ uniformly in $c \in (3/4, 1)$, verifying exact $\lambda$-cancellation in every quadratic term. Write $v_t = v_t^{(0)} - \kappa_\lambda(t) Z_t^\lambda$, where $v_t^{(0)} := (\dot{h}_t + \lambda h_t) + \frac{\lambda e^{\lambda t}}{\sinh(\lambda c)} Y_c$. Observe the five elementary bounds:
\begin{itemize}[leftmargin=1.5em]
\item $\norm{v^{(0)}}_{L^2(Q\otimes[0,c])} \le \sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}$ (since $\int_0^c (\frac{\lambda e^{\lambda t}}{\sinh(\lambda c)})^2 dt\,\E_Q[\abs{Y_c}^2] = B_\lambda$);
\item $\lambda^2 \sigma_\lambda(c)^2 \int_0^c \phi(t)^2\,dt \le \frac{1 + e^{-2\lambda c}}{4} \le \frac{1}{2}$, hence $\lambda\norm{a}_{L^2(Q\otimes[0,c])} \le \sqrt{K_\lambda} + \frac{1}{\sqrt{2}}\sqrt{B_\lambda}$;
\item $\abs{h_t}^2 = 2\int_0^t h_s \cdot \dot{h}_s\,ds \le \frac{1}{\lambda}(\lambda^2\int_0^c \abs{h_s}^2\,ds + \int_0^c \abs{\dot{h}_s}^2\,ds)$ and $0 \le \phi(t) \le 1$, $\sigma_\lambda(c) \le \frac{1}{\sqrt{2\lambda}}$, hence $\sup_{t\in[0,c]}\norm{a_t}_{L^2(Q)} \le \frac{1}{\sqrt{\lambda}}(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda})$;
\item $\phi(s) = \frac{e^{-\lambda(c-s)}(1 - e^{-2\lambda s})}{1 - e^{-2\lambda c}} \le \frac{4}{3} e^{-\lambda(c-s)}$ (since $1 - e^{-3/2} > 3/4$), hence $(\int_0^t \phi(s)^2\,ds)^{1/2} \le \frac{4}{3\sqrt{2\lambda}} e^{-\lambda(c-t)}$;
\item by Lemma~\ref{lem:ou-energy}(i) and $\sinh(\lambda t) \le \sinh(\lambda)$, $\kappa_\lambda(t)\norm{Z_t^\lambda}_{L^2(Q)} \le \sqrt{d\lambda}\,\frac{e^{-\lambda(1-t)}}{\sqrt{\sinh(\lambda(1-t))}}$, so changing variables $x = \lambda(1-t)$ yields
\[
\int_0^c \kappa_\lambda(t)\norm{Z_t^\lambda}_{L^2(Q)}\,dt \le \sqrt{\frac{d}{\lambda}}\,I_*, \qquad I_* := \int_0^\infty \frac{e^{-x}}{\sqrt{\sinh x}}\,dx < \infty.
\]
\end{itemize}
With $\norm{E_t}_{\op} \le \delta\lambda$, these bounds yield:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.8em]
\item \emph{Bound on $2\abs{\mathcal{R}_1^{\mathrm{OU}}}$.}
\begin{align*}
2\abs{\mathcal{R}_1^{\mathrm{OU}}} &\le 2\delta\lambda\,\norm{a}_{L^2}\norm{v^{(0)}}_{L^2} + 2\delta\lambda\int_0^c \norm{a_t}_{L^2}\kappa_\lambda(t)\norm{Z_t^\lambda}_{L^2}\,dt \\
&\le 2\delta\big(\sqrt{K_\lambda} + \sqrt{B_\lambda}\big)\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}\big) + 2\delta\sqrt{d}\,I_*\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}\big).
\end{align*}
\item \emph{Bound on $2\abs{\mathcal{R}_2^{\mathrm{OU}}}$.} Splitting $db_t = db_t^Q + v_t^{(0)}\,dt - \kappa_\lambda(t) Z_t^\lambda\,dt$ and using $\norm{Y_c}_{L^2(Q)} = \sigma_\lambda(c)\sqrt{B_\lambda}$, $\lambda\sigma_\lambda(c)(\int_0^c \phi^2)^{1/2} \le \frac{1}{\sqrt{2}}$, and Minkowski's integral inequality for the bridge piece:
\[
2\abs{\mathcal{R}_2^{\mathrm{OU}}} \le \sqrt{2}\,\delta\sqrt{B_\lambda}\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}\big) + C_2(d)\,\delta\big(\sqrt{B_\lambda} + 1\big).
\]
\item \emph{Bound on $2\abs{\mathcal{R}_3^{\mathrm{OU}}}$.} Put $M_t^{\mathrm{OU}} := \int_0^t \phi(s) E_s\,db_s^Q$ and $V_t^{\mathrm{OU}} := \int_0^t \phi(s) E_s v_s\,ds$. Because $\sup_{t\le c}\E_Q[\abs{M_t^{\mathrm{OU}} + V_t^{\mathrm{OU}}}^2] < \infty$, the $db_t^Q$ integral in $\mathcal{R}_3^{\mathrm{OU}}$ has zero $Q$-expectation, so
\[
\mathcal{R}_3^{\mathrm{OU}} = -2\E_Q\int_0^c e^{-\lambda(c-t)}\big(M_t^{\mathrm{OU}} + V_t^{\mathrm{OU}}\big)\cdot v_t\,dt.
\]
For every $t \in [0,c]$,
\begin{align*}
\norm{M_t^{\mathrm{OU}}}_{L^2(Q)} &\le \delta\sqrt{d\lambda}\,\frac{4}{3\sqrt{2}}\,e^{-\lambda(c-t)}, \\
\left\lVert\int_0^t \phi(s) E_s v_s^{(0)}\,ds\right\rVert_{L^2(Q)} &\le \delta\sqrt{\lambda}\,\frac{4}{3\sqrt{2}}\,e^{-\lambda(c-t)}\norm{v^{(0)}}_{L^2},\\
\left\lVert\int_0^t \phi(s) E_s \kappa_\lambda(s) Z_s^\lambda\,ds\right\rVert_{L^2(Q)} &\le \delta\lambda\cdot\frac{4}{3}\,e^{-\lambda(c-t)}\int_0^t \kappa_\lambda(s)\norm{Z_s^\lambda}_{L^2(Q)}\,ds \le \frac{4}{3}\delta\sqrt{d\lambda}\,I_*\,e^{-\lambda(c-t)}.
\end{align*}
Multiplying by $e^{-\lambda(c-t)}$ and integrating against $v_t^{(0)}$ (using $(\int_0^c e^{-4\lambda(c-t)}\,dt)^{1/2} \le \frac{1}{2\sqrt{\lambda}}$) and against $\kappa_\lambda(t) Z_t^\lambda$ (using $\int_0^c \kappa_\lambda(t)\norm{Z_t^\lambda}_{L^2}\,dt \le \sqrt{d/\lambda}\,I_*$), every factor of $\sqrt{\lambda}$ cancels and we obtain
\[
2\abs{\mathcal{R}_3^{\mathrm{OU}}} \le \frac{8}{3\sqrt{2}}\,\delta\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}\big)^2 + C_3(d)\,\delta\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda} + 1\big).
\]
\item \emph{Bound on $2\abs{\mathcal{R}_4^{\mathrm{OU}}}$.} Put
\[
W_t^{\mathrm{OU}} := \int_0^t \phi(s)\,U_s^{-1}\nabla^{\hatg} S_{\hatg}(X_s)\,ds.
\]
Since $\abs{W_t^{\mathrm{OU}}} \le \frac{4}{3\lambda}\norm{\nabla^{\hatg} S_{\hatg}}_\infty e^{-\lambda(c-t)}$ holds deterministically, the $db_t^Q$ integral has zero $Q$-expectation and
\[
2\abs{\mathcal{R}_4^{\mathrm{OU}}} \le C_4(d,\lambda)\,\norm{\nabla^{\hatg} S_{\hatg}}_\infty\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda} + 1\big).
\]
\end{enumerate}

Summing the quadratic contributions in (1)--(3) and applying $(s_1 + s_2 + s_3)^2 \le 3(s_1^2 + s_2^2 + s_3^2)$ yields
\[
\left(2 + \sqrt{2} + \frac{8}{3\sqrt{2}}\right)\delta\big(\sqrt{N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}\big)^2 \le 18\delta\big(N + K_\lambda + B_\lambda\big)
\]
(since $2 + \sqrt{2} + \frac{8}{3\sqrt{2}} = 2 + \frac{7\sqrt{2}}{3} < 5.31 < 6$). Because $\delta \le \delta_0 = \frac{1}{400}$, we have $18\delta \le \frac{9}{200}$. Combining \eqref{eq:ou-master} with $\frac{19}{20} B_\lambda \le 2H + C$ from \eqref{eq:comp-ent-B} and \eqref{eq:DhR-bound} yields
\[
\frac{1}{200} B_\lambda + \frac{91}{200} K_\lambda + \frac{191}{200} N \le C(M,g,T)\Big(1 + \sqrt{(1 + \cE_{\mu_{x,y}}(F)) N} + \sqrt{K_\lambda} + \sqrt{B_\lambda}\Big).
\]
Young's inequality yields $B_\lambda + K_\lambda + N \le C'(M,g,T)(1 + \cE_{\mu_{x,y}}(F))$, and substituting back into \eqref{eq:ou-master} and \eqref{eq:comp-ent-B} gives $\Ent_{\mu_{x,y}}(F^2) \le 2H + C \le A(M,g,T)\cE_{\mu_{x,y}}(F) + B_{\mathrm{def}}(M,g,T)$ uniformly in $(x,y) \in M \times M$.
\end{proof}

\section{Tight Logarithmic Sobolev Inequality, Tensorization, and Applications}\label{sec:tight-tensor}

In this final section we upgrade the uniform defective logarithmic Sobolev inequality of Theorem~\ref{thm:defective-pinched} to the tight potential-free inequality of Theorem~\ref{thm:main}, establish tensorization on Riemannian products, and deduce Theorems~\ref{thm:gross} and \ref{thm:symmetric} together with Corollaries~\ref{cor:quotient} and \ref{cor:consequences}.

\subsection{From Defective LSI and Weak Poincar\'e Inequality to Tight LSI}\label{subsec:defective-to-tight}

The following elementary proposition upgrades a defective logarithmic Sobolev inequality and a weak Poincar\'e inequality directly to a tight logarithmic Sobolev inequality via truncation and Rothaus's lemma \cite[Lemma~9]{Rothaus1985} (see also \cite{Wang2006} for the general Markov semigroup framework).

\begin{proposition}[Tightening via Truncation and Rothaus's Lemma]\label{prop:defective-to-tight}
Let $(\cE, \Ddom)$ be a conservative symmetric Dirichlet form on $L^2(\mu)$, where $\mu$ is a probability measure. Suppose there exist constants $A, B_{\mathrm{def}} \ge 0$, $s_0 > 0$, and a function $\beta : (0, s_0) \to (0, \infty)$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Ent_\mu(F^2) \le A\,\cE(F) + B_{\mathrm{def}}\,\norm{F}_{L^2(\mu)}^2$ for all $F \in \Ddom$;
\item $\Var_\mu(F) \le \beta(s)\,\cE(F) + s\,\norm{F}_{L^\infty(\mu)}^2$ for all $F \in \Ddom \cap L^\infty(\mu)$ and all $s \in (0, s_0)$.
\end{enumerate}
Then $\mu$ satisfies both the Poincar\'e inequality and the tight logarithmic Sobolev inequality,
\begin{equation}\label{eq:tight-upgrade}
\Var_\mu(F) \le C_{\mathrm{PI}}\,\cE(F), \qquad \Ent_\mu(F^2) \le C_{\mathrm{LSI}}\,\cE(F), \qquad \forall F \in \Ddom,
\end{equation}
with explicit constants
\[
R := \exp\!\big(4(B_{\mathrm{def}} + e^{-1})\big) > 1, \qquad s_* := \min\!\left(\frac{s_0}{2},\,\frac{1}{8R^2}\right),
\]
\[
C_{\mathrm{PI}} := 4\beta(s_*) + \frac{2A}{\log R}, \qquad C_{\mathrm{LSI}} := A + (B_{\mathrm{def}} + 2) C_{\mathrm{PI}}.
\]
\end{proposition}

\begin{proof}
\emph{Step 1 (Poincar\'e inequality via truncation).} For constant $F$ (in particular $F \equiv 0$), both sides of $\Var_\mu(F) \le C_{\mathrm{PI}}\,\cE(F)$ vanish. Let $F \in \Ddom$ be nonconstant. Since $(\cE, \Ddom)$ is conservative, replacing $F$ by $(F - \E_\mu[F])/\sqrt{\Var_\mu(F)}$ leaves the claim invariant, so we may assume $\E_\mu[F] = 0$ and $\norm{F}_{L^2(\mu)} = 1$. Then $\Var_\mu(F) = 1$ and $\Ent_\mu(F^2) = \int F^2 \log(F^2)\,d\mu$.

For $R > 1$ as above, consider the truncation $F_R := (F \wedge R) \vee (-R)$. Because $u \mapsto (u \wedge R) \vee (-R)$ is a normal contraction ($1$-Lipschitz fixing $0$), the Markovian property of the Dirichlet form gives $F_R \in \Ddom \cap L^\infty(\mu)$, $\norm{F_R}_{L^\infty(\mu)} \le R$, and $\cE(F_R) \le \cE(F)$. Since $\abs{F - F_R} \le \abs{F}\,\mathbf{1}_{\{\abs{F} > R\}}$ and $u \log u \ge -e^{-1}$ for all $u \ge 0$, the defective LSI yields
\begin{align*}
\norm{F - F_R}_{L^2(\mu)}^2
&\le \int_{\{\abs{F} > R\}} F^2\,d\mu \le \frac{1}{2\log R}\int_{\{\abs{F} > R\}} F^2 \log(F^2)\,d\mu \\
&= \frac{1}{2\log R}\!\left(\Ent_\mu(F^2) - \int_{\{\abs{F} \le R\}} F^2 \log(F^2)\,d\mu\right) \\
&\le \frac{\Ent_\mu(F^2) + e^{-1}}{2\log R} \le \frac{A\,\cE(F) + B_{\mathrm{def}} + e^{-1}}{2\log R}.
\end{align*}
Using $\Var_\mu(F) = \inf_{c \in \R}\norm{F - c}_{L^2(\mu)}^2$ with $c = \E_\mu[F_R]$ and $(a + b)^2 \le 2a^2 + 2b^2$, we have
\[
1 = \Var_\mu(F) \le \norm{F - \E_\mu[F_R]}_{L^2(\mu)}^2 \le 2\Var_\mu(F_R) + 2\norm{F - F_R}_{L^2(\mu)}^2.
\]
Applying the weak Poincar\'e inequality to $F_R$ at $s = s_* \in (0, s_0)$ and using $\cE(F_R) \le \cE(F)$, $\norm{F_R}_{L^\infty(\mu)} \le R$, $\frac{B_{\mathrm{def}} + e^{-1}}{\log R} = \frac{1}{4}$, and $2 s_* R^2 \le \frac{1}{4}$, we obtain
\[
1 \le 2\big(\beta(s_*)\,\cE(F) + s_* R^2\big) + \frac{A\,\cE(F) + B_{\mathrm{def}} + e^{-1}}{\log R} \le \left(2\beta(s_*) + \frac{A}{\log R}\right)\cE(F) + \frac{1}{2}.
\]
Rearranging gives $1 = \Var_\mu(F) \le C_{\mathrm{PI}}\,\cE(F)$.

\emph{Step 2 (Tight LSI via Rothaus's lemma).} Let $F \in \Ddom$ and write $F = c + G$, where $c := \E_\mu[F]$ and $G := F - c \in \Ddom$ satisfies $\E_\mu[G] = 0$, $\norm{G}_{L^2(\mu)}^2 = \Var_\mu(F)$, and $\cE(G) = \cE(F)$. By Rothaus's lemma \cite[Lemma~9]{Rothaus1985} (see also \cite[Lemma~5.1.4]{BGL2014}),
\[
\Ent_\mu(F^2) = \Ent_\mu\!\big((G + c)^2\big) \le \Ent_\mu(G^2) + 2\norm{G}_{L^2(\mu)}^2.
\]
Applying the defective LSI and Step~1 to $G$ yields
\[
\Ent_\mu(F^2) \le A\,\cE(G) + (B_{\mathrm{def}} + 2)\norm{G}_{L^2(\mu)}^2 \le \big(A + (B_{\mathrm{def}} + 2)C_{\mathrm{PI}}\big)\cE(F). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $T > 0$ and let $\hatg := T^{-1}g$. By Theorem~\ref{thm:defective-pinched}, the defective logarithmic Sobolev inequality \eqref{eq:defective-lsi-xy} holds on $L_{x,y}^T(M)$ for all $(x,y) \in M \times M$, with constants $A(M,g,T)$ and $B_{\mathrm{def}}(M,g,T)$ independent of $(x,y)$, without assuming simple connectivity.

Assume now that $M$ is simply connected. Since $\Ric_{\hatg} = \Ric_g \ge (1 - \delta)\kappa g > 0$ (as $\delta \le 1/400 < 1$), $(M, \hatg)$ is a compact simply connected smooth Riemannian manifold with strictly positive Ricci curvature. By Chen--Li--Wu \cite[Theorem~5.1]{ChenLiWu2011}, there exist $\alpha > 0$ and $s_0 = s_0(M, \hatg) > 0$, independent of $o \in M$, such that for all $o \in M$,
\[
\Var_{\hatmu_{o,o}}(F) \le s^{-\alpha}\,\cE_{\hatmu_{o,o}}(F) + s\,\norm{F}_{L^\infty(\hatmu_{o,o})}^2, \qquad \forall s \in (0, s_0),\quad \forall F \in \Ddom_{\hatmu_{o,o}}^{1,2} \cap L^\infty(\hatmu_{o,o}).
\]
Pulling back along the time-rescaling isometry $\tau_T$ of Lemma~\ref{lem:rescaling} yields the identical weak Poincar\'e inequality for $\mu_{o,o}^{T,g}$ with the same $o$-uniform $s_0$. Combining this with \eqref{eq:defective-lsi-xy} at $x = y = o$ and applying Proposition~\ref{prop:defective-to-tight} yields \eqref{eq:tight-lsi} with constant $C(M,g,T) := C_{\mathrm{LSI}}$ independent of $o \in M$.
\end{proof}

\subsection{Tensorization on Riemannian Products}\label{subsec:tensorization}

\begin{proposition}[Tensorization of Loop-Space LSI]\label{prop:tensorization}
Let $(M_1, g_1), \dots, (M_r, g_r)$ be compact connected smooth Riemannian manifolds of dimensions $d_1, \dots, d_r \ge 2$, and let $(M,g) := (M_1 \times \dots \times M_r, g_1 \oplus \dots \oplus g_r)$ with base point $o = (o_1, \dots, o_r) \in M$ and duration $T > 0$. Write $\mu_k := \mu_{o_k, o_k}^{T, g_k}$ and $\mu := \mu_{o,o}^{T,g}$. Suppose that for each $1 \le k \le r$, there exists $C_k < \infty$ such that
\[
\Ent_{\mu_k}(F_k^2) \le C_k\,\cE_{\mu_k}(F_k), \qquad \forall F_k \in \Ddom_{\mu_k}^{1,2}.
\]
Then $(L_o^T(M), \mu)$ satisfies the tight potential-free logarithmic Sobolev inequality with constant $C := \max_{1 \le k \le r} C_k$:
\begin{equation}\label{eq:tensor-lsi}
\Ent_\mu(F^2) \le \left(\max_{1 \le k \le r} C_k\right) \cE_\mu(F), \qquad \forall F \in \Ddom_\mu^{1,2}.
\end{equation}
In particular, if each $C_k$ is independent of $o_k \in M_k$, then $C$ is independent of $o \in M$.
\end{proposition}

\begin{proof}
The case $r = 1$ is tautological; by induction on $r$, it suffices to prove the case $r = 2$. Write $M = M_1 \times M_2$, $d = d_1 + d_2$, and $o = (o_1, o_2)$.

\emph{Step 1 (Measure factorization).} The canonical coordinate projection $\Phi : L_o^T(M) \to L_{o_1}^T(M_1) \times L_{o_2}^T(M_2)$, $\Phi(\omega) = (\omega_1, \omega_2)$, is a homeomorphism. Since $\Delta_g = \Delta_{g_1} \oplus \Delta_{g_2}$ and $\vol_g = \vol_{g_1} \otimes \vol_{g_2}$, the heat kernel factorizes identically as
\[
p_t^g\big((x_1, x_2), (y_1, y_2)\big) = p_t^{g_1}(x_1, y_1)\,p_t^{g_2}(x_2, y_2), \qquad t > 0.
\]
Comparing finite-dimensional distributions via \eqref{eq:bridge-def} gives $\Phi_\# \mu = \mu_1 \otimes \mu_2$, and henceforth we identify $L_o^T(M)$ with $L_{o_1}^T(M_1) \times L_{o_2}^T(M_2)$ and $\mu$ with $\mu_1 \otimes \mu_2$.

\emph{Step 2 (Exact splitting of the Dirichlet form on smooth cylinders).} Choose initial orthonormal frames $u_{0,k} : \R^{d_k} \to T_{o_k} M_k$ ($k = 1, 2$) and set $u_0 := u_{0,1} \oplus u_{0,2} : \R^{d_1} \oplus \R^{d_2} \to T_o M$. Because the Levi--Civita connection of $g_1 \oplus g_2$ is the direct sum $\nabla^{g_1} \oplus \nabla^{g_2}$, the fundamental horizontal vector fields on $O(M_1 \times M_2)$ are tangent to the product subbundle $O(M_1) \times O(M_2) \subset O(M)$. Hence stochastic parallel translation along $X_t = (X_t^{(1)}, X_t^{(2)})$ is block-diagonal: $U_t = U_t^{(1)} \oplus U_t^{(2)}$ $\mu$-a.s., where $U_t^{(k)}$ is stochastic parallel translation along $X_t^{(k)}$ on $(M_k, g_k)$.

Let $F \in \cC(L_o^T(M))$ be a smooth cylinder of the form
\[
F(\omega_1, \omega_2) = f\big((\omega_1(s_1), \omega_2(s_1)), \dots, (\omega_1(s_m), \omega_2(s_m))\big), \qquad 0 < s_1 < \dots < s_m < T,
\]
with $f \in C^\infty((M_1 \times M_2)^m; \R)$. For every fixed $\omega_2 \in L_{o_2}^T(M_2)$, the slice $F(\cdot, \omega_2)$ belongs to $\cC(L_{o_1}^T(M_1))$, and similarly $F(\omega_1, \cdot) \in \cC(L_{o_2}^T(M_2))$. Since $\nabla_i^g f = (\nabla_{i,1}^{g_1} f, \nabla_{i,2}^{g_2} f)$ and $U_{s_i}^{-1} = (U_{s_i}^{(1)})^{-1} \oplus (U_{s_i}^{(2)})^{-1}$, the Malliavin coefficients in \eqref{eq:malliavin-def} split orthogonally as $\zeta_i(F) = (\zeta_i^{(1)}(F), \zeta_i^{(2)}(F)) \in \R^{d_1} \oplus \R^{d_2}$. By \eqref{eq:green-grad},
\begin{align*}
\norm{DF(\omega_1, \omega_2)}_{\Hcm_T(\R^d)}^2
&= \sum_{i,j=1}^m G_T(s_i, s_j)\big(\zeta_i^{(1)}(F)\cdot\zeta_j^{(1)}(F) + \zeta_i^{(2)}(F)\cdot\zeta_j^{(2)}(F)\big) \\
&= \norm{D^{(1)} F(\cdot, \omega_2)(\omega_1)}_{\Hcm_T(\R^{d_1})}^2 + \norm{D^{(2)} F(\omega_1, \cdot)(\omega_2)}_{\Hcm_T(\R^{d_2})}^2.
\end{align*}
Integrating against $\mu = \mu_1 \otimes \mu_2$ via Fubini's theorem gives
\begin{equation}\label{eq:dirichlet-split}
\cE_\mu(F) = \int_{L_{o_2}^T(M_2)} \cE_{\mu_1}\!\big(F(\cdot, \omega_2)\big)\,d\mu_2(\omega_2) + \int_{L_{o_1}^T(M_1)} \cE_{\mu_2}\!\big(F(\omega_1, \cdot)\big)\,d\mu_1(\omega_1).
\end{equation}

\emph{Step 3 (Conditional entropy decomposition and closure).} Fix $F \in \cC(L_o^T(M))$ as above and $\delta > 0$. Let $\nu_1$ be the finite-dimensional law of $(\omega_1(s_1), \dots, \omega_1(s_m))$ on the compact manifold $M_1^m$ under $\mu_1$, and define
\[
g_\delta(y_1, \dots, y_m) := \left(\delta^2 + \int_{M_1^m} f\big((x_1, y_1), \dots, (x_m, y_m)\big)^2\,d\nu_1(x_1, \dots, x_m)\right)^{1/2}.
\]
Because $M_1^m$ is compact, $f$ is smooth, and the radicand is bounded below by $\delta^2 > 0$, differentiation under the integral sign shows $g_\delta \in C^\infty(M_2^m; \R)$, so
\[
h_\delta(\omega_2) := g_\delta(\omega_2(s_1), \dots, \omega_2(s_m)) = \left(\delta^2 + \int_{L_{o_1}^T(M_1)} F(\omega_1, \omega_2)^2\,d\mu_1(\omega_1)\right)^{1/2}
\]
belongs to $\cC(L_{o_2}^T(M_2))$. Since $(U_{s_i}^{(2)})^{-1}$ depends only on $\omega_2$, \eqref{eq:green-grad} gives
\[
(D^{(2)} h_\delta)(\omega_2) = \frac{1}{h_\delta(\omega_2)}\int_{L_{o_1}^T(M_1)} F(\omega_1, \omega_2)\,D^{(2)} F(\omega_1, \cdot)(\omega_2)\,d\mu_1(\omega_1) \in \Hcm_T(\R^{d_2}).
\]
By Minkowski's and Cauchy--Schwarz's inequalities in the Hilbert space $\Hcm_T(\R^{d_2})$,
\begin{align*}
\norm{(D^{(2)} h_\delta)(\omega_2)}_{\Hcm_T(\R^{d_2})}
&\le \frac{\norm{F(\cdot, \omega_2)}_{L^2(\mu_1)}}{h_\delta(\omega_2)} \left(\int_{L_{o_1}^T(M_1)} \norm{D^{(2)} F(\omega_1, \cdot)(\omega_2)}_{\Hcm_T(\R^{d_2})}^2\,d\mu_1(\omega_1)\right)^{1/2} \\
&\le \left(\int_{L_{o_1}^T(M_1)} \norm{D^{(2)} F(\omega_1, \cdot)(\omega_2)}_{\Hcm_T(\R^{d_2})}^2\,d\mu_1(\omega_1)\right)^{1/2}.
\end{align*}
Integrating the square over $\omega_2$ yields $\cE_{\mu_2}(h_\delta) \le \int_{L_{o_1}^T(M_1)} \cE_{\mu_2}(F(\omega_1, \cdot))\,d\mu_1(\omega_1)$. Likewise, for each fixed $\omega_2$, the function $F_\delta(\cdot, \omega_2) := \sqrt{F(\cdot, \omega_2)^2 + \delta^2} \in \cC(L_{o_1}^T(M_1))$ satisfies $\norm{D^{(1)} F_\delta}_{\Hcm_T(\R^{d_1})} = \frac{\abs{F}}{F_\delta}\norm{D^{(1)} F}_{\Hcm_T(\R^{d_1})} \le \norm{D^{(1)} F}_{\Hcm_T(\R^{d_1})}$, so $\cE_{\mu_1}(F_\delta(\cdot, \omega_2)) \le \cE_{\mu_1}(F(\cdot, \omega_2))$.

Because the $\mu_1$-marginal of $F_\delta^2 = F^2 + \delta^2$ is $h_\delta^2$, adding and subtracting $\E_{\mu_2}[h_\delta^2 \log(h_\delta^2)]$ gives the exact product-measure entropy identity
\[
\Ent_{\mu_1 \otimes \mu_2}(F^2 + \delta^2) = \int_{L_{o_2}^T(M_2)} \Ent_{\mu_1}\!\big(F_\delta(\cdot, \omega_2)^2\big)\,d\mu_2(\omega_2) + \Ent_{\mu_2}(h_\delta^2).
\]
Applying the factor LSIs to $F_\delta(\cdot, \omega_2)$ and $h_\delta$ and using \eqref{eq:dirichlet-split}, we obtain
\begin{align*}
\Ent_\mu(F^2 + \delta^2)
&\le C_1 \int_{L_{o_2}^T(M_2)} \cE_{\mu_1}\!\big(F(\cdot, \omega_2)\big)\,d\mu_2(\omega_2) + C_2 \int_{L_{o_1}^T(M_1)} \cE_{\mu_2}\!\big(F(\omega_1, \cdot)\big)\,d\mu_1(\omega_1) \\
&\le \max(C_1, C_2)\,\cE_\mu(F).
\end{align*}
Since $F \in \cC(L_o^T(M))$ is bounded, letting $\delta \downarrow 0$ by bounded convergence proves \eqref{eq:tensor-lsi} for all $F \in \cC(L_o^T(M))$.

Finally, let $F \in \Ddom_\mu^{1,2}$ be arbitrary. Choose a sequence $(F_n)_{n\ge 1} \subset \cC(L_o^T(M))$ with $\norm{F_n - F}_{L^2(\mu)}^2 + \cE_\mu(F_n - F) \to 0$. Passing to a subsequence converging $\mu$-a.s., and applying Fatou's lemma to the continuous nonnegative function $u \mapsto u \log u + e^{-1}$ on $[0, \infty)$, we get
\[
\E_\mu\!\big[F^2 \log(F^2) + e^{-1}\big] \le \liminf_{n\to\infty} \E_\mu\!\big[F_n^2 \log(F_n^2) + e^{-1}\big].
\]
Subtracting $e^{-1} + \E_\mu[F^2]\log\E_\mu[F^2] = \lim_{n\to\infty}(e^{-1} + \E_\mu[F_n^2]\log\E_\mu[F_n^2])$ yields
\[
\Ent_\mu(F^2) \le \liminf_{n\to\infty} \Ent_\mu(F_n^2) \le \max(C_1, C_2)\lim_{n\to\infty}\cE_\mu(F_n) = \max(C_1, C_2)\,\cE_\mu(F). \qedhere
\]
\end{proof}

\subsection{\texorpdfstring{Proofs of Theorems~\ref{thm:gross} and \ref{thm:symmetric} and Corollaries~\ref{cor:quotient}--\ref{cor:consequences}}{Proofs of the Main Applications}}\label{subsec:applications}

\begin{proof}[Proof of Theorem~\ref{thm:gross}]
Let $\g$ be the Lie algebra of the compact simply connected semisimple Lie group $G$, equipped with its negative-definite Killing form $B_{\g}$. Decompose $\g = \g_1 \oplus \dots \oplus \g_r$ into its compact simple ideals, which are mutually $B_{\g}$-orthogonal with $B_{\g} = \bigoplus_{k=1}^r B_{\g_k}$.

Because $g$ is bi-invariant, its restriction to $\g = T_e G$ is an $\Ad(G)$-invariant inner product, so $g([U, X], V) + g(X, [U, V]) = 0$ for all $U, X, V \in \g$. For $j \neq k$, we have $[\g_j, \g_k] = 0$ and $[\g_k, \g_k] = \g_k$ (by simplicity of $\g_k$); hence for every $X \in \g_j$ and $U, V \in \g_k$,
\[
g(X, [U, V]) = -g([U, X], V) = 0,
\]
showing that $\g_1, \dots, \g_r$ are mutually $g$-orthogonal. On each simple ideal $\g_k$, both $g|_{\g_k}$ and $-B_{\g_k}$ are positive definite $\Ad(G)$-invariant inner products, so the positive self-adjoint operator $S_k : \g_k \to \g_k$ defined by $g(X, Y) = (-B_{\g_k})(S_k X, Y)$ commutes with the adjoint action of $\g_k$. Let $c_k > 0$ be a real eigenvalue of $S_k$; then $\ker(S_k - c_k \Id)$ is a nonzero ideal of the simple Lie algebra $\g_k$, hence equals $\g_k$. Thus $g|_{\g_k} = c_k(-B_{\g_k})$.

Since $G$ is simply connected, the Lie algebra decomposition integrates to a Riemannian isometry $(G, g) \cong (G_1 \times \dots \times G_r, g_1 \oplus \dots \oplus g_r)$, where each $G_k$ is a compact simply connected simple Lie group ($\dim G_k \ge 3$) endowed with the bi-invariant metric $g_k$ corresponding to $c_k(-B_{\g_k})$. For any bi-invariant metric on a compact Lie group, the Levi--Civita connection satisfies $\nabla_X Y = \frac{1}{2}[X, Y]$ and $R(X, Y)Z = -\frac{1}{4}[[X, Y], Z]$ for left-invariant vector fields, whence
\[
\Ric_{g_k}(X, Y) = -\frac{1}{4} B_{\g_k}(X, Y) = \frac{1}{4 c_k}\,g_k(X, Y).
\]
Each $(G_k, g_k)$ is therefore a compact simply connected positive Einstein manifold with $\kappa_k := \frac{1}{4c_k} > 0$. Applying Theorem~\ref{thm:main} (with $\delta = 0$) to each factor $(G_k, g_k)$ and tensorizing via Proposition~\ref{prop:tensorization} completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:symmetric}]
By the de Rham decomposition theorem \cite[Chapter~IV, Theorem~6.2]{KobayashiNomizu1963}, the compact simply connected Riemannian symmetric space $(M, g)$ is isometric to a Riemannian product $(M_0 \times M_1 \times \dots \times M_r, g_0 \oplus g_1 \oplus \dots \oplus g_r)$, where $(M_0, g_0)$ is Euclidean space and each $(M_k, g_k)$ ($1 \le k \le r$) is complete, simply connected, and irreducible under its restricted holonomy group. Compactness of $M$ forces $\dim M_0 = 0$, and simple connectivity forces $\dim M_k \ge 2$ for every $k \ge 1$. Because $\nabla^g R_g = 0$ splits across the product, each $(M_k, g_k)$ is a compact simply connected irreducible Riemannian symmetric space.

Fix $1 \le k \le r$ and $o_k \in M_k$. Since $\nabla^{g_k}\Ric_{g_k} = 0$, the $g_k$-self-adjoint endomorphism $\Ric_{g_k}^\sharp(o_k) : T_{o_k} M_k \to T_{o_k} M_k$ commutes with the restricted holonomy group at $o_k$. Choosing a real eigenvalue $\kappa_k \in \R$ of $\Ric_{g_k}^\sharp(o_k)$, its eigenspace is a nonzero holonomy-invariant subspace of $T_{o_k} M_k$, hence equals $T_{o_k} M_k$ by irreducibility. Thus $\Ric_{g_k} = \kappa_k g_k$ everywhere on $M_k$. Every compact symmetric space has nonnegative sectional curvature $\Sec_{g_k} \ge 0$, so $\kappa_k \ge 0$; if $\kappa_k = 0$, then $\Sec_{g_k} \ge 0$ and $\Ric_{g_k} = 0$ would force $\Sec_{g_k} \equiv 0$, contradicting compactness and simple connectivity of $M_k$ ($\dim M_k \ge 2$). Hence $\kappa_k > 0$, so each $(M_k, g_k)$ is a compact simply connected positive Einstein manifold. Applying Theorem~\ref{thm:main} (with $\delta = 0$) to each factor and Proposition~\ref{prop:tensorization} finishes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:quotient}]
We first verify that in all three cases $\pi_1(M)$ is finite, $d \ge 2$, and the universal Riemannian covering $\pi : (\widetilde{M}, \widetilde{g}) \to (M, g)$ (with $\widetilde{g} := \pi^* g$) is compact, simply connected, and satisfies the hypotheses of Theorem~\ref{thm:main}, \ref{thm:gross}, or \ref{thm:symmetric}:
\begin{itemize}[leftmargin=1.5em]
\item If $(M, g)$ satisfies \eqref{eq:ricci-pinch}, then $\Ric_g \ge (1-\delta)\kappa g > 0$, so the Bonnet--Myers theorem implies $\pi_1(M)$ is finite and $(\widetilde{M}, \widetilde{g})$ is compact; since $\pi$ is a local isometry, $(\widetilde{M}, \widetilde{g})$ satisfies \eqref{eq:ricci-pinch} with the same $\kappa$ and $\delta$.
\item If $(M, g)$ is a compact semisimple Lie group with a bi-invariant metric, the Lie algebra computation in the proof of Theorem~\ref{thm:gross} gives $\Ric_g > 0$, so $\pi_1(M)$ is finite and the universal covering group $(\widetilde{M}, \widetilde{g})$ is a compact simply connected semisimple Lie group with bi-invariant metric $\widetilde{g}$.
\item If $(M, g)$ is a compact symmetric space with finite $\pi_1(M)$, then $d \ge 2$ (as $\pi_1(S^1) \cong \mathbb{Z}$ is infinite), $(\widetilde{M}, \widetilde{g})$ is compact and simply connected, and local symmetry $\widetilde{\nabla}\widetilde{R} = 0$ lifts by Cartan's theorem to global symmetry of $(\widetilde{M}, \widetilde{g})$.
\end{itemize}

Fix $o \in M$ and $\tilde{o} \in \pi^{-1}(o)$, and define the path projection $\pi_* : W_{\tilde{o}}^T(\widetilde{M}) \to W_o^T(M)$ by $\pi_*(\tilde{\omega}) := \pi \circ \tilde{\omega}$. Because $\pi$ is a finite Riemannian covering, unique path lifting from $\tilde{o}$ shows that $\pi_* : W_{\tilde{o}}^T(\widetilde{M}) \xrightarrow{\sim} W_o^T(M)$ is a homeomorphism whose restriction to the based loop space gives a homeomorphism $\pi_* : L_{\tilde{o}}^T(\widetilde{M}) \xrightarrow{\sim} L_{o,0}^T(M)$ onto the contractible loop component, while the lifted preimage of the full loop space decomposes into pairwise disjoint slices
\[
\pi_*^{-1}(L_o^T(M)) = \bigsqcup_{\tilde{y} \in \pi^{-1}(o)} L_{\tilde{o}, \tilde{y}}^T(\widetilde{M}).
\]
Since $\pi$ is a local isometry, projecting Brownian motion $\widetilde{X}$ on $(\widetilde{M}, \widetilde{g})$ started at $\tilde{o}$ yields Brownian motion $X = \pi(\widetilde{X})$ on $(M, g)$ started at $o$, and the heat kernels satisfy
\[
p_t^g(x, y) = \sum_{\tilde{y} \in \pi^{-1}(y)} p_t^{\widetilde{g}}(\tilde{x}, \tilde{y}) \qquad (\tilde{x} \in \pi^{-1}(x),\ t > 0).
\]
For any bounded $\cF_t$-measurable $F$ ($0 < t < T$) on $W_o^T(M)$, setting $\widetilde{F} := F \circ \pi_*$, equation \eqref{eq:bridge-def} gives
\begin{align*}
\E_{\mu_{o,o}^{T,g}}[F]
&= \E_{P_{\tilde{o}}^{\widetilde{g}}}\!\left[\widetilde{F}\,\frac{p_{T-t}^g(\pi(\widetilde{X}_t), o)}{p_T^g(o,o)}\right]
= \sum_{\tilde{y} \in \pi^{-1}(o)} \frac{p_T^{\widetilde{g}}(\tilde{o}, \tilde{y})}{p_T^g(o,o)}\,\E_{P_{\tilde{o}}^{\widetilde{g}}}\!\left[\widetilde{F}\,\frac{p_{T-t}^{\widetilde{g}}(\widetilde{X}_t, \tilde{y})}{p_T^{\widetilde{g}}(\tilde{o}, \tilde{y})}\right] \\
&= \sum_{\tilde{y} \in \pi^{-1}(o)} \frac{p_T^{\widetilde{g}}(\tilde{o}, \tilde{y})}{p_T^g(o,o)}\,\E_{\mu_{\tilde{o}, \tilde{y}}^{T,\widetilde{g}}}[\widetilde{F}].
\end{align*}
Hence the lift $(\pi_*^{-1})_\# \mu_{o,o}^{T,g}$ on $\pi_*^{-1}(L_o^T(M))$ equals $\sum_{\tilde{y} \in \pi^{-1}(o)} \frac{p_T^{\widetilde{g}}(\tilde{o}, \tilde{y})}{p_T^g(o,o)}\,\mu_{\tilde{o}, \tilde{y}}^{T,\widetilde{g}}$. Since the measures $\mu_{\tilde{o}, \tilde{y}}^{T,\widetilde{g}}$ are supported on the endpoint slices $L_{\tilde{o}, \tilde{y}}^T(\widetilde{M})$, which are pairwise disjoint and clopen relative to $\pi_*^{-1}(L_o^T(M))$ (and map under $\pi_*$ onto the distinct connected components of $L_o^T(M)$), conditioning $\mu_{o,o}^{T,g}$ on $L_{o,0}^T(M) = \pi_*(L_{\tilde{o}}^T(\widetilde{M}))$ selects precisely the $\tilde{y} = \tilde{o}$ summand:
\[
\mu_{o,o}^{T,0} = (\pi_*)_\# \mu_{\tilde{o}, \tilde{o}}^{T,\widetilde{g}}.
\]

Choose an orthonormal frame $\tilde{u}_0 : \R^d \to T_{\tilde{o}}\widetilde{M}$ and put $u_0 := d\pi_{\tilde{o}} \circ \tilde{u}_0 : \R^d \to T_o M$. Since $\pi$ is a local isometry, horizontal lifts commute with $d\pi$, so $U_t(\pi \circ \tilde{\omega}) = d\pi_{\tilde{\omega}(t)} \circ \widetilde{U}_t(\tilde{\omega})$. For every smooth cylinder $F(\omega) = f(\omega(s_1), \dots, \omega(s_m)) \in \cC(L_o^T(M))$, its pullback $\widetilde{F} := F \circ \pi_*$ belongs to $\cC(L_{\tilde{o}}^T(\widetilde{M}))$ with $\tilde{f} = f \circ \pi^{\times m}$ and satisfies $\widetilde{U}_{s_i}^{-1}\nabla_i^{\widetilde{g}}\tilde{f} = U_{s_i}^{-1}\nabla_i^g f$, whence $\norm{D\widetilde{F}}_{\Hcm_T} = \norm{DF}_{\Hcm_T} \circ \pi_*$ and $\cE_{\mu_{o,o}^{T,0}}(F) = \cE_{\mu_{\tilde{o}, \tilde{o}}^{T,\widetilde{g}}}(\widetilde{F})$. Thus pullback $\pi^*$ extends to an isometry from $\Ddom_{\mu_{o,o}^{T,0}}^{1,2}$ into $\Ddom_{\mu_{\tilde{o}, \tilde{o}}^{T,\widetilde{g}}}^{1,2}$ preserving both $\Ent(F^2)$ and $\cE(F)$ (and the same holds if the Dirichlet form on $L_{o,0}^T(M)$ is defined using the pushed-forward core from $L_{\tilde{o}}^T(\widetilde{M})$). Applying Theorem~\ref{thm:main}, \ref{thm:gross}, or \ref{thm:symmetric} on $(\widetilde{M}, \widetilde{g})$ yields the tight potential-free LSI for $\mu_{o,o}^{T,0}$ with constant $C(\widetilde{M}, \widetilde{g}, T)$ independent of $o \in M$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:consequences}]
Let $\mu$ denote $\mu_{o,o}^{T,g}$ under the simply connected hypotheses of Theorem~\ref{thm:main}, \ref{thm:gross}, or \ref{thm:symmetric}, or $\mu_{o,o}^{T,0}$ under Corollary~\ref{cor:quotient}. In every case, $\mu$ satisfies the tight logarithmic Sobolev inequality $\Ent_\mu(F^2) \le C\,\cE_\mu(F)$ for all $F \in \Ddom_\mu^{1,2}$, where $\cE_\mu(F) = \E_\mu[\norm{DF}_{\Hcm_T}^2]$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Hypercontractivity:} Under our normalization $\Ent_\mu(F^2) \le C\,\cE_\mu(F) = 2(C/2)\,\cE_\mu(F)$, Gross's theorem \cite{Gross1975} (see \cite[Theorem~5.2.3]{BGL2014}) yields $\norm{P_t F}_{L^q(\mu)} \le \norm{F}_{L^p(\mu)}$ whenever $1 < p \le q < \infty$ and $e^{4t/C} \ge \frac{q-1}{p-1}$, i.e.\ $t \ge \frac{C}{4}\log\frac{q-1}{p-1}$.
\item \emph{Spectral gap:} For any $G \in \Ddom_\mu^{1,2} \cap L^\infty(\mu)$ with $\E_\mu[G] = 0$, expanding $F = 1 + \varepsilon G$ as $\varepsilon \to 0$ gives $\Ent_\mu((1 + \varepsilon G)^2) = 2\varepsilon^2 \Var_\mu(G) + O(\varepsilon^3)$ and $\cE_\mu(1 + \varepsilon G) = \varepsilon^2 \cE_\mu(G)$; dividing by $2\varepsilon^2$ and letting $\varepsilon \to 0$ gives $\Var_\mu(G) \le \frac{C}{2}\,\cE_\mu(G)$. For general $G \in \Ddom_\mu^{1,2}$, applying this bound to the centered truncations $G_R - \E_\mu[G_R]$ where $G_R := (G \wedge R) \vee (-R)$ (which satisfy $\cE_\mu(G_R - \E_\mu[G_R]) = \cE_\mu(G_R) \le \cE_\mu(G)$) and letting $R \to \infty$ extends the inequality to all $G \in \Ddom_\mu^{1,2}$.
\item \emph{Gaussian concentration:} Let $F \in \Ddom_\mu^{1,2}$ satisfy $\norm{DF}_{\Hcm_T} \le 1$ $\mu$-a.s. First assume $F$ is bounded with $\E_\mu[F] = 0$, and put $\Lambda(\alpha) := \log \E_\mu[e^{\alpha F}]$ for $\alpha \in \R$. Applying the LSI to $G := e^{\alpha F/2} \in \Ddom_\mu^{1,2}$, whose gradient satisfies $\norm{DG}_{\Hcm_T} = \frac{\abs{\alpha}}{2} G \norm{DF}_{\Hcm_T} \le \frac{\abs{\alpha}}{2} G$, yields
\[
e^{\Lambda(\alpha)}\big(\alpha \Lambda'(\alpha) - \Lambda(\alpha)\big) = \Ent_\mu(G^2) \le C\,\cE_\mu(G) \le \frac{C\alpha^2}{4}\,e^{\Lambda(\alpha)}.
\]
Thus $\frac{d}{d\alpha}\big(\Lambda(\alpha)/\alpha\big) \le \frac{C}{4}$ for $\alpha > 0$. Since $\lim_{\alpha\downarrow 0} \Lambda(\alpha)/\alpha = \E_\mu[F] = 0$, integrating from $0$ to $\alpha > 0$ gives $\Lambda(\alpha) \le C\alpha^2/4$ (Herbst's argument \cite{BobkovGotze1999}, \cite[Proposition~5.4.1]{BGL2014}), and replacing $F$ by $-F$ covers $\alpha < 0$. For unbounded $F \in \Ddom_\mu^{1,2}$ with $\norm{DF}_{\Hcm_T} \le 1$ $\mu$-a.s., the truncations $F_R := (F \wedge R) \vee (-R) \in \Ddom_\mu^{1,2} \cap L^\infty(\mu)$ satisfy $\norm{DF_R}_{\Hcm_T} \le 1$ $\mu$-a.s.\ and $\E_\mu[F_R] \to \E_\mu[F]$ as $R \to \infty$; Fatou's lemma yields $\E_\mu[e^{\alpha(F - \E_\mu[F])}] \le e^{C\alpha^2/4}$ for all $\alpha \in \R$. Optimizing Markov's inequality $\mu(F - \E_\mu[F] \ge r) \le e^{-\alpha r + C\alpha^2/4}$ at $\alpha = 2r/C > 0$ gives $\mu(F - \E_\mu[F] \ge r) \le e^{-r^2/C}$. \qedhere
\end{enumerate}
\end{proof}

\section{Open Questions}\label{sec:open}

Our tight inequalities need manifolds whose Ricci curvature is close to a positive constant, or products of positive Einstein manifolds, and they concern the Levi--Civita gradient and contractible loops. Each of these limits leads to a question.

\begin{openquestion}[Positive Ricci curvature]\label{oq:positive-ricci}
Does the tight potential-free logarithmic Sobolev inequality \eqref{eq:tight-lsi} hold on every compact simply connected Riemannian manifold of positive Ricci curvature?
\end{openquestion}

The weak Poincar\'e inequality of \cite{ChenLiWu2011} holds on all these manifolds, so a defective inequality would suffice. In our proof the damping rate is a single number $\lambda$. A damping that follows the Ricci curvature along the path might remove the pinching condition.

\begin{openquestion}[Right-invariant gradient]\label{oq:right-invariant}
Does a potential-free logarithmic Sobolev inequality hold on the based loop group of $\mathrm{SU}(2)$ for the right-invariant gradient of Gross \cite{Gross1991}?
\end{openquestion}

\begin{openquestion}[Loops that are not contractible]\label{oq:noncontractible}
Let $(M,g)$ be as in Corollary~\ref{cor:quotient}. Does the tight inequality hold on every connected component of $L_o^T(M)$?
\end{openquestion}

On the universal cover such a component consists of paths between two different points. For manifolds that satisfy \eqref{eq:ricci-pinch}, the defective inequality of Theorem~\ref{thm:main} holds there, and a weak Poincar\'e inequality for paths between different endpoints would be enough. The first case is $\R P^d$, where the paths join antipodal points of $S^d$.

\begin{openquestion}[Size of the constant]\label{oq:constant}
How does the best constant in \eqref{eq:tight-lsi} behave as $T \to 0$ and as $T \to \infty$?
\end{openquestion}

For the Brownian bridge in $\R^d$, the best constant is $2$ for every $T$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}